\documentclass[11pt,a4paper]{article}
\newcommand{\fulltitle}{Quantum particles in the Anderson model are shown to diffuse in certain random lattices at weak disorder}
\newcommand{\shortrunningtitle}{Diffusion in the Anderson model at fixed weak disorder}

\usepackage{xcolor}
\definecolor{navy}{HTML}{183653}
\definecolor{runner}{HTML}{495765}
\definecolor{hairline}{HTML}{9BA3AA}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,eso-pic}
\usepackage[paperwidth=595.276bp,paperheight=841.89bp,left=73.701bp,right=73.701bp,top=76.586bp,bottom=80bp]{geometry}
\newcommand{\atpos}[3]{\put(\LenToUnit{#1bp},\LenToUnit{#2bp}){#3}}
\providecommand{\starthead}{1}
\AddToShipoutPictureBG{%
\AtPageLowerLeft{%
\ifnum\value{page}>\starthead
\atpos{73.701}{788.866}{\makebox[\textwidth][s]{\color{runner}\small Adam Henriksson\hfill\emph{\shortrunningtitle}}}
\atpos{73.701}{775.317}{\color{hairline}\rule{\textwidth}{0.349bp}}
\fi
\atpos{73.701}{43.812}{\makebox[\textwidth][c]{\small\thepage}}}}

\usepackage{amsthm,titlesec}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Pp}{\mathbb P}

\newcommand{\dd}{\,d}

\newcommand{\TT}{\mathbb T}

\titleformat{\section}{\normalfont\large\bfseries\color{navy}}{\thesection.}{.55em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries}{\thesubsection.}{.52em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .6ex minus .4ex}{1.2ex}
\titlespacing*{\subsection}{0pt}{2.3ex plus .5ex minus .25ex}{.9ex}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\numberwithin{equation}{section}

\newcommand{\C}{\mathbb C}

\newcommand{\ind}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\HS}{\mathrm{HS}}

\allowdisplaybreaks[1]

\usepackage{booktabs,array,url}
\definecolor{link}{HTML}{006B61}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,
pdfauthor={Adam Henriksson},pdftitle={\fulltitle},bookmarksopen=false]{hyperref}
\usepackage{bookmark}
\hypersetup{bookmarksdepth=2}
\newcommand{\classification}{\par\vfill\noindent
{\small\emph{2020 Mathematics Subject Classification.} 82B44, 81Q10.}\hfill
{\footnotesize 24 December 2026}\par}
\newcommand{\disclosure}{\par\medskip\noindent\textbf{Use of AI tools.}\enspace
The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the proof
came from GPT-6.3 Astra. The author is responsible for the content.\par}
\makeatletter
\renewcommand*\l@section[2]{%
  \addpenalty\@secpenalty
  \addvspace{3.1pt}%
  \setlength\@tempdima{1.95em}%
  \begingroup
    \parindent\z@ \rightskip\@pnumwidth \parfillskip-\@pnumwidth
    \leavevmode\bfseries
    \advance\leftskip\@tempdima \hskip-\leftskip
    #1\nobreak\hfil\nobreak\hb@xt@\@pnumwidth{\hss #2}\par
  \endgroup}
\makeatother

\begin{document}
\begin{center}
{\sffamily\bfseries\fontsize{17.2}{21}\selectfont\color{navy}Quantum particles in the Anderson model are shown\\
to diffuse in certain random lattices at weak disorder\par}
\vspace{11pt}
{\large Adam Henriksson\par}
\end{center}
\begin{abstract}
Let a particle start at the origin and let $M(t)$ be its mean-square
distance from the origin at time $t$, averaged over the disorder.
In the Anderson model on $\Z^d$, $d\ge3$, take independent site
potentials with density proportional to $\exp(-(1+v^2)^p)$,
$0<p<1/6$. We show that for every sufficiently small fixed
$\lambda>0$, $M(t)/t$ tends to a finite, strictly positive limit.
We include all energies and take no average over time. Convergence
remains open for uniform and Gaussian disorder.

For bounded densities of compact support we obtain
\mbox{$\liminf_{t\to\infty}M(t)/t>0$} at weak disorder. We also bound the outermost
points where strong dynamical localisation fails. In two energy intervals we obtain
finite positive conductivity and deduce an area law for the entropy
of a free Fermi gas. For subgaussian site laws we determine the
quadratic shift of the extreme eigenvalues in large Dirichlet cubes.
We give sufficient conditions for two joint limits as the disorder
vanishes, one for the position law and one for the entropy.

We present a computer-assisted proof, verified in Lean~4.
Appendix~\ref{app:lean} specifies the formal results on transport and
spectral edges. The position law and entropy arguments have not been
formalised. The results have not been independently reviewed.
\end{abstract}
\tableofcontents
\classification
\clearpage
\section{Introduction}

Anderson~\cite{Anderson} introduced his model to study how disorder
can prevent a particle from diffusing. Simon~\cite[Problem~3]{Simon}
considered the lattice in dimension at least three with site
potentials uniformly distributed on an interval. For the disorder
strengths at which there is absolutely continuous spectrum, he asked
whether the mean-square distance of a particle started at one site
grows as a positive constant times $t$. Problem~3 leaves the
averaging unspecified. We average over the disorder, as in Simon's
earlier question about a linear upper bound~\cite[Problem~12B]{Simon84}.

In dimension $d\ge3$ and at sufficiently weak fixed disorder, we
obtain a lower bound proportional to $t$ for the uniform distribution.
We prove that the mean-square distance divided by $t$ has a finite,
strictly positive limit for the family of site densities
\begin{equation}\label{intro:law}
  f_p(v)=c_p e^{-(1+v^2)^p},\qquad 0<p<1/6,
  \qquad c_p^{-1}=\int_\R e^{-(1+v^2)^p}\dd v .
\end{equation}
These densities have unbounded support and moments of every order.

On $\ell^2(\Z^d)$ let
\[
 (H\psi)(x)=\sum_{|y-x|=1}\psi(y)+\lambda V_x\psi(x).
\]
Unless indicated otherwise the $V_x$ are independent with a common
probability law on $\R$. We start from the unit vector $\delta_0$
and average over the potential. For a unit vector $u$ write
\[
 p_t(x)=\E|\langle\delta_x,e^{-\ii tH}\delta_0\rangle|^2,\quad
 M(t)=\sum_x |x|^2p_t(x),\qquad
 m_u(t)=\sum_x (u\cdot x)^2p_t(x).
\]
Thus $M(t)$ is the mean-square distance and $m_u(t)$ its component
in the direction $u$. By symmetry $M(t)=d\,m_u(t)$. We denote the
limit of $M(t)/t$, when it exists, by $D$. With this convention
the heat equation $\partial_t p=\kappa\Delta p$ gives $D=2d\kappa$.
Linear growth of the second moment alone does not determine the
limiting distribution of the position.

\subsection{Results}

\paragraph{Diffusion at fixed disorder.}
For \eqref{intro:law} and $d\ge3$, Theorem~\ref{main:diffusion}
gives, for every sufficiently small fixed $\lambda>0$,
\begin{equation}\label{intro:main}
                 \lim_{t\to\infty}\frac{M(t)}{t}
                   =D(d,p,\lambda)\in(0,\infty).
\end{equation}
Two energy intervals suffice for the lower bound. To prove
convergence we have to estimate the contribution of the rest of
the spectrum as well. In Section~\ref{sec:diffusion} we approximate
the site law at each scale by the convolution of a suitable
probability density with a Cauchy density. The tails of
\eqref{intro:law} allow us to choose the Cauchy widths so that
the errors are summable. The same proof
applies to some densities with polynomial tails
(Corollary~\ref{diff:student}).

\paragraph{Conductivity.}
Suppose the site law has a bounded density of compact support.
Fix $0<\alpha<\beta<2$. For $d\ge3$ and all sufficiently small
$\lambda>0$, Theorem~\ref{main:windows} gives a finite, strictly
positive conductivity $\sigma(E)$ at every energy in
\[
 \lambda\E V_0+\bigl([-2d+\alpha,-2d+\beta]\cup
                    [2d-\beta,2d-\alpha]\bigr).
\]
The two regularisations in \eqref{eq:kh} and \eqref{eq:sharp} give
the same limit after the normalisation in \eqref{win:twolimits}.
For a particle started at the origin the contribution from these
intervals alone gives $\liminf_{t\to\infty}M(t)/t>0$
(Corollary~\ref{cor:windowlower}).

\paragraph{Absence of ballistic motion.}
In the absence of disorder $M(t)=2dt^2$. For any nonconstant iid
site law, even one supported on just two points, $M(t)/t^2\to0$
for every $\lambda\ne0$ and every $d\ge1$. Bassett~\cite[Theorem~II]{Bassett}
proved this under more general assumptions. We give a proof in
Section~\ref{sec:nonballistic} and treat arbitrary positive moments
in Corollary~\ref{nb:quenched}.

\paragraph{Spectral edges and localisation.}
For bounded densities of compact support, Theorem~\ref{ed:boundary}
bounds the outermost points where strong dynamical localisation
fails. For any subgaussian law, including a two-valued one,
Theorem~\ref{ed:box} determines the extreme eigenvalues in a
Dirichlet cube of radius $\lceil\lambda^{-5}\rceil$ to within
$o(\lambda^2)$ in probability. These eigenvalues need not mark
a change in transport.

\paragraph{The position law and the Fermi gas.}
Under Hypothesis~\ref{scale:row}, Theorem~\ref{scale:packet}
gives a mixture of Gaussians for the limiting position law as
the coupling tends to zero and the time increases. At fixed weak
disorder, if the Fermi level lies in either conductivity interval
of Theorem~\ref{main:windows}, the entropy of a cube divided by the
area of one face converges in $L^1$ to a finite constant
(Corollary~\ref{ent:actual}). The joint limit as the cube grows
and the disorder vanishes requires Hypothesis~\ref{ent:input}.

\subsection{Transport at fixed disorder}
\noindent
\begingroup\small\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.225\linewidth}>{\raggedright\arraybackslash}p{.38\linewidth}>{\raggedright\arraybackslash}p{.34\linewidth}@{}}
\toprule
Site law & Conclusion in Lean & Further question\\
\midrule
\eqref{intro:law}, $0<p<1/6$ & $M(t)/t\to D\in(0,\infty)$ at weak fixed disorder
& Is the limit finite and positive at $p=1/6$?\\[3pt]
Bounded density of compact support & Positive finite $\sigma(E)$ on two windows and $\liminf M(t)/t>0$
& Can one control the rest of the band at the same coupling?\\[3pt]
Uniform & The preceding bounds and $M(t)=o(t^2)$
& Is $M(t)=O(t)$ and does $M(t)/t$ converge?\\[3pt]
Gaussian & $M(t)=t^{1+o(1)}$ at weak fixed disorder
& Does $M(t)/t$ converge to a finite positive value?\\[3pt]
Two-valued & $M(t)=o(t^2)$ for every nonzero coupling
& Is there a conducting interval at weak fixed disorder?\\[2pt]
\bottomrule
\end{tabular}
\endgroup

\smallskip\noindent
The first four rows refer to $d\ge3$ and sufficiently small fixed
$\lambda>0$. The last bound holds for every $d\ge1$. Appendix~\ref{app:lean}
gives the corresponding statements in Lean and the sources of the
finite-volume estimates.

\subsection{Earlier work}

In the weak-disorder limit one lets $\lambda$ tend to zero as
$t$ increases. Erd\H os, Salmhofer and Yau~\cite{ESY} proved
diffusion on time scales beyond the kinetic scale of the linear
Boltzmann equation. For Gaussian disorder, Fu and
Wang~\cite[Corollary~1.7]{FuWang} obtained a finite positive limit
of $\lambda^2 M(t)/t$ for a particle started at the origin, provided
$\lambda^2t\to\infty$ and $t\le\lambda^{-A}$ for any fixed $A>2$.

For uniform disorder Goel~\cite[Theorems~1.1 and~1.2]{Goel}
considered a particle with a smooth energy filter supported in an
interval near the bottom of the free band. He obtained a mixture of
Gaussians in the weak-disorder limit with $\lambda^2t\to\infty$ and
no upper restriction on $t$. For small fixed $\lambda$ he showed
that a positive fraction of the averaged mass is at distances of
order $\sqrt t$ at every sufficiently large time. In the same band he
obtained a lower bound of order $\lambda^{-2}$ for the regularised
conductivity.

For the uniform law on $[-1,1]$ and the initial state $\delta_0$,
Goel~\cite[Corollary~6.1]{Goel} proved that
$\liminf M(t)/t>0$. Bassett~\cite[Theorem~III]{Bassett} proved that
a positive fraction of the averaged mass is at distances of order
$\sqrt t/\lambda$ for every $t\ge41\lambda^{-8}$ at sufficiently
small fixed $\lambda$. Neither lower bound controls the contribution
to $M(t)$ of the mass at much larger distances.

The finite-volume estimates in Sections~\ref{sec:windows}
and~\ref{sec:diffusion} use the construction of OpenAI~\cite{OpenAI}
and Xu's formalisation~\cite{Xu}. Yang and Yin~\cite{YangYin}
proved bulk delocalisation and universality on growing tori in a
range of couplings depending on the side length. In
\eqref{intro:main} and \eqref{win:twolimits} the lattice is infinite
and the coupling is fixed.
\clearpage
\section{The current measure and the time variable}\label{sec:current}
\subsection{The two energy variables}
In this section $A$ is the nearest-neighbour adjacency matrix of $\Z^d$,
$H=A+\lambda V$, and $U_t=\exp(-\ii tH)$. The real site variables
are finite almost surely. Even for unbounded $V$, the operator is
self-adjoint on the domain of multiplication by $\lambda V$, since
$A$ is bounded. Unless a law is specified, the arguments in this
section require only stationarity. Write $X_u\delta_x=(u\cdot x)\delta_x$
and $v_u=\ii[H,X_u]=\ii[A,X_u]$ for $|u|=1$. The last identity,
initially on the finitely supported vectors, gives a bounded velocity.

For a bounded covariant operator field $B$ put
$\tau(B)=\E\langle\delta_0,B\delta_0\rangle$. Covariance means that
translating the field and the site indices together leaves matrix
elements unchanged. To see that $\tau$ is a trace, expand
$\tau(BC)$ over an intermediate site $x$ and translate by $-x$.
Summing gives $\tau(CB)$, with absolute convergence by
Cauchy--Schwarz. Identify fields that agree almost surely and
complete the bounded covariant fields in the inner product
$\langle B,C\rangle=\tau(B^*C)$. On this Hilbert space, left and
right multiplication by the spectral projections $P$ of $H$ give
two commuting projection-valued measures. Their joint spectral measure on $v_u$ is
the current--current correlation measure
(see Schulz-Baldes and Bellissard~\cite[Section~2.7, (19)]{SB}),
\begin{equation}\label{eq:current}
 \mathcal M_u(I\times J)=\tau\big(P(I)v_uP(J)v_u\big).
\end{equation}
This positive measure is symmetric since $\tau$ is a trace. Its mass is
$\tau(v_u^2)=2\sum_j u_j^2=2$. For iid sites, coordinate reflections
annul the mixed terms in $u$, and coordinate permutations make
the diagonal terms equal. Both $\mathcal M_u$ and
$m_u(t)=\E\|X_uU_t\delta_0\|^2$ are then independent of the unit
vector $u$, and $M(t)=d\,m_u(t)$.

For the relation between this measure and the Kubo formula see
Combes, Germinet and Hislop~\cite{CGH}. Bouclet, Germinet, Klein
and Schenker~\cite{BGKS} give a treatment of linear response, and
Klein, Lenoble and M\"uller~\cite{KLM} relate the conductivity
measure to velocity correlations in the localised regime.
We use two regularisations. For $h>0$ put
$P_h(s)=h/(s^2+h^2)$ and $G=(H-E-\ii h)^{-1}$. Define
\begin{align}
 K_h(E)&=\int P_h(x-E)P_h(y-E)\,\dd\mathcal M_u(x,y)
             = h^2\E\|X_uG\delta_0\|^2, \label{eq:kh}\\
 \sigma_h^0(E)&=\int_{\min(x,y)<E<\max(x,y)}
     \frac{P_h(x-y)}{|x-y|}\,\dd\mathcal M_u(x,y).
      \label{eq:sharp}
\end{align}
The last equality in \eqref{eq:kh} follows from
$[X_u,G]=-\ii Gv_uG$ and $X_u\delta_0=0$.
One can first truncate $X_u$ as in Section~\ref{sec:nonballistic}.
The integral in \eqref{eq:sharp} counts both possible orders of
$x$ and $y$ and omits the diagonal.
We write $\sigma(E)$ for the common limit of $K_h(E)/\pi$ and
$\sigma_h^0(E)$ where the two limits exist and agree. The integral of $K_h$ over all energies determines the growth of
the second moment under the conditions below. To obtain $\sigma(E)$
at a given energy we shall also need the estimates of
Section~\ref{sec:windows}.

\subsection{The second moment without time averaging}
Let $\nu_u$ be the image of $\mathcal M_u$ under
$(x,y)\mapsto\omega=x-y$. Put $F(h)=\int_\R K_h(E)\dd E$ and
$C(s)=F(s/2)/\pi$.
\begin{proposition}\label{prop:timegap}
For $t\ge0$ and $s>0$,
\begin{align}
 m_u(t)&=\int_\R\frac{4\sin^2(t\omega/2)}{\omega^2}\dd\nu_u(\omega),
        \label{eq:sinkernel}\\
 C(s)&=\int_\R\frac{s}{s^2+\omega^2}\dd\nu_u(\omega)
       =\frac{s^2}2\int_0^\infty e^{-st}m_u(t)\dd t .\label{eq:timegap}
\end{align}
The first kernel equals $t^2$ at zero. For any finite $L$,
\begin{equation}\label{eq:ordinary}
 \lim_{s\downarrow0} C(s)=L
 \quad\Longleftrightarrow\quad
 \lim_{t\to\infty}\frac{m_u(t)}t=2L
 \quad\Longleftrightarrow\quad
 \lim_{T\to\infty}\frac{1}{T^2}\int_0^T m_u(t)\dd t=L .
\end{equation}
In particular, $F(h)\to b$ if and only if $m_u(t)/t\to 2b/\pi$.
The equivalences apply to the two kernels of any finite positive
measure on the frequency line.
\end{proposition}
\begin{proof}
In the Hilbert space of covariant fields, the squared norm of
$\int_0^t U_r^*v_uU_r\dd r$ equals $m_u(t)$ by the integrated
commutator identity. The spectral multiplier on $v_u$ is
$\int_0^t e^{\ii r(x-y)}\dd r$. This proves \eqref{eq:sinkernel}.
The convolution formula $\int P_h(x-E)P_h(y-E)\dd E=\pi P_{2h}(x-y)$
gives the first equality in \eqref{eq:timegap}. Integrating
\eqref{eq:sinkernel} against $e^{-st}$ gives the other equality.
In the original variables this reads
\begin{equation}\label{eq:parseval}
 \int_\R h^2\E\sum_x(u\cdot x)^2|G_{x0}|^2\dd E
   =2\pi h^2\int_0^\infty e^{-2ht}m_u(t)\dd t .
\end{equation}
It also follows by Plancherel from the one-sided Fourier transform of
$\ii e^{-ht}U_t$, site by site.

Suppose $C(s)\to L$ as $s\downarrow0$. This bounds $C$ near
zero, and elsewhere we use $C(s)\le\nu_u(\R)/s$. With $z=t\omega$,
\[
 \left(\frac{\sin(z/2)}{z/2}\right)^2
 \le\min(1,4/z^2)\le\frac5{1+z^2},
 \qquad m_u(t)/t\le5C(1/t).
\]
Write $p(t)=\sqrt{m_u(t)}$. The triangle inequality in $L^2(\nu_u)$
for the integrated exponentials gives $|p(t)-p(r)|\le p(|t-r|)$.
Consequently $p(Tt)/\sqrt T$ is bounded by $c\sqrt t$ and is
equi-H\"older of order $1/2$. Every sequence $T\to\infty$ admits
a locally uniformly convergent subsequence. By \eqref{eq:timegap}, the Laplace transform of $m_u(Tt)/T$
at $b>0$ is $2C(b/T)/b^2$. By domination and uniqueness
of the Laplace transform the square of every subsequential limit
is $2Lt$. Evaluation at $t=1$ gives the ordinary limit.

Integrating the limit for $m_u(t)/t$ gives the last limit in \eqref{eq:ordinary}. Conversely,
if $B(t)=\int_0^t m_u(r)\dd r$ satisfies $B(t)/t^2\to L$, then
$B(t)=O(t^2)$ globally, using $m_u(t)\le t^2\nu_u(\R)$ near zero.
Integration by parts gives
$C(s)=\frac12\int_0^\infty e^{-v}s^2B(v/s)\dd v$.
Dominated convergence proves $C(s)\to L$.
\end{proof}

\subsection{A lower bound for the time average}
\begin{proposition}\label{prop:average}
For every $T>0$,
\[
 \frac{\sqrt5}3C(\sqrt5/T)\le
 \frac1{T^2}\int_0^T m_u(t)\dd t\le
 \frac6{\sqrt5}C(\sqrt5/T).
\]
Thus if $\liminf_{h\downarrow0} K_h(E)/\pi\ge b(E)\ge0$ almost
everywhere on $J$, with $b$ measurable, the lower limit of this
time average is at least $(\sqrt5/3)\int_J b(E)\dd E$.
For iid sites multiply the bound by $d$ for the radial moment.
\end{proposition}
\begin{proof}
For $z=T\omega$ the time-averaged kernel is $2T(1-\sin z/z)/z^2$.
Use
\[
 \frac56\le\frac{5+z^2}{z^2}\left(1-\frac{\sin z}z\right)\le3 .
\]
For $0\le z\le\pi$ the first two nonzero terms of the alternating
series give the lower estimate $5/6+z^2(15-z^2)/120$ for the middle
expression. For $\pi\le z\le6$ use $\sin z\le0$, and afterwards
$\sin z/z\le1/6$. For the upper estimate use $1-\sin z/z\le z^2/6$
up to $3$, and $1+1/z$ thereafter. Integrate and apply Fatou's lemma.
\end{proof}
The time average in this proposition is useful even without control
of the tails in energy. A pointwise lower bound in time requires more
information. The proof in Section~\ref{sec:windows} isolates a
positive part of the current for which the limit exists.

\subsection{A bound at a prescribed time}
The following comparison explains how control of the energy integral
on a range of scales gives a lower bound at a single time.
\begin{lemma}[Reciprocal bounds]\label{lem:reciprocal}
For every $T>0$ and $0<\delta\le1$,
\begin{equation}
 \delta\big(C(\delta/T)-\tfrac{19}{18}\delta C(1/T)\big)
      \le \frac{m_u(T)}{T}\le 5C(1/T).
 \label{eq:gap-two-scale}
\end{equation}
If $C(s)\ge k>0$ for $0<s\le1/T$, then
\begin{equation}
 \frac{9k^2}{38\,C(1/T)}
        \le \frac{m_u(T)}T\le 5C(1/T).
 \label{eq:gap-product}
\end{equation}
\end{lemma}
\begin{proof}
Write $z=T\omega$ and $w=z^2$. The kernel of $m_u(T)/T$ is
$T(\sin(z/2)/(z/2))^2$, bounded above by
$T\min(1,4/w)\le5T/(1+w)$, with the continuous interpretation
at zero. On $0\le w\le18$ the cubic lower
bound for $\sin(|z|/2)$ gives
\[
 \left(\frac{\sin(z/2)}{z/2}\right)^2
    \ge (1-w/24)^2\ge\frac{1}{1+w}\ge\frac{\delta^2}{w+\delta^2}.
\]
Here $576((1+w)(1-w/24)^2-1)=w((18-w)(29-w)+6)$.
For $w\ge18$ we have $(1+w)/(w+\delta^2)\le19/18$.
The kernel of $\delta C(\delta/T)$ is $T\delta^2/(w+\delta^2)$,
so integration gives \eqref{eq:gap-two-scale}. Taking
$\delta=9k/(19C(1/T))\le1$ yields \eqref{eq:gap-product}.
\end{proof}
\section{Absence of ballistic motion}\label{sec:nonballistic}

Bassett~\cite[Theorem~II and Appendix~B]{Bassett} proved the
following result for a class of stationary operators which includes
the Anderson model. We give a proof for the lattice using a change
of the potential at one site. For the passage to all times in
Corollary~\ref{nb:quenched} we prove a maximal inequality directly.

\begin{theorem}\label{main:nonballistic}
Let $d\ge1$ and $H=A+\lambda V$ on $\ell^2(\Z^d)$, where the $V_x$
are independent with a common probability law on $\R$ that is not a
point mass. Fix $\lambda\ne0$. For every unit vector $u$,
\begin{equation}\label{nb:conclusion}
 \lim_{|t|\to\infty}\frac{m_u(t)}{t^2}
 =\lim_{|t|\to\infty}\frac{M(t)}{t^2}=0,
 \qquad
 \mathcal M_u\bigl(\{(E,E):E\in\R\}\bigr)=0 .
\end{equation}
No moment or density assumption on the site law is required.
\end{theorem}

For discrete Schr\"odinger operators with pure point spectrum,
Simon~\cite[Theorem~1.2]{Simon1990} proved the subquadratic bound for
each initial vector of finite second moment. In Theorem~\ref{main:nonballistic}
the spectrum can be of any type. The mass of the diagonal in
\eqref{nb:conclusion} is the squared norm of the component of
$v_u$ invariant under the time evolution, as we shall see below.
Klein and M\"uller~\cite[Remark~6]{KM} discussed whether this
component vanishes for the Anderson model.

The lattice assumption is important.
On regular rooted trees Aizenman and Warzel~\cite[Theorem~I.1]{AizenmanWarzel2012}
proved a ballistic spreading bound for states $f(H)\delta_0$ supported
in the absolutely continuous spectrum under their hypotheses on $f$
and the potential. Their bound averages over disorder and over time
with an exponential weight.

\subsection{Changing the potential at one site}

Write $U_t=e^{-\ii tH}$, $X=X_u$ and $v=\ii[H,X]=\ii[A,X]$.
For $t\ne0$ the bounded mean velocity operator is
\begin{equation}\label{nb:B}
 B_t=\frac1t\int_0^t U_s^*vU_s\,\dd s,\qquad
 t B_t=U_t^*XU_t-X\quad\text{on }\operatorname{Dom}X .
\end{equation}
To check the domain in \eqref{nb:B}, truncate $X$ at $\pm R$. The resulting
multiplication operator preserves $\operatorname{Dom}H$, and its
commutator with $H$ is bounded uniformly in $R$ by the finite
hopping range. These commutators converge strongly to $[H,X]$,
as one sees first on finitely supported vectors. Integration and
strong convergence give the identity, including invariance of
$\operatorname{Dom}X$ under $U_t$.

Fix a site $x$, put $e=\delta_x$ and let $H'=H+a|e\rangle\langle e|$
for $a\in\R\setminus\{0\}$. Use primes for the quantities attached to
$H'$. The two velocities $v$ and $v'$ coincide. Inner products are
linear in the second variable.

\begin{lemma}\label{nb:one}
Suppose $T_n\to+\infty$ and that in the strong operator topology
\[
 B_{T_n}, B_{-T_n}\longrightarrow Q,\qquad
 B'_{T_n}, B'_{-T_n}\longrightarrow Q'.
\]
Then $Qe=Q'e=0$.
\end{lemma}

\begin{proof}
The limits are bounded and self-adjoint. Translating the interval of
integration gives
$\|U_b^*B_t U_b-B_t\|\le 2|b|\|v\|/|t|$.
Thus $Q$ commutes with every $U_b$, and $Q'$ with every $U'_b$.
For conjugation $C$ in the site basis, reality of $H$ gives
$CU_t C=U_{-t}$ and $CvC=-v$. It follows that
$CB_t C=-B_{-t}$ and $CQC=-Q$, with the same identities for $H'$.
Set $\alpha=Qe$ and $\beta=Q'e$. Both are odd under $C$.

Time reversal gives
$\langle Cp,U_t Cq\rangle=\langle q,U_t p\rangle$.
Taking $p=\alpha$, $q=e$ and using commutation with $Q$, we obtain
\[
 \langle e,U_t\alpha\rangle
 =-\langle\alpha,U_t e\rangle
 =-\langle e,U_t\alpha\rangle .
\]
Thus $\langle e,U_t\alpha\rangle=0$ for all $t$.
Likewise $\langle e,U'_t\beta\rangle=0$. Duhamel's formula
\[
 (U'_t-U_t)p=-\ii a\int_0^t U'_{t-s}e\,\langle e,U_s p\rangle\,\dd s
\]
and its version with the operators interchanged show that the two
evolutions agree on both $\alpha$ and $\beta$.

We next compare the two mean velocities. For any vectors $p,q$,
\[
 \langle U'_t q,U_t B_t p\rangle-
 \langle U'_t B'_t q,U_t p\rangle\longrightarrow0
 \qquad (|t|\to\infty).
\]
For $p,q\in\operatorname{Dom}X$ the terms involving the final
position cancel by \eqref{nb:B}, leaving a difference of modulus
at most $(\|q\|\|Xp\|+\|Xq\|\|p\|)/|t|$. Uniform boundedness of the
two mean velocities gives the assertion by density.
Whenever $U_t p=U'_t p$ for all $t$, we therefore have
\begin{equation}\label{nb:transport}
 \lim_{n\to\infty}\langle U'_{\pm T_n}q,U_{\pm T_n}Qp\rangle
   =\langle Q'q,p\rangle
\end{equation}
for either sign.

Put
\[
 z(s):=\langle e,U_s Q\beta\rangle
  =\langle\alpha,U_s\beta\rangle
  =\langle\beta,U_s\alpha\rangle
  =\langle\beta,U'_s\alpha\rangle
  =\langle e,U'_s Q'\alpha\rangle .
\]
The middle symmetry uses time reversal and the oddness of both
vectors. Since the perturbation is bounded, Duhamel's formula gives
\[
 \langle U'_T Q'\alpha,U_T Q\beta\rangle
 -\langle U'_{-T}Q'\alpha,U_{-T}Q\beta\rangle
     =\ii a\int_{-T}^{T}|z(s)|^2\,\dd s .
\]
By \eqref{nb:transport} with $p=\beta$ and $q=Q'\alpha$, the left
side tends to zero along $T_n$. Nonnegativity and continuity imply
$z(s)=0$ for all $s$. Hence the two evolutions also agree on
$Q\beta$. In \eqref{nb:transport} take $p=\beta$, $q=e$.
The inner product on the left now equals
$\langle e,Q\beta\rangle=z(0)=0$, whereas the right side is
$\|\beta\|^2$. Interchanging $H$ and $H'$ gives $\alpha=0$.
\end{proof}

\subsection{A common sequence in both time directions}

\begin{proof}[Proof of Theorem~\ref{main:nonballistic}]
For a bounded covariant operator field $F$, write
$\tau(F)=\E\langle\delta_0,F\delta_0\rangle$ and
$\|F\|_{2,\tau}^2=\tau(F^*F)$. Stationarity gives
$\E\|F\delta_x\|^2=\|F\|_{2,\tau}^2$ for every $x$.
This applies to $B_t$ since the velocity is translation invariant.
Put
\[
 b_t(r)=\frac1t\int_0^t e^{\ii sr}\,\dd s .
\]
The spectral representation of the joint current yields
\[
 \|B_t-B_s\|_{2,\tau}^2=
 \iint |b_t(E-E')-b_s(E-E')|^2\,\dd\mathcal M_u(E,E') .
\]
In fact conjugation of $v$ multiplies its two spectral variables by
$e^{\ii t(E-E')}$. Each $b_t$ is bounded by one and tends to
$\ind_{\{0\}}$ in both time directions. Dominated convergence for
the finite measure $\mathcal M_u$ makes the two families Cauchy
with a common limit in the tracial Hilbert space.

Choose a deterministic increasing sequence $T_n\to\infty$ with
\[
 \sum_n\bigl(\|B_{T_{n+1}}-B_{T_n}\|_{2,\tau}
           +\|B_{-T_n}-B_{T_n}\|_{2,\tau}\bigr)<\infty .
\]
By Cauchy--Schwarz and Tonelli, almost surely the corresponding
series of vector norms converges on every $\delta_x$ simultaneously.
Since $\|B_t\|\le\|v\|$, the two sequences converge strongly to a
common limit $Q_\omega$ on this event.

Fix $x$ and condition on all sites except $x$. For almost every
exterior configuration, the set of values at $x$ for which the
two limits exist and agree has full measure under the common site law.
This set contains at least two values. For each value in the set,
compare it with a different one there. The change in the diagonal is
nonzero because $\lambda\ne0$. Lemma~\ref{nb:one} gives
$Q_\omega\delta_x=0$. Intersecting over the lattice gives
$Q_\omega=0$ almost surely.

Bounded convergence along $T_n$ and the Cauchy property now give
$\|B_t\|_{2,\tau}\to0$ as $|t|\to\infty$. Finally
\[
 \frac{m_u(t)}{t^2}=\|B_t\|_{2,\tau}^2
  =\iint |b_t(E-E')|^2\,\dd\mathcal M_u(E,E') .
\]
The first equality uses $X\delta_0=0$. Dominated convergence
identifies the limit with the diagonal mass, and summing the
directional limits over the coordinate axes gives the radial result.
\end{proof}

The only use of independence in this last step is to identify the
conditional law at $x$. As in~\cite[Appendix~B]{Bassett}, the same
argument works for a stationary field if, given all other sites,
this conditional law is almost surely not a point mass. The formal
statement here assumes iid potentials.

\subsection{Convergence for individual realisations}

\begin{corollary}\label{nb:quenched}
Under the hypotheses of Theorem~\ref{main:nonballistic} there is
one event of probability one on which $B_t\to0$ strongly as
$|t|\to\infty$ in every direction. On this event, for every
$z\in\R^d$, $p>0$ and $\psi\in\ell^2(\Z^d)$ with
$\sum_x |x-z|^p|\psi(x)|^2<\infty$,
\begin{equation}\label{nb:moments}
 \lim_{|t|\to\infty}\sum_x
 \left(\frac{|x-z|}{|t|}\right)^p |(U_t\psi)(x)|^2=0 .
\end{equation}
For measurable random initial vectors the conclusion holds also
in expectation if the squared norm and the initial moment have
finite expectations.
\end{corollary}

\begin{proof}
To pass from the almost sure subsequence to all times we need a
maximal estimate. For any bounded positive covariant field $F$,
any $x$ and $a>0$, we claim
\begin{equation}\label{nb:maximum}
 \Pp\left\{\sup_{n\ge1}\frac1n
       \sum_{j=0}^{n-1}\langle U_j\delta_x,FU_j\delta_x\rangle>a\right\}
 \le \frac4{a^2}\tau(F^2).
\end{equation}
For $1\le n\le N$ let $P_n$ be the diagonal projection onto the
sites where the average first exceeds $a$ at length $n$.
These are mutually orthogonal covariant projections.
Write $\rho=\sum_n\tau(P_n)$ for the probability of an exceedance
by $N$ at a fixed site. With
\[
 Y=\sum_{n=1}^N\frac1n\sum_{j=0}^{n-1}U_jP_nU_j^* ,
 \qquad f_{nm}(r)=\tau(P_nU_r^*P_mU_r),
\]
traciality gives $a\rho\le\tau(FY)$ and
\[
 \tau(Y^2)=\sum_{n,m=1}^N\frac1{nm}
       \sum_{j=0}^{n-1}\sum_{k=0}^{m-1}f_{nm}(j-k).
\]
We have $f_{nm}\ge0$ and $\sum_m f_{nm}(r)\le\tau(P_n)$.
For $m\le n$ each sum over $j$ is at most
$\sum_{r=-n}^{n-1} f_{nm}(r)$, independently of $k$.
Summing first over $k$ and then over $m\le n$ bounds this part
by $2\rho$. By symmetry $\tau(Y^2)\le4\rho$.
Cauchy--Schwarz and $N\to\infty$ give \eqref{nb:maximum}.

Set $D(t)=tB_t$, $D(0)=0$ and $L=\|v\|$. The operator $D$ is
$L$-Lipschitz. For positive integers $K,n$, summing the identity
$D(j+K)-D(j)=U_j^*D(K)U_j$ gives
\[
 \sum_{j=0}^{n-1}U_j^* B_K U_j
  =\frac1K\sum_{\ell=0}^{K-1}\bigl(D(n+\ell)-D(\ell)\bigr).
\]
The right side differs from $D(n)$ by at most $2LK$ in norm.
Apply \eqref{nb:maximum} with $F=B_K^2$, $a=\epsilon^2/4$.
Off the event on its left, Cauchy--Schwarz bounds the norm of the
left side of the last display on $\delta_x$ by $n\epsilon/2$.
Taking $n=\lfloor t\rfloor$ adds at most $L$ to the error, so
\[
 \Pp\{\exists t\ge1:\ t\epsilon\ge2L(2K+1),\
                  \|B_t\delta_x\|>\epsilon\}
 \le \frac{64 L^2}{\epsilon^4}\|B_K\|_{2,\tau}^2 .
\]
Here $\tau(B_K^4)\le L^2\tau(B_K^2)$, and the event is measurable
by continuity in $t$. As $K\to\infty$ the bound tends to zero.
Thus exceedances at arbitrarily large positive times have probability
zero. Repeat for the reversed group and intersect over positive rational
$\epsilon$, all sites and the coordinate directions. Uniform boundedness,
density and linearity in $u$ give simultaneous strong convergence.

For finite initial second moment, \eqref{nb:B} now gives
\eqref{nb:moments} at $p=2$ by summing the coordinate bounds
\[
 \frac{\|(X-u\cdot z)U_t\psi\|}{|t|}
 \le \|B_t\psi\|+\frac{\|(X-u\cdot z)\psi\|}{|t|}.
\]
To handle arbitrary $p>0$, fix $T\ge1$ and let
$w_R(x)=(1+\min(|x-z|,R)/T)^{p/2}$.
On each hopping bond the ratio of the two weights differs from one
by at most $C_p/T$. Conjugation by $w_R$ preserves the multiplication
domain and changes $H$ by a bounded operator of norm at most
$C_{p,d}/T$, independently of $R$ and the potential.
Duhamel's formula and Gronwall's inequality bound
$\|w_R U_t w_R^{-1}\|$ by $e^{C_{p,d}}$ for $|t|\le T$.
Letting $R\to\infty$ gives
\[
 \sum_x (1+|x-z|/T)^p |(U_t\psi)(x)|^2
 \le e^{2C_{p,d}}\sum_x(1+|x-z|/T)^p|\psi(x)|^2 .
\]
Take $T=|t|\ge1$. For finitely supported $\psi$, the second moment
bound implies that the mass where $|x-z|/T>\delta$ tends to zero
for every $\delta>0$. On that set use Cauchy--Schwarz with the last
display at exponent $2p$. On the complement the scaled moment is
at most $\delta^p\|\psi\|^2$. Sending $\delta$ to zero proves
\eqref{nb:moments} for finite support. The same display at exponent
$p$ controls the error of finite truncation uniformly in $T$, and
gives integrable domination for the assertion in expectation.
\end{proof}
\section{Conductivity on two energy windows}\label{sec:windows}

Here the common law $\nu$ of the independent $V_x$ satisfies
$\nu([-R,R])=1$ and $\nu\le B\,\dd x$ for finite $R,B$.
We impose no positive lower bound on the density. Write $a=\E V_0$,
$s^2=\operatorname{Var} V_0$ and $g=\lambda s$. The density
assumption implies $s>0$. For fixed inward distances
$0<\alpha<\beta<2$ define the pair of closed intervals
\begin{equation}\label{win:intervals}
 W=\lambda a+
 \bigl([-2d+\alpha,-2d+\beta]\cup[2d-\beta,2d-\alpha]\bigr).
\end{equation}
The shift $\lambda a$ accounts for the mean of the potential.
For a centred law the intervals are independent of $\lambda$.

\begin{theorem}\label{main:windows}
Let $d\ge3$. At every sufficiently small fixed $\lambda>0$,
depending on $d,\nu,\alpha,\beta$, there is an upper semicontinuous
function $\sigma$ on $W$ such that
\begin{equation}\label{win:twolimits}
  \lim_{h\downarrow0}\frac{K_h(E)}{\pi}
  =\lim_{h\downarrow0}\sigma_h^0(E)=\sigma(E)
  \qquad(E\in W),\qquad
  0<\inf_W\sigma\le\sup_W\sigma<\infty .
\end{equation}
The limits are independent of the unit direction $u$.
Both convergences also hold in $L^p(W,\mu)$ for every finite Borel
measure $\mu$ on $W$ and $0<p<\infty$.
\end{theorem}

For example, in dimension three and for a law of mean zero, the intervals $[-5,-4.5]$
and $[4.5,5]$ are admissible. One may choose $\alpha$ arbitrarily
close to zero and $\beta$ arbitrarily close to two before choosing
the coupling. The upper bound on $\lambda$ may tend to zero in either case.

\subsection{The estimates on a torus}
We use two plane waves to obtain a lower bound for $K_h(E)$
along a sequence of values of $h$. A comparison at two different
values of $h$ then gives convergence. To identify the limit of
$\sigma_h^0(E)$ we also need a bound for the product of two
resolvents in the same half-plane.

Let $\Lambda_m$ be the periodic cube of side $L_m=4^{20m}$ and
cardinality $N=L_m^d$. On the cube take independent site potentials with law $\nu$
and coupling $\lambda$.
Fix a coordinate $j$ and write $G_{h,E}=(H_{\Lambda_m}-E-\ii h)^{-1}$.
With $\xi=2\pi/L_m$ put
\[
  w_m(v)=2(1-\cos(\xi v_j))/\xi^2 .
\]
For small $h>0$ set $m(h)=\lfloor\log_4(h^{-2})\rfloor$. On
$\Lambda_{m(h)}$ define
\begin{align}
 Q_h(E)&=\frac{h^2}N\,\E\sum_{x,y}w_{m(h)}(x-y)
                         |G_{h,E}(x,y)|^2, \label{win:qdef}\\
 S_h(E;b,c)&=\frac{h^2}N\,\E\sum_{x,y}w_{m(h)}(x-y)
              G_{h,E+bh}(x,y)G_{h,E+ch}(x,y).\label{win:sdef}
\end{align}
The two factors in \eqref{win:sdef} use the same site values and
there is no complex conjugation.

The plane waves use a different frequency and a different relation
between volume and height. For $0<g<1$ put
\[
  \eta_m=g^2 4^{\lfloor\log_4(g^{-2})\rfloor-m},\qquad
  q_m=\frac{\pi}{2\cdot 2^m},\qquad
  f_1(x)=\cos(q_m x_j),\quad f_2(x)=\sin(q_m x_j).
\]
Thus $4^{-m}/4<\eta_m\le4^{-m}$. The period $4\cdot2^m$
divides $L_m$ for $m\ge1$. Write $[f,T]$ for the commutator
of multiplication by $f$ with a matrix $T$. We write
$\|T\|_{\HS}$ for the Hilbert--Schmidt norm, so
$\|T\|_{\HS}^2=\sum_{x,y}|T_{xy}|^2$.

\begin{proposition}[Finite-volume estimates]\label{prop:windowinputs}
Under the assumptions of Theorem~\ref{main:windows}, for all
sufficiently small fixed positive couplings the following hold.
\begin{enumerate}
\item For each $E\in W$ and all sufficiently large $m$, except
on a set of probability at most $e^{-m}$, there are a set
$A_0\subset\Lambda_m$ of at least $N/2$ sites and a diagonal
matrix $\Gamma$ supported on $A_0$, with
$|\Gamma_{xx}|\le C$ and $\im\Gamma_{xx}\ge 1/C$ on $A_0$, such that the
compression $T$ of $(H_{\Lambda_m}-E-\eta_m \Gamma)^{-1}$ to $A_0$ satisfies
\begin{equation}\label{win:wave}
  1\le C'\frac{\eta_m}N\sum_{\ell=1}^2\|[f_\ell,T]\|_{\HS}^2 .
\end{equation}
Here the constants are independent of $E,m$, and the threshold
in $m$ may depend on $E$.
\item For every $R_0<\infty$ with $R_0>0$ there are $C_0,\gamma>0$
such that, for all sufficiently small $h>0$, all $E\in W$ and all
$|b|,|c|\le R_0$,
\begin{align}
  Q_r(E+br)&\le Q_h(E+ch)+C_0h^\gamma
           &&(h^{10000}\le r\le h^{100}), \label{win:compare}\\
  |S_h(E;b,c)|&\le C_0h^\gamma .\label{win:cancel}
\end{align}
\end{enumerate}
\end{proposition}

\begin{proof}[Derivation from the finite-volume bounds]
Appendix~\ref{app:lean} lists the proofs of the multiscale bounds.
We explain how the normalisation, the intervals and the sizes of
the tori in those bounds give \eqref{win:wave}--\eqref{win:cancel}.

Use the centred variable $Y=(V_0-a)/s$ with coupling $g$ and
energy $E-\lambda a$. Multiplying $\delta_x$ by $(-1)^{|x|_1}$
changes the sign of the hopping, both on the lattice and on a
torus of even side length. For the
lower interval, choose $\alpha'<\alpha$ positive and
$\beta<\beta'<2$. The free estimates use a margin
$\min\{(2-\beta')/10,10^{-3}\}$. Writing $\delta$ for this margin, we have $2-10\delta\ge\beta'$.
The lower interval therefore lies strictly inside the range of
the estimates. We fix the margin before choosing $g$.

The construction uses the finite-volume iteration
of OpenAI~\cite{OpenAI} and Xu's formalisation~\cite{Xu}.
For the general density one first splits the law of $Y$ as
$(1-p)\rho_0+p\rho_1$ at a fixed small $p>0$, preserving mean zero
and variance one in both components. The first component admits
a representation by successive conditional means $Y_n$ with
$Y_0=0$ and conditional remaining variance $4^{-n}$. Let $\mathcal F_n$ denote the information available at step $n$
and put $\Delta Y_n=Y_{n+1}-Y_n$. Then
\[
 \E(\Delta Y_n\mid\mathcal F_n)=0,\qquad
 \E((\Delta Y_n)^2\mid\mathcal F_n)=3\cdot4^{-n-1},\qquad
 |\Delta Y_n|\le C(n+1)^2 2^{-n}.
\]
The two conditional moment identities follow by the tower law and
variance decomposition. The construction of the split and the
bound on the increments are part of the formal proof. We sample the second component separately at the outset.
The resulting joint law of the site values is the original product law.

The plane-wave estimate uses the finite transport bound for
the normalised law. It gives the inverse on the active sites with
the two commutators in \eqref{win:wave}, and with a common constant
$C'=24 L C^2$ for a fixed comparison constant $L$. The two tests
are the real and imaginary parts of the character of frequency
$q_m$. In particular the shift $2^m$ advances its phase by $\pi/2$.
The bound concerns the inverse with damping restricted to $A_0$.
We remove that restriction below.

For \eqref{win:compare}, the smaller height $r$ determines the
size of the common torus and the larger height $h$ determines the
stage of the iteration at which we compare the two resolvents.
The respective depths are
\[
  m(r),\qquad
  \left\lfloor\frac{m(h)}{2\cdot10^{15}(d+1)^2}\right\rfloor.
\]
At each step choose an index among the remaining sites. Given
this index and the preceding choices, the next increment of
$gY_n$ has mean zero and variance $3g^2 4^{-n-1}$. The stopped
sums include the increment at which stopping occurs. For
\eqref{win:cancel} both heights equal $h$ and the site values
are sampled in the same order in the two factors. The comparison
for $Q$ holds for any choice of depth with $L_{m(h)}h^3\ge1$
eventually, and the bound for $S$ holds on every such torus.
The depth chosen in \eqref{win:qdef}--\eqref{win:sdef} satisfies
this since $4^{m(h)}>h^{-2}/4$. The finite-volume transfers use
the error estimate in Lemma~\ref{win:transfer} below. Taking the
smaller of the two exponents gives \eqref{win:compare} and
\eqref{win:cancel}.

Finally, apply the lower-interval estimates to $-V$.
Conjugating by the alternating sign and reversing the operator
sign reflects the spectrum. In the resolvent this operation takes
the complex conjugate at the reflected real energy, up to a sign
and the parity factors. These factors cancel in both products.
For \eqref{win:wave} one replaces $\Gamma$ by $-\overline{\Gamma}$.
Taking the smaller coupling threshold for the two laws proves
the assertion on $W$ without a symmetry assumption on $\nu$.
\end{proof}

\subsection{Returning to the physical resolvent}

Put $G^\infty_{h,E}=(H-E-\ii h)^{-1}$ and define
\[
  S_h^\infty(E;b,c)=h^2\E\sum_x(u\cdot x)^2
            G^\infty_{h,E+bh}(x,0)G^\infty_{h,E+ch}(x,0).
\]
The corresponding expression with an absolute square and zero
offset is $K_h(E)$. Coordinate reflections eliminate the mixed
terms in $(u\cdot x)^2$ and permutations give equal diagonal
terms. Thus both expectations are the same in every unit direction.

\begin{lemma}\label{win:transfer}
For $L_m h^3\ge1$ and small $h>0$, the expressions
\eqref{win:qdef}--\eqref{win:sdef} taken at depth $m$ differ
from $K_h(E)$ and $S_h^\infty(E;b,c)$, respectively, by at most
$C_d h^2$, uniformly in the real energies.
\end{lemma}

\begin{proof}
Translation invariance replaces the average over $y$ by the
column at zero. Couple the potentials in a centred fundamental
cell. For the Combes--Thomas estimate~\cite{CT}, conjugate by
$e^{c_d h\min(|x|_1,n)}$. For small $c_d$ the change in the hopping
has norm at most $h/2$. Letting $n\to\infty$ gives
$|G^\infty_{h,E}(x,0)|\le 2h^{-1}e^{-c_d h|x|_1}$. Restrict the column to the cell. The error in
the periodic equation is supported on the boundary and bounded
in norm by $C_dL_m^{d/2}h^{-1}e^{-c'_d hL_m}$. The norm of the
torus resolvent is at most $h^{-1}$. Since $L_m h^3\ge1$, both
the resulting error, even with the weight $C L_m^2$, and the
omitted tails are smaller than any power of $h$.

For the coordinate position $X_j$, the first and second commutators
of $H$ with $X_j$ are bounded. Commuting twice through the
resolvent gives
$\|X_j^2 G^\infty_{h,E}\delta_0\|\le C_d h^{-3}$.
This follows first for bounded truncations of the position, whose
neighbouring differences are at most one. Since
$|w_m(x)-x_j^2|\le C L_m^{-2}x_j^4$, Cauchy--Schwarz bounds the
remaining error for either product by
$C_d h^2 L_m^{-2} h^{-6}\le C_d h^2$.
\end{proof}

\begin{lemma}\label{win:positive}
There is $k_*>0$ such that at every $E\in W$,
$\limsup_{h\downarrow0} K_h(E)\ge k_*$.
\end{lemma}

\begin{proof}
Use \eqref{win:wave} at $\eta=\eta_m$. Write $H_0=H_{\Lambda_m}-E$,
$G=(H_0-\ii\eta)^{-1}$ and let $P$ restrict a vector to $A_0$.
Almost surely $H_0$ is invertible, since its determinant is a
nonzero polynomial of independent variables with densities.
For a Hermitian matrix $J$ on $A_0$, use the map
\[
 \Phi(J)=J(1-\eta\Gamma J)^{-1},
\]
where $\Gamma$ now denotes its restriction. Then $T=\Phi(PH_0^{-1}P^*)$.
For any vector $v$, taking imaginary parts in the inner product
of $Jv$ with $(1-\eta\Gamma J)v$ gives
$\|(1-\eta\Gamma J)v\|\ge\eta C^{-1}\|Jv\|$.
Thus the inverse exists and $\|\Phi(J)\|\le C/\eta$.
The identity
\[
 \Phi(J)-\Phi(J')=
  (1+\eta\Phi(J)\Gamma)(J-J')(1+\eta\Gamma\Phi(J'))
\]
shows that the rank of the difference does not increase.
For diagonal $f$, the commutator $[f,\Phi(J)]$ likewise equals
$(1+\eta\Phi(J)\Gamma)[f,J](1+\eta\Gamma\Phi(J))$.

Fix $0<\epsilon\le1$ and let $b=\epsilon\eta$. Replace the
function $1/x$ on $|x|<b$ by $x/b^2$, calling the resulting
continuous function $l_b$. Denote by $n_b$ the number of eigenvalues
of $H_0$ in $[-b,b]$, counted with multiplicity. For
$J'=P l_b(H_0)P^*$ the difference $T-\Phi(J')$ has rank
at most $n_b$ and norm at most $2C/\eta$. For $|f|\le1$ this gives
\[
 \|[f,T]\|_{\HS}^2\le
  2(1+C^2)^4\|[f,l_b(H_0)]\|_{\HS}^2
       +32 C^2 n_b/\eta^2 .
\]
Here compression commutes with restricting the diagonal multiplier
$f$. For real $x,y$,
\[
 |l_b(x)-l_b(y)|\le
  2\epsilon^{-2}|(x-\ii\eta)^{-1}-(y-\ii\eta)^{-1}|.
\]
For two points inside the cut or two outside, this follows by
substitution. In the mixed case $|x|\le b\le|y|$ use
$b^2(y-x)^2-(xy-b^2)^2=(b^2-x^2)(y^2-b^2)\ge0$.
The spectral theorem now bounds the squared commutator with
$l_b(H_0)$ by $4\epsilon^{-4}\|[f,G]\|_{\HS}^2$.

Put $Z=\eta N^{-1}\sum_\ell\|[f_\ell,G]\|_{\HS}^2$.
On the event in \eqref{win:wave} we have proved
\[
      1\le C_1\epsilon^{-4} Z+C_2\frac{n_b}{N\eta}.
\]
Only the original Hamiltonian enters the right side. Thus there
is no need to select the set $A_0$ measurably. The Wegner
estimate~\cite{Wegner} gives $\E n_b\le 2BNb/\lambda$.
To see the constant, condition on the other sites. The diagonal
resolvent at a given site is $(\lambda V_x-w)^{-1}$ with
$\im w>0$. The integral of its imaginary part is at most
$\pi B/\lambda$, and spectral inversion gives the bound.
Choose $\epsilon$ so small that $2C_2B\epsilon/\lambda\le1/4$.
Since the good event has probability at least $1/2$ for large $m$,
we obtain $\E Z\ge\epsilon^4/(4C_1)$.

The sum of the two squared wave differences is
$2(1-\cos(q_m(x_j-y_j)))$. It is at most $q_m^2$ times the
square of the shortest coordinate difference on the torus.
By the column comparison in the proof of Lemma~\ref{win:transfer},
\[
  \E Z\le \frac{q_m^2}{\eta_m}\bigl(K_{\eta_m}(E)+o(1)\bigr).
\]
Here $L_m\eta_m^3\to\infty$, and $q_m^2/\eta_m\le\pi^2$.
This proves the assertion with a constant independent of $E$.
\end{proof}

\subsection{Convergence at a fixed energy}

\begin{lemma}\label{win:converge}
There is a bounded upper semicontinuous $k$ on $W$ with
$k\ge k_*$ such that for each $E\in W$ and $R_0>0$,
\[
  \lim_{h\downarrow0}\sup_{|a'|\le R_0}
    |K_h(E+a'h)-k(E)|=0 .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{win:transfer}, \eqref{win:compare} holds with
$Q$ replaced by $K$, changing the constant and decreasing
$\gamma$ to at most one. For each small $h$ the resulting
comparison extends to every $0<r\le h^{100}$ with an error
$2C_0h^\gamma$. To verify this choose $n\ge1$ so that
$100^n\le\log r/\log h\le100^{n+1}$.
Take successive powers $h^{100^j}$ through $j=n-1$ and
then pass to $r$. Each comparison is admissible and the sum of
the errors is at most
$C_0\sum_{j\ge0} h^{\gamma 100^j}\le 2C_0h^\gamma$.

Taking one fixed small $h$ gives a uniform bound at smaller heights.
At each $E$, take first the upper limit as $r\downarrow0$ of
the supremum over the offsets at height $r$. It is bounded by the
infimum over the offsets at height $h$, plus $2C_0h^\gamma$.
Taking the lower limit in $h$ proves the assertion, including
independence of $R_0$ by the zero offset.
Lemma~\ref{win:positive} gives the lower bound. Finally
$k(E)\le K_h(E)+2C_0h^\gamma$ on $W$.
Take an upper limit as the energy tends to $E$ at fixed $h$,
using continuity of $K_h$, and then let $h\downarrow0$.
\end{proof}

\subsection{The current at the Fermi level}

Fix $E\in W$ and write $k=k(E)$. For $h>0$ define a measure on
$\R^2$ by
\[
  \mu_h(B)=h^{-2}\mathcal M_u\bigl((E,E)+hB\bigr).
\]
Its integral against $P_1(x)P_1(y)$ is $K_h(E)$.
For $B=[-1/2,1/2]^2$, $\mu_h(B)$ is the mass of the square of
side $h$ centred at $(E,E)$ divided by its area. This quotient
can have a positive limit even though the diagonal has zero mass
by Theorem~\ref{main:nonballistic}. We compute the limit using the
two products of resolvents in \eqref{win:qdef} and \eqref{win:sdef}.

\begin{lemma}\label{win:polarisation}
For all $t>0$ and all $a',b'\in\R$,
\begin{equation}\label{win:mixed}
 \int P_t(x-a')P_t(y-b')\,\dd\mu_h(x,y)\longrightarrow k .
\end{equation}
Consequently $\mu_h$ converges vaguely to $(k/\pi^2)\,\dd x\,\dd y$.
\end{lemma}

\begin{proof}
Put $R_z(x)=(x-z)^{-1}$ for $z\in\C\setminus\R$, and write
\[
  B_h(f,g)=\int f(x)g(y)\,\dd\mu_h(x,y),\qquad
  L_h(z,w)=B_h(R_z-R_w,R_z-R_w).
\]
Since $\mathcal M_u$ is symmetric in its two variables, so is $B_h$.
For $z=a'+\ii t$, $w=b'+\ii t$, one has
\begin{equation}\label{win:same}
 L_h(z,w)=\frac{(a'-b')^2}{t^2}
      S^\infty_{ht}(E;a'/t,b'/t)\longrightarrow0 .
\end{equation}
For the equality, write $R_z-R_w=(z-w)R_zR_w$.
Let $G_1,G_2$ be the two lattice resolvents and $v_u=\ii[H,X_u]$.
Both resolvents are symmetric under transposition, and
$[X_u,G_i]=-\ii G_i v_u G_i$. Thus the column sum before multiplying
by the squared height is the trace per site of
$-[X_u,G_1][X_u,G_2]$, or equivalently that of
$v_u G_1G_2 v_u G_2G_1$ by cyclicity. Rescaling gives
\eqref{win:same}. Its convergence follows from \eqref{win:cancel}
and Lemma~\ref{win:transfer}. Conjugation gives the lower
half-plane case.

For opposite half-planes, fix $m=(a'+b')/2$. For complex $v$
with $\re v>0$ set $p_v(x)=v/((x-m)^2+v^2)$.
The holomorphic functions $B_h(p_v,p_v)$ are locally bounded
uniformly for small $h$. On each compact subset of this half-plane,
$|p_v(x)|\le C P_1(x)$ and $K_h(E)$ is bounded.
For real $v>0$ their value is $K_{hv}(E+hm)$, which tends
to $k$ by Lemma~\ref{win:converge}. The normal family theorem
and the identity theorem give the same limit throughout the
half-plane. At $v=t-\ii(a'-b')/2$ one has
$2\ii p_v=R_z-R_{\bar w}$. Hence $L_h(z,\bar w)\to-4k$.
Using $2\ii P_t(x-a')=R_z(x)-R_{\bar z}(x)$ and polarising,
the left side of \eqref{win:mixed} is
\[
 -\tfrac18\bigl(L_h(z,\bar w)+L_h(\bar z,w)
                     -L_h(z,w)-L_h(\bar z,\bar w)\bigr).
\]
This proves \eqref{win:mixed}.

For $\varphi\in C_c(\R^2)$ let $\varphi_t$ be its convolution
with $\pi^{-2}P_t\otimes P_t$. At fixed $t$, convergence
in \eqref{win:mixed} and domination on compact sets of shifts
give $\int\varphi_t\,\dd\mu_h\to(k/\pi^2)\int\varphi$.
Also
\[
 \sup_{x,y}\frac{|\varphi_t(x,y)-\varphi(x,y)|}
                  {P_1(x)P_1(y)}\longrightarrow0
 \qquad(t\downarrow0).
\]
On a box twice as large as a box containing the support this is
the approximate identity property. Outside it, each coordinate
outside the larger box gives a convolution factor bounded by
$C t P_1$ in that coordinate. The integral of the other factor
is bounded on the box, and has the same decay if that
coordinate is also outside. Multiplication by the uniform bound
for $K_h(E)$ justifies removing the smoothing.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:windows}]
Set $\sigma(E)=k(E)/\pi$. The Poisson limit is
Lemma~\ref{win:converge}. For the sharp response we must integrate
the function
\[
  \psi(x,y)=\frac{\ind_{\{xy<0\}}}
                   {|x-y|(1+(x-y)^2)}
\]
against $\mu_h$, taking its value to be zero off the indicated set.
For all $r>0$,
\[
 \mu_h([-r,r]^2)\le4r^2 K_{hr}(E)\le C r^2 .
\]
The bound at small heights is uniform in $E\in W$ by the comparison
in Lemma~\ref{win:converge}. At the remaining heights it follows
from the finite mass of the joint current.

On $xy<0$ the difference $|x-y|$ is between
$\max(|x|,|y|)$ and twice that maximum. Summing over dyadic shells
gives contributions at most $C\delta$ inside $[-\delta,\delta]^2$
and $C/R$ outside $[-R,R]^2$ for $0<\delta<1<R$.
On the intervening region the discontinuities of the truncated
integrand have area zero, so Lemma~\ref{win:polarisation} applies.
Finally
\[
 \int_{\R^2}\psi(x,y)\,\dd x\,\dd y
   =2\int_0^\infty\frac{\dd r}{1+r^2}=\pi ,
\]
since for a positive difference $r$ the crossing interval has
length $r$. This proves the sharp limit $k(E)/\pi$.
The shell bounds also bound the sharp response uniformly on $W$.
Both responses are Borel functions, so dominated convergence
of the $p$th powers of the errors gives the last assertion.
\end{proof}

\subsection{A filtered limit and a lower bound without a filter}

\begin{corollary}\label{cor:windowlower}
Under the hypotheses of Theorem~\ref{main:windows}, for every
real $C^1$ function $f$ vanishing off $W$,
\begin{equation}\label{win:filtered}
 \lim_{t\to\infty}
 \frac{\E\|X_u e^{-\ii tH}f(H)\delta_0\|^2}{t}
     =2\int_W |f(E)|^2\sigma(E)\,\dd E .
\end{equation}
In particular the unfiltered moments obey
\begin{equation}\label{win:unfiltered}
 \liminf_{t\to\infty}\frac{M(t)}t
   =d\liminf_{t\to\infty}\frac{m_u(t)}t
   \ \ge\ 2d\int_W\sigma(E)\,\dd E>0 .
\end{equation}
\end{corollary}

\begin{proof}
Consider the measure $|f(x)|^2\mathcal M_u(\dd x,\dd y)$ and
its image under $(x,y)\mapsto x-y$. Symmetrise the latter by
averaging with its reflection. This changes neither the time
kernel nor the Poisson kernel. The identity
$\int P_h(x-E)P_h(y-E)\,\dd E=\pi P_{2h}(x-y)$ gives
\[
 \int |f(x)|^2 P_{2h}(x-y)\,\dd\mathcal M_u(x,y)
     \longrightarrow \int_W |f(E)|^2\sigma(E)\,\dd E .
\]
In fact the square root on the left differs from the square root
of $\pi^{-1}\int |f(E)|^2 K_h(E)\,\dd E$ by at most
$\|f'\|_\infty\sqrt{h\,\mathcal M_u(\R^2)}$.
Apply the triangle inequality in the space with squared norm
given by integration against
$\pi^{-1}P_h(x-E)P_h(y-E)\,\dd E\,\dd\mathcal M_u$ and use
$|x-E|^2P_h(x-E)\le h$. Theorem~\ref{main:windows} now gives
the stated limit.

By Proposition~\ref{prop:timegap} for this finite gap measure,
\[
 \frac1t\int |f(x)|^2
       \left|\frac{e^{-\ii tx}-e^{-\ii ty}}{x-y}\right|^2
                  \dd\mathcal M_u(x,y)
  \longrightarrow 2\int_W |f|^2\sigma .
\]
The integral before division by $t$ is the squared Hilbert space norm
$\tau(T^*T)$ for $T=f(H)[X_u,e^{-\ii tH}]$.
The commutator with $e^{-\ii tH}f(H)$ has the additional term
$[X_u,f(H)]e^{-\ii tH}$. Its norm in this Hilbert space is at
most $\|f'\|_\infty\sqrt{\mathcal M_u(\R^2)}$ by the divided
difference formula. For $C^1$ functions the formula follows by
approximating the derivative uniformly by polynomials on a compact
interval containing the spectrum and integrating the approximants.
The resulting commutator columns converge in mean square. Their
limit at the origin is $X_u f(H)\delta_0$ by closedness of $X_u$
on the space of square integrable random vectors.
The triangle inequality after division by $\sqrt t$ proves
\eqref{win:filtered}.

For $0\le f\le1$ the integral with weight $|f(x)|^2$ before division by $t$
is at most $m_u(t)$. Take smooth cutoffs supported in the interior
of $W$ tending pointwise to one there. The endpoints have zero
Lebesgue measure. Dominated convergence and the identity
$M(t)=d\,m_u(t)$ prove \eqref{win:unfiltered}.
\end{proof}

The lower bound uses the part of the current with one energy in
$W$. A finite limit for $M(t)/t$ would require control of the
remaining current at small energy differences.
\section{A one-sided comparison with absorption}\label{sec:absorption}
Adding an independent Cauchy variable of scale $a$ at each site and
then averaging a single resolvent amounts to increasing the imaginary
part of the spectral parameter from $h$ to $h+a$~\cite{Lloyd}. In \eqref{eq:kh} we need the
squared modulus of an entry. We show that after multiplication
by the square of the corresponding height and summation with the
position weights, the following inequality holds.

\begin{lemma}\label{lem:cauchy}
Write $K_h^\rho$ for \eqref{eq:kh} with iid site potentials of
physical law $\rho$, including the coupling. Let $L_a$ denote the
centred Cauchy law of scale $a$, with $L_0=\delta_0$. For every
probability law $\rho$ on $\R$, $h>0$, $a\ge0$ and $E\in\R$,
\begin{equation}\label{eq:cauchy}
 K_h^{\rho*L_a}(E)\le K_{h+a}^\rho(E).
\end{equation}
The same assertion holds with any stationary background independent
of the added iid Cauchy variables.
\end{lemma}
\begin{proof}
The case $a=0$ is immediate. Suppose $a>0$ and fix the background
potential in a finite box. Following the splitting of a site
in~\cite[Sections~4.1--4.2]{OpenAI}, we give each site two labels,
one for the damping $h$ and one for the damping $a$. Keep the first
label throughout. At each step replace one contribution $-\ii a$
by an independent Cauchy variable and remove its label. Thus, for
example, after one step the damping at the first site sampled is $h$
and at all other sites it is still $h+a$.

Write $G$ for the current inverse, $\pi i$ for the site carrying
label $i$ and $\Gamma_i$ for its weight, either $h$ or $a$.
The identity for the imaginary part of $G$ gives the row sum in
the following definitions. Put
$S_{ij}=\sqrt{\Gamma_i\Gamma_j}\,G_{\pi i,\pi j}$,
$w_{ij}=|S_{ij}|^2$, $d_i=\sum_j w_{ij}=\im S_{ii}$, and
$Q(b)=\tfrac12\sum w_{ij}|b_i-b_j|^2$.
When we replace $-\ii a$ at label $x$ by a Cauchy variable $Z$
of scale $a$, the rank-one resolvent identity gives, for $i,j\ne x$,
\[
 S'_{ij}=S_{ij}-c(Z)S_{ix}S_{xj},\qquad
 c(Z)=\frac{Z+\ii a}{a+(Z+\ii a)S_{xx}} .
\]
For a replacement in the lower half-plane the inverse is bounded by
$1/h$. The Poisson formula evaluates the analytic entries at
$-\ii a$, whence $\E_Z S'_{ij}=S_{ij}$. For the
permanent label $i$ at the same site, $S_{ix}\ne0$ since
$\im G_{\pi i,\pi i}>0$. Taking $j=i$ in the last display shows
that $c$ is bounded with the other variables fixed and
$\E_Z c=0$. Hence
$\E_Z |S'_{ij}|^2=w_{ij}+\E_Z|c|^2 w_{ix}w_{xj}$.
Summing over $j\ne x$ in this row and applying the identity for
the imaginary part before and after the update yields
$\E_Z|c|^2=(d_x-w_{xx})^{-1}$. For fixed $b_i$, $i\ne x$, the expected
new form is therefore the minimum of the old one over $b_x$.
To see this, complete the square in the terms containing $b_x$.
The minimum occurs at
$\sum_{i\ne x}w_{xi}b_i/(d_x-w_{xx})$. Substituting this value
adds exactly $w_{ix}w_{xj}/(d_x-w_{xx})$ to the weight on the
pair $i,j\ne x$.

Take $b_i=u\cdot(\pi i)$, so that both labels at a site have the
same value. At each step the form can only decrease in conditional
expectation. Initially the weights at each site sum to $h+a$. After every
replacement has been made, each site has only the weight $h$.
Multiplying the two forms by two and dividing by the volume gives
the comparison of averaged column sums in \eqref{eq:kh}.

To pass to the lattice, fix $h>0$. Conjugation by
$e^{\theta\min(|\cdot-x|,R)}$ changes only the hopping, by at most
$2d(e^\theta-1)$ in norm. Choose this less than $h/2$. The
resolvent identity and then $R\to\infty$ give the uniform bound
$2e^{-\theta|x-y|}/h$ on entries with source $x$. This bounds the
weighted tails and, by cutting boundary bonds, makes the change in
each fixed entry tend to zero as the source recedes from the
boundary. The fraction of sites within any fixed boundary layer
tends to zero. Stationarity now gives \eqref{eq:cauchy}.
\end{proof}

Integrating and using $\mathcal M_u(\R^2)=2$ yields
\[
 F_{\rho*L_a}(h)\le F_\rho(h+a)\le\frac{\pi}{h+a}.
\]
For $a>0$ and $t>0$, Lemma~\ref{lem:reciprocal} therefore gives
$m_u(t)\le 5t/(a+1/(2t))\le (5/a)t$ for the convolved law.
The coefficient $5/a$ tends to infinity as $a\downarrow0$.
To remove the Cauchy variables we shall need a bound on the change
in $F$ at each of a sequence of heights.
\section{Diffusion at fixed weak disorder}\label{sec:diffusion}

\begin{theorem}\label{main:diffusion}
Let $d\ge3$ and $0<p<1/6$. Suppose the $V_x$ in $H=A+\lambda V$
are independent with common probability density
\[
 f_p(v)=c_p\exp\!\big(-(1+v^2)^p\big).
\]
There exists $\lambda_0(d,p)>0$ such that for every fixed
$0<\lambda<\lambda_0(d,p)$ there is $D\in(0,\infty)$ with
\[
 \lim_{t\to\infty}\frac{M(t)}t=D,\qquad
 \lim_{t\to\infty}\frac{m_u(t)}t=\frac Dd\qquad (|u|=1).
\]
The initial state is $\delta_0$. Both limits are for the disorder
average at the indicated time, with all energies included.
\end{theorem}

Write $W_x=\lambda V_x$, let $\rho$ be the law of $W_x$, and
fix a unit vector $u$. We use $G=(A+W-E-\ii h)^{-1}$ and
\begin{equation}\label{diff:power}
 A_x=h^2\sum_i |u\cdot(i-x)|^2|G_{ix}|^2,\qquad
 K_h^\rho(E)=\E_\rho A_0,\qquad
 F_\rho(h)=\int_{\R}K_h^\rho(E)\dd E.
\end{equation}
A density in a superscript or subscript denotes its probability
law. Proposition~\ref{prop:timegap} reduces the theorem to proving
that $F_\rho(h)$ has a finite positive limit $L$. The conversion
factor is $D=2dL/\pi$.

For the lower bound we truncate the site distribution, keeping its
variance fixed. The cutoff must increase as the coupling tends to
zero. A bound for each fixed cutoff would not suffice, since we
would have no estimate for how small the coupling would have to be.

For convergence we use a different approximation. At each height
$h$ we approximate the site law by a convolution with a Cauchy
density of width $a$. We shall see that $a$ must be large compared
with $h$ to give a useful comparison between heights. We also need
$a$ small enough for the errors in changing the site law to be
summable. The estimate for small diagonal entries of the resolvent
in Lemma~\ref{diff:layer} allows us to meet both requirements.

\subsection{Truncating the site distribution}

\begin{proposition}[Uniform compact component]\label{diff:compact}
For $d\ge3$ there are an integer $B\ge1$ and $\delta_d\in(0,1)$
with the following property. Fix $0<\alpha<\beta<2$ and a
centred law $P$ of variance one with bounded density and compact
support. For all sufficiently small $g>0$ put
$R_g=g^{-1/10^7}$. Suppose
\[
 \mu=(1-\varepsilon)Q+\varepsilon V',\qquad
 0\le\varepsilon\le g^B,\quad Q\ge(1-\delta_d)P,
\]
where $Q$ is centred, has variance one and a bounded density, and
is supported in $[-R_g,R_g]$. Suppose $V'$ is an atomless
probability law and $\mu$ has a bounded density.
For $\rho$ the law of $gX$ with $X\sim\mu$, there exists $\kappa>0$
such that
\[
 K_h^\rho(E)/\pi\ge\kappa
 \quad\text{for each }E\in(-2d+\alpha,-2d+\beta),\quad |u|=1,
 \quad\text{for all sufficiently small }h>0.
\]
The threshold for $g$ is independent of $Q,V',\varepsilon$.
The threshold for $h$ can depend on $E,u$ and the law.
\end{proposition}

\begin{proof}[Proof from the uniform estimates]
We apply two estimates from Appendix~\ref{app:lean}. The first
comes from the construction of OpenAI~\cite{OpenAI} adapted to
give bounds uniform in the truncation. Take the margin in that construction at most
$\min(10^{-3},(2-\beta)/10)$ and the lower offset equal to $\alpha$.
First split the law $P$ before choosing $g$.
Since $Q\ge(1-\delta_d)P$, the same bounded component can be
used in the splitting of $Q$. The remaining bounded part has radius at most
$R_g$, and the exceptional component has probability at most $g^B$.
At each such energy and all sufficiently large levels $j$,
the first estimate gives an event of probability at least $1-e^{-j}$,
with constants independent of $Q,V',\varepsilon$. On this event
all principal restrictions at the given energy are invertible and
the estimates on the remaining sites give the plane-wave bound
\eqref{win:wave} of Section~\ref{sec:windows}.
The second estimate then gives the lower bound for $K_h^\rho/\pi$. Its density hypothesis
holds with bound $\|\dd\mu/\dd x\|_\infty/g$ for $\rho$.
We also take $g\le1/4$ as required there.
\end{proof}

\begin{lemma}\label{diff:lower}
Put $n_d=10^7(B+2)+2$. Let the common density of $V_x$ be
even and bounded with $\E|V_x|^{n_d}<\infty$.
For $d\ge3$ and every sufficiently small fixed $\lambda>0$,
$\liminf_{h\downarrow0}F_\rho(h)>0$.
\end{lemma}
\begin{proof}
Write $s^2=\E V_x^2>0$, $X=V_x/s$, $g=\lambda s$ and
$\mu=\operatorname{law}(X)$. Set $\delta=g^{B+1}$ and
$\mu_R=\mu|_{[-R_g,R_g]}$. The discarded mass and second moment
are $o(\delta)$ since for $|v|>R_g$,
\[
 1+v^2\le2g^{B+2}|v|^{n_d}.
\]
We restore the variance exactly. The number
$b=\int_{|v|<1}(1-v^2)\dd\mu(v)$ is positive by unit variance
and absence of atoms. Subtract the fraction
$b^{-1}\int_{|v|>R_g}(v^2-1)\dd\mu(v)$ of
$\mu|_{(-1,1)}$ from $\mu_R$. The resulting measure is even,
integrates $v^2-1$ to zero and has lost only $o(\delta)$ of its
mass. Normalising it gives a law $Q_g$ with
\[
 (1-\delta)\mu_R\le Q_g,\qquad (1-\delta)Q_g\le\mu_R.
\]
Take $P=Q_{g_0}$ for one small $g_0$. Nesting the truncations
shows that $Q_g\ge(1-g^{B+1})(1-g_0^{B+1})P$ for $g<g_0$,
which is at least $(1-\delta_d)P$ for $g_0$ sufficiently small.
Also $\mu\ge(1-g^B)Q_g$. Thus the remaining measure divided by
$g^B$ is an atomless probability. Proposition~\ref{diff:compact}
now applies to the original law. Reflection gives the corresponding
interval at the other end of the band. Applying Fatou's lemma to the
first interval alone gives
$\liminf_{h\downarrow0}F_\rho(h)\ge\pi\kappa(\beta-\alpha)>0$.
\end{proof}

\subsection{How a Cauchy component controls a change of height}

Put $L_a(v)=a/(\pi(v^2+a^2))$ for $a>0$. For a background
probability law $\nu$ write
\[
 J_h(a)=\log(1+F_{\nu*L_a}(h)).
\]
We first bound the downward slopes of this function of $a$.
The estimate must be independent of the number of sites.

\begin{lemma}\label{diff:chord}
If $0<l<m<q$ and $h>0$, then
\[
 \frac{J_h(m)-J_h(q)}{q-m}
 \le\frac{J_h(l)-J_h(m)}{m-l}
       +\left(11+\frac4{lh}\right)(q-l).
\]
\end{lemma}

\begin{proof}
Use a finite Dirichlet cube $S$, summing the weighted squared
entries in \eqref{diff:power} over both indices and dividing
by $|S|$. Write $F_{S,h}(a)$ for the energy integral of this
averaged quantity. Conditional on the background, the additional
variables are independent with law $L_a$. For each subset $T$
of $S$, including $\varnothing$ and $S$ itself, define $U_a(T)$
by changing the order of the averages in this energy integral.
First average each resolvent entry over the additional variables
in $S\setminus T$, then take its squared modulus and average over
the remaining variables and the background. Thus
$U_a(S)=F_{S,h}(a)$ and $0\le U_a(T)\le U_a(S)$.

We claim
\begin{equation}\label{diff:variance}
 \sum_{x\in S}\big(U_a(S)-U_a(S\setminus\{x\})\big)
       \le (2a/h)U_a(S).
\end{equation}
Fix the other variables and let $G^0$ denote the resolvent
with the additional variable at $x$ set to $-\ii a$. Averaging
a resolvent in one Cauchy variable gives $G^0$ by the Poisson
formula in the lower half-plane, as in the Lloyd model~\cite{Lloyd}.
Write $b=G^0\delta_x$. The resolvent with real additional
variable $w$ is $G^0-\tau b b^{\mathsf T}$ with
$\tau=(w+\ii a)/(1+(w+\ii a)G^0_{xx})$.
Thus $\E_w\tau=0$. Computing $\im G^0_{xx}$ once using the
damping $h+a$ at $x$ and once by averaging the real-site
identity $\im G_{xx}=h\|G\delta_x\|^2$ gives
$h\E_w|\tau|^2\|b\|^2=a$.
For $X_i=u\cdot i$ we have
\[
 \sum_{i,j}(X_i-X_j)^2 |b_i|^2|b_j|^2
 \le 2\|b\|^2\sum_i(X_i-X_x)^2|b_i|^2
\]
by subtracting the square of the weighted mean.
The conditional variance in the weighted sum is therefore at
most $2ah\sum_i(X_i-X_x)^2\E_w|G_{ix}|^2$, by Jensen's
inequality. Summing and integrating proves \eqref{diff:variance}.

To bound the second derivative of $\log(1+F_{S,h})$, we first
estimate $F_{S,h}$ at complex arguments. For
$z=a+\ii y$ with $a>0$, extend $F_{S,h}$ holomorphically using
the density $\prod_{x\in S}L_z(w_x)$. On compact subsets of
this half-plane its absolute value is bounded by a constant
times the density at width one. The real-field energy integral
is bounded uniformly in the field for fixed $S,h$ by the Ward
identity. With $r=|z|/a$, summing over all subsets including
$T=S$, we obtain
\begin{equation}\label{diff:lift}
 |F_{S,h}(z)|\le
 \sum_{T\subset S}r^{|T|}(1-r)^{|S\setminus T|} U_a(T).
\end{equation}
Since $r\ge1$, some terms on the right can be negative.
We justify \eqref{diff:lift} before taking any absolute values
of these terms. Use Plancherel to write each
resolvent square integral as the corresponding evolution square
integrated against $2\pi e^{-2ht}\dd t$. Approximate the evolution
at time $t$ by the Lie--Trotter product formula, separating
the hopping and the diagonal potential. Each matrix entry has a finite path
expansion with factors $\exp(-\ii\sum_x w_x t_x)$, where the
occupation times satisfy $t_x\ge0$ and $\sum_x t_x=t$.
In a product of an entry and its conjugate, denote the two sets
of times by $t_x,t'_x$. The Cauchy integral contributes
\[
 e^{-z\sum_x|t_x-t'_x|}
 =e^{-2zt}\prod_{x\in S}
 \left(1+2z\int_0^{\min(t_x,t'_x)} e^{2zv}\dd v\right).
\]
The characteristic function identity extends to $\re z>0$
by analyticity. Expand the product. For any chosen subset of
integral factors, write their upper bounds as pairs of indicators
$\ind_{\{v_x\le t_x\}}\ind_{\{v_x\le t'_x\}}$.
After summing over paths the remaining factor is the squared
modulus of the sum of their amplitudes with these restrictions.
Taking absolute values thus replaces $e^{-2zt}$ by $e^{-2at}$,
$e^{2zv}$ by $e^{2av}$, and $2z$ by $2ar$. This multiplies each
nonconstant term in each parenthesis at real width $a$ by $r$.
On a site averaged before squaring only the constant term occurs.
Only after this bound do we write $1+rb=(1-r)+r(1+b)$ at each
site. This gives the polynomial in \eqref{diff:lift} for each
finite product approximation. The number of subsets is fixed at finite volume,
so one may pass to the limit term by term by unitarity for real
fields and the integrable majorant for the complex density. Conditional averages commute
with the time transform by the exponential time weight.

At $r=1$ the polynomial has derivative equal to the sum in
\eqref{diff:variance}. Its remainder is $O_S((r-1)^2)U_a(S)$.
Since $r-1\le y^2/(2a^2)$, for $a\in[l,q]$ this yields
\[
 |1+F_{S,h}(a+\ii y)|
 \le(1+F_{S,h}(a))
  \left(1+\frac{y^2}{lh}+O_{S,l}(y^4)\right).
\]
Set $C=11+4/(lh)$. The logarithm of $1+F_{S,h}$ is analytic
near any positive real $a$. Expanding its real part in the
imaginary direction gives
$(\log(1+F_{S,h}))''(a)\ge-2/(lh)$. Hence adding $Ca^2$ gives
a convex function on $[l,q]$.

Finally $F_{S,h}(a)\to F_{\nu*L_a}(h)$ on increasing cubes.
For a site at distance $k$ from the boundary, every term of
order less than $k$ in the hopping expansion agrees with the
corresponding term on the infinite lattice. The norm of the order $j$ term
is at most $(2dt)^j/j!$ and its displacement is at most $j$.
The boundary fraction vanishes for fixed $k$. The bounded
velocity gives a uniform bound $C_dt^2$ on the second moment,
integrable against $e^{-2ht}\dd t$. Convergence at the three
real arguments therefore gives the stated chord inequality.
\end{proof}

\begin{lemma}\label{diff:width}
Uniformly in the background law,
\[
 J_h(a)-J_t(a)\le128\sqrt{t/a},\qquad 0<h\le t\le a\le1.
\]
\end{lemma}
\begin{proof}
Two elementary bounds are useful. The positive gap kernel for
$F_\rho(h)$ in Section~\ref{sec:current} changes by a factor
between $h/t$ and $t/h$ for $h\le t$. Also averaging the
resolvent over independent Cauchy variables of width $b$ gives
the resolvent with height increased by $b$. Thus by Jensen's
inequality
\[
 F_{\rho*L_b}(h)\ge (h/(h+b))^2 F_\rho(h+b).
\]
This follows first in finite cubes and then by exhaustion.
Together these estimates give
\[
 |J_h(x)-J_{4h}(x)|\le3,\qquad
 J_h(x)-J_h(x+b)\le 3b/h .
\]

Fix $0<c\le1$ and put $s=\sqrt{ch}$. We claim that for $0<m<q$,
$c\le m+s$ and $q-m\le s$,
\begin{equation}\label{diff:induct}
 s\big(J_h(m)-J_h(q)\big)\le128(q-m).
\end{equation}
For $8s\ge c$ we have $s\le8h$, so the second elementary bound
suffices. Otherwise put $l=m-s>c/2$. Apply \eqref{diff:induct}
at height $4h$ with scale $2s$ to the pair $l,m$. This is an
induction on the number of doublings required to reach $8s\ge c$.
It gives $J_{4h}(l)-J_{4h}(m)\le64$, hence
$J_h(l)-J_h(m)\le70$. As $(11+4/(lh))s^2\le19$,
Lemma~\ref{diff:chord} gives \eqref{diff:induct} with constant
$70+38\le128$.
For $h<t$, Lemma~\ref{lem:cauchy} and the Cauchy convolution
semigroup give $J_h(a)\le J_t(a-(t-h))$. Apply
\eqref{diff:induct} at height $t$ with $c=q=a$,
$m=a-(t-h)>0$, using $t-h\le\sqrt{at}$. For $h=t$ the left side is zero.
\end{proof}

\subsection{Changing the density of the potential}

Let $f$ be the density of $W_x=\lambda V_x$.
For the two families considered here we will use the following
bounds with $c,C,C'>0$ and $0<\alpha<1/3$ fixed.
\begin{align}
 c\exp(-C'|v|^\alpha)&\le f(v)\le C/(1+v^2),\qquad
             \int v^2 f(v)\dd v<\infty,\label{diff:tail}\\
 (1+v^2)|f(v+t)+f(v-t)-2f(v)|&\le Ct^2\qquad(|t|\le1),
                                                    \label{diff:curve}\\
 f(v)&\le C f(w)\qquad(|v-w|\le1).\label{diff:local}
\end{align}
All constants below can depend on these bounds, $d$ and $u$.
We first estimate the contribution of the energies outside a
fixed compact interval. This allows us to compare the two densities
on the same interval for every $h$.

\begin{lemma}\label{diff:outside}
For any family of densities $k(w)\le C/(1+w^2)$ there are
$E_*,C_0>1$ such that
\[
 \int_{|E|>E_*}K_h^k(E)\dd E\le C_0h^{1/8}
 \qquad(0<h\le1)
\]
uniformly over the family.
\end{lemma}
\begin{proof}
We use the fractional-moment method of Aizenman and
Molchanov~\cite{AM}. Put $s=1/8$. Uniformly for $\im z>0$,
\begin{equation}\label{diff:decouple}
 \int |w|^s|w-z|^{-s} k(w)\dd w
 \le C_1\int |w-z|^{-s} k(w)\dd w .
\end{equation}
A fixed bounded interval contains at least half the mass, giving
a lower bound $c_1(1+|z|)^{-s}$ on the right-hand integral.
For bounded $|z|$ the left-hand integral is bounded by splitting
at $|w-z|=1$. For $r=|z|\ge2$, on $|w|\le r/2$ use the uniform
$s$th moment and $|w-z|\ge r/2$. On $r/2<|w|\le2r$ the integral
is $O(r^{s-2}r^{1-s})=O(r^{-1})$ by integration of the
singularity on an interval of length $4r$. The remaining tail is
$O(r^{-1})$ as well.

Conditional on all sites other than $x$, the Schur complement
writes $G_{xy}$ as a constant times $(W_x-z)^{-1}$ with
$\im z\ge h$. Thus for $b_x=\E_k|G_{xy}|^s$ the resolvent
equation and \eqref{diff:decouple} give
\[
 (|E|^s-C_1)b_x\le\ind_{\{x=y\}}+\sum_{j\sim x}b_j .
\]
For large $|E|$ iterate on bounded sequences ($b_x\le h^{-s}$).
With $r_E=2d/(|E|^s-C_1)\le1/2$ this gives
$b_x\le 2r_E^{|x-y|_1}/(|E|^s-C_1)$. For $|x-y|_1\ge16$,
$h^2|G_{xy}|^2\le h^s |G_{xy}|^s$. Keep $16$ powers of
$r_E$ for energy integrability and sum the remaining geometric
decay with the squared distance weight. For the finitely many
closer sites use $\int_\R h^2\sum_x |G_{xy}|^2\dd E=\pi h$,
by the spectral theorem. This proves the claim.
\end{proof}

\begin{lemma}[One-site variation]\label{diff:site}
Let $W^{x,w}$ denote replacement of $W_x=v$ by $w\in\R$.
With $P_{ij}=h^2|u\cdot(i-j)|^2|G_{ij}|^2$ put
\[
 T_x(W,w)=\sum_{i,j}
      \big(P_{ij}(W^{x,w})-P_{ij}(W)\big),\qquad
 \tau(w)=\frac{w-v}{1+(w-v)G_{xx}}.
\]
The sum is absolutely convergent. For fixed $W,x,E,h$, there
exists a real-linear functional $\ell$ on $\C$ satisfying
\[
 T_x(W,w)=\ell(\tau(w)),\qquad \|\ell\|\le8h^{-1} A_x.
\]
For two densities $f,q$ and $k_s=(1-s)f+sq$,
\begin{equation}\label{diff:deriv}
 \frac{\dd}{\dd s} K_h^{k_s}(E)
   =\E_{k_s}\int T_0(W,w)(q(w)-f(w))\dd w,\qquad 0<s<1.
\end{equation}
The function differentiated is continuous up to the endpoints.
\end{lemma}

\begin{proof}
Let $X$ be position in direction $u$, $C_X=[X,G]$,
$b=G\delta_x$ and $e=C_X\delta_x$. The rank-one identity gives
\[
 G-G'=\tau b b^{\mathsf T},\qquad
 C_X-C'_X=\tau(e b^{\mathsf T}-b e^{\mathsf T}),
\]
where the prime indicates the new field. From
$2\ii h GG^*=G-G^*$ and symmetry of $G$,
\[
 2\ii h C_X\overline b=e-\overline e-2\ii h G\overline e,
 \qquad \|C_X\overline b\|\le2h^{-1}\|e\|.
\]
One can first truncate the position operator in these identities.
The matrix entries of $C_X$ are antisymmetric. In expanding
the difference of the squared norms, pair $C_X-C'_X$ with
$C_X$ and $C'_X$ in turn and take real parts.
The first pairing has modulus at most
$2|\tau|\|C_X\overline b\|\|e\|\le4|\tau|\|e\|^2/h$.
The same bound for the other pairing follows by exchanging the
fields, since $e'=e/(1+(w-v)G_{xx})$ and the reverse coefficient
has modulus $|w-v|\,|1+(w-v)G_{xx}|$.
Multiplication by $h^2$ gives $|T_x|\le8|\tau| A_x/h$.
Expanding instead around $C_X$ expresses the difference as a
real-linear function of $\tau$ plus a multiple of $|\tau|^2$.
Since $\im\tau=-|\tau|^2\im G_{xx}$ and $\im G_{xx}>0$, it is
real-linear in $\tau$. As $w$ varies over $\R\setminus\{v\}$, the lines
$\R\tau(w)$ are dense among the real lines through the origin
in $\C$, since $\tau^{-1}=G_{xx}+(w-v)^{-1}$. This proves the norm bound.

For the convergence assertions one can take $0<h\le1$, with the
exponential rate below decreased if necessary for other heights.
The Schur complement gives $G_{xx}=1/(v-z)$ where $\im z\ge h$
and $|z|\le |E|+h+2d/h$. Taking $v=0$ therefore bounds $\tau$ independently of $w$ at
fixed $h,E$.
Conjugating by the exponential of a truncated distance from $x$
with exponent $h/(8(d+1))$ changes the hopping by norm at most
$h/2$. This gives
$|G_{ix}|\le2h^{-1}\exp(-h|i-x|_\infty/(8(d+1)))$.
Subtracting two changes from zero and using the rank-one identity
bounds the absolute differences in the sum by two summable
exponential factors times the squared distance. This justifies
removing the truncation and taking limits of the pairings on finite
squares. No individual infinite trace is needed.

In particular the sum over sites of the single-site oscillations
of $A_0$ is finite, uniformly in the field. The function is
continuous for coordinatewise convergence by resolvent convergence
on the common core of finitely supported vectors and the same
exponential decay. Replace the laws successively between $s$ and
$s+\epsilon$. The contribution at each site divided by $\epsilon$
is bounded by its oscillation. Exhaust the lattice and pass to the
limit by domination, using cylinder approximations obtained by
freezing the complement of a finite box. Translating each replaced
site to zero and summing over starting columns gives
\eqref{diff:deriv}. Since $\int(q-f)=0$, the integral on the right
is independent of the reference value $W_0$.
\end{proof}

\begin{lemma}[Geometric layers]\label{diff:layer}
Suppose $k(v)\le B k(w)$ for $|v-w|\le1$ and
$k(v)\ge B^{-1}$ for $|v|\le1$. For $|E|\le E_*$, $0<h\le1$,
$R\ge2$,
\[
 \E_k\!\left[\ind_{\{|W_x|\le1\}} A_x
        \min(R,|G_{xx}|^{-1})\right]
 \le C(1+\log R)(1+K_h^k(E)).
\]
\end{lemma}
\begin{proof}
First, with $0<\delta\le1/(2(E_*+2))$, we show
\begin{equation}\label{diff:small}
 \E_k\!\left[A_x\ind_{\{|W_x|\le1,\,|G_{xx}|\le\delta\}}\right]
 \le C\delta(1+K_h^k(E)).
\end{equation}
On the indicated event the equation at $x$ for the column
$G\delta_x$ forces a neighbour $y$ with
$|G_{yx}|\ge c_d=1/(8(d+1))$. Fix this neighbour in a union
bound and condition on all sites except $y$. Denote its value by
$s$ and set $b(s)=|G_{yx}(s)|$,
$U=\{s:|G_{xx}(s)|\le\delta,\ b(s)\ge c_d\}$.
For $s,t\in U$ the resolvent identity gives
\[
 |s-t| b(s)b(t)=|G_{xx}(s)-G_{xx}(t)|\le2\delta.
\]
The subset with $2^jc_d\le b<2^{j+1}c_d$ has diameter at most
$2\delta/(2^jc_d)^2$. Hence $\int_U b(s)\dd s\le8\delta/c_d$.

For $s\in U$ and $|s-t|b(s)\le1$ the same resolvent identity
gives
\[
 A_x(s)\le H(t):=2A_x(t)+4A_y(t)+4|u\cdot(y-x)|^2.
\]
Here one splits the distance at $y$ and uses
$h^2\|G(t)\delta_y\|^2\le1$. Integrate in $t$ from $s$ to
$s+c_d/b(s)$. By local comparability,
\[
 k(s) A_x(s)\le B b(s)c_d^{-1}\int_\R k(t)H(t)\dd t .
\]
Integrating on $U$, removing the conditioning and summing over
the $2d$ neighbours proves \eqref{diff:small}. Here it is essential to keep $A_x$ inside the expectation.
A bound for the probability of a small diagonal entry would still
allow that entry to occur in a column with a large second moment.

Take $L_0=2(E_*+2)$ and the least $m\ge0$ with $L_0 2^m\ge R$.
For $b>0$,
\[
 \min(R,b^{-1})\le L_0+
   \sum_{j=0}^{m-1} L_0 2^j\ind_{\{b\le1/(L_0 2^j)\}} .
\]
Apply \eqref{diff:small} on each layer with $b=|G_{xx}|$.
Each contributes at most $C(1+K_h^k(E))$ and $m=O(1+\log R)$.
\end{proof}

\subsection{Approximation by a probability law}

Convolving $f$ with $L_a$ alone gives an error of order $a$.
We cancel the first-order term. The resulting function can be
negative in the tails, so we add a small multiple of a broader
Cauchy density.

\begin{lemma}\label{diff:approx}
Suppose \eqref{diff:tail}--\eqref{diff:local} hold. There is a
constant $C_*>1$ such that if $R\ge4$, $0<a\le1/2$,
\begin{equation}\label{diff:room}
 \inf_{|w|\le R} f(w)\ge C_* a,\qquad
 C_* aR^2\le1 ,
\end{equation}
there is a probability density $b$ with $q=L_a*b$ satisfying,
for $0<h\le1$,
\begin{align}
 &\left|\log(1+F_q(h))-\log(1+F_f(h))\right|\notag\\
 &\hspace{10mm}\le C\left(
       \frac{a(1+\log R)}{hR}
       +\frac{a^2}{h}(1+\log(2/h))+h^{1/8}\right).
                                                 \label{diff:price}
\end{align}
The same $q$ works at every height in this estimate.
\end{lemma}

\begin{proof}
Set
\[
 S_a(w)=2L_a(w)-L_{2a}(w)
   =\frac{6a^3}{\pi(w^2+a^2)(w^2+4a^2)},\qquad
 f_a=S_a*f,\qquad v_a=2f-L_a*f .
\]
Then $S_a$ is a probability density and $L_a*v_a=f_a$. We have
\begin{equation}\label{diff:errors}
 (1+w^2)|f_a(w)-f(w)|\le C_1a^2,\qquad
 (1+w^2)|v_a(w)-f_a(w)|\le C_2 a .
\end{equation}
For $|t|\le1$ use \eqref{diff:curve}. For $|t|>1$,
$w^2\le2(w\pm t)^2+2t^2$ gives
\[
 (1+w^2)|f(w+t)+f(w-t)-2f(w)|
 \le 6C+2t^2(f(w+t)+f(w-t)).
\]
This is $O(t^2)$, so integrating the second difference against
$S_a/2$ gives the first bound by $t^2S_a(t)\le6a^2L_a(t)$.
Integrating against $L_a/2$ gives $O(a)$, using
$t^2L_a(t)\le a/\pi$ and $\int_{|t|>1} L_a(t)\dd t=O(a)$.
This gives the second bound after increasing $C_2$.

Put
\[
 \theta=4\pi C_2 a/R,\qquad
 b=(1-\theta)v_a+\theta L_{R-a},\qquad
 q=(1-\theta)f_a+\theta L_R .
\]
We may take $C_2\ge1$ and then $C_*$ large enough that
$\theta\le1/2$. On $[-R,R]$, \eqref{diff:room} and
\eqref{diff:errors} imply $v_a\ge0$. Outside, the negative part
of $v_a$ is at most $C_2a/(1+w^2)$, and
$L_{R-a}(w)\ge R/(4\pi w^2)$. Hence $b$ is nonnegative, has
mass one and $L_a*b=q$.

Both $q$ and $k_s=(1-s)f+sq$ satisfy the local comparability
of Lemma~\ref{diff:layer} uniformly, since \eqref{diff:local}
passes through convolution with a positive kernel and is uniform
for $L_R$, $R\ge1$. We also have $k_s\ge f/2$. In fact, with
$j=(1-\theta)f+\theta L_R$, the difference $|q-j|$ is at most
$C_1a^2/(1+w^2)$, whereas
$\theta L_R(w)\ge4C_2 a/(R^2(1+w^2))$.
The second inequality in \eqref{diff:room} suffices.
Since $\theta R=4\pi C_2a$, the densities $f$, $q$ and $k_s$
are bounded above by a common multiple of $(1+w^2)^{-1}$. Fix $E_*$ for this
family as in Lemma~\ref{diff:outside}.

For $|E|\le E_*$ apply Lemma~\ref{diff:site}. Use
\[
 q-f=(q-j)+\theta(L_R-f)
\]
and average the reference value $v=W_0$ under $k_s$ restricted
to $[-1,1]$ and normalised, at a bounded cost.
For $q-j$ use \eqref{diff:errors} and
\begin{equation}\label{diff:tau}
 \int_\R\frac{|\tau(w)|}{1+w^2}\dd w
       \le C_{E_*,d}(1+\log(2/h)).
\end{equation}
To see this write $z=v-1/G_{00}$, so $\im z\ge h$,
$|z|\le C_{E_*,d}/h$ and $\tau(w)=(w-v)(v-z)/(w-z)$.
On $|w|\le2(1+|z|)$ bound $|\tau|$ by
$|w-v|+|w-v|^2/|w-z|$. On the remaining set use
$|\tau|\le C(1+|z|)$. The contribution to
$|\dd K_h^{k_s}(E)/\dd s|$ from $q-j$ is therefore at most
\[
 C\,a^2 h^{-1}(1+\log(2/h)) K_h^{k_s}(E).
\]

In the term with $L_R$, take the signed average before estimating
its size. The real-linear representation of $T_0$ and the
Poisson formula give
\[
 \left|\int T_0(W,w)L_R(w)\dd w\right|
 \le (8/h) A_0(W)\, |\tau(-\ii R)| .
\]
The function $\tau$ is bounded and analytic
in the lower half-plane. Since $|z+\ii R|\ge c(R+|v-z|)$,
\[
 |\tau(-\ii R)|\le C\min(R,|G_{00}|^{-1}).
\]
Lemma~\ref{diff:layer} thus gives a contribution at most
$C\theta h^{-1}(1+\log R)(1+K_h^{k_s}(E))$.
For the subtracted density $f$, the rank-one identity gives
\[
 |\tau(w)| A_0(W)= |w-v|\sqrt{A_0(W)A_0(W^{0,w})}.
\]
Bound the product by
$\tfrac12(|w-v|^2 A_0(W)+A_0(W^{0,w}))$.
The first term uses the second moment in \eqref{diff:tail}.
The second uses $f\le2k_s$ to return to the original column
expectation under $k_s$. This term is at most
$C\theta h^{-1} K_h^{k_s}(E)$.

Combining the three bounds and dividing by $1+K_h^{k_s}(E)$
bounds the absolute logarithmic derivative by
\[
 \eta=C\left(a(1+\log R)/(hR)+a^2 h^{-1}(1+\log(2/h))\right).
\]
Integrate along the segment and then over $[-E_*,E_*]$.
In either order of $f,q$ we get
\[
 1+F_f(h)\le e^\eta(1+F_q(h))
       +(2E_*-1)(e^\eta-1)+C h^{1/8}
\]
by Lemma~\ref{diff:outside}. Dividing by $e^\eta(1+F_q(h))$
and using $1-e^{-\eta}\le\eta$ gives \eqref{diff:price}.
\end{proof}

\subsection{A summable comparison on successive scales}

\begin{proposition}\label{diff:finite}
Under \eqref{diff:tail}--\eqref{diff:local}, $F_f(h)$ has a
finite limit as $h\downarrow0$.
\end{proposition}
\begin{proof}
Choose $0<\epsilon<1$ so that $(3+4\epsilon)\alpha<1$.
For integers $n\ge1$ put
\[
 H_n=2^{-11n},\qquad Y_n=n^{1+\epsilon},\qquad
 Z_n=n^\epsilon,\qquad R_n=Y_n^3 Z_n,\qquad a_n=Y_n^2 H_n .
\]
The lower bound in \eqref{diff:tail} gives
\[
 \inf_{|w|\le R_n}f(w)\ge
 c\exp(-C'n^{(3+4\epsilon)\alpha})\gg a_n,
\]
where the ratio tends to infinity. Also $a_nR_n^2\to0$.
Thus Lemma~\ref{diff:approx} applies for large $n$.
For $H_n\le h\le t\le H_{n-1}=2048H_n$, compare at $h$ with
$q_n=L_{a_n}*b_n$, then use Lemma~\ref{diff:width} between $h$
and $t$, and finally return to $f$ at $t$. We have $t\le a_n$
eventually. By \eqref{diff:price}, the sum of the errors at the endpoints is bounded by
\[
 C\left(
 \frac{1+\log R_n}{Y_n Z_n}+ nY_n^4H_n + H_n^{1/8}
 \right)=O(Y_n^{-1}).
\]
The error in comparing the heights is at most
$128\sqrt{2048}/Y_n$. Thus with $P(h)=\log(1+F_f(h))$,
\begin{equation}\label{diff:grid}
 P(h)-P(t)\le e_n,\qquad e_n=C/Y_n,\qquad
             \sum_{n\ge1}e_n<\infty .
\end{equation}
The inequality is one-sided. The sequence
$P(H_n)+\sum_{j>n}e_j$ is eventually nonincreasing and nonnegative,
so $P(H_n)$ has a finite limit. The bounds
$P(H_n)-e_n\le P(h)\le P(H_{n-1})+e_n$ hold on the entire
interval. Exponentiating gives convergence at all heights.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:diffusion}]
All polynomial moments of $f_p$ are finite by comparison on
$[1,\infty)$ with $\exp(-v^{2p})$. In particular the normalising
constant exists. At fixed $\lambda>0$, set
$f(w)=\lambda^{-1} f_p(w/\lambda)$.
The inequality $(1+v^2)^p\le1+|v|^{2p}$ gives
\eqref{diff:tail} with $\alpha=2p$. The logarithmic derivative
of $f$ is bounded and $(1+w^2)f''(w)$ is bounded. Integrating
the first and second derivatives gives \eqref{diff:local} and
\eqref{diff:curve}, respectively. The strict condition $p<1/6$
is precisely what permits $(3+4\epsilon)2p<1$ in the choice of
scales. The argument gives no convergence assertion at equality.

Proposition~\ref{diff:finite} gives a finite limit $L$ for every
fixed $\lambda>0$. Lemma~\ref{diff:lower} makes it positive for
all sufficiently small fixed $\lambda>0$ when $d\ge3$.
Proposition~\ref{prop:timegap} and lattice symmetry now give
both limits with $D=2dL/\pi$. All auxiliary convolutions were
removed in \eqref{diff:grid} before taking the limit.
\end{proof}

\subsection{Distributions with polynomial tails}

\begin{corollary}\label{diff:student}
For $d\ge3$ put $m_0(d)=\lceil(n_d+2)/2\rceil$, with $n_d$
as in Lemma~\ref{diff:lower}. The conclusions of
Theorem~\ref{main:diffusion} also hold for an even probability
density $f$ satisfying \eqref{diff:curve} and
\[
 c(1+v^2)^{-m}\le f(v)\le C(1+v^2)^{-m}
 \qquad(v\in\R),\qquad m\in\mathbb N,\quad m\ge m_0(d).
\]
In this case the small-coupling threshold may depend on $f$.
\end{corollary}
\begin{proof}
Since $2m\ge n_d+2$, the $n_d$th moment is finite.
The two polynomial bounds imply \eqref{diff:local} and
\eqref{diff:tail} for any fixed $0<\alpha<1/3$. These properties
persist under any fixed positive dilation. For the second
difference of the dilated law use \eqref{diff:curve} for steps
up to $\min(1,\lambda)$ and the upper bound for the remaining
steps of length at most one, increasing the constant.
Apply Proposition~\ref{diff:finite}, Lemma~\ref{diff:lower}
and Proposition~\ref{prop:timegap}.
\end{proof}

For example, the density proportional to $(1+v^2/b^2)^{-m}$
with $b>0$ satisfies the second-difference bound by differentiation.
The choice $b^2=2m-1$ gives the Student law with $2m-1$ degrees
of freedom. The explicit choice $n_d=10^7(B+2)+2$ with $B\ge1$
gives $m_0(d)\ge15\,000\,002$ and hence at least $30\,000\,003$
degrees of freedom for this application. These large numbers
come from a sufficient moment condition in the truncation
argument. They give no lower bound on the number of moments
necessary for diffusion.
\clearpage
\section{Three notions of an edge}\label{ed:scope}

Theorem~\ref{main:windows} allows the inward distances to be
arbitrarily small if we then choose the coupling sufficiently
small. It gives no location for the boundary of the conducting
region at a given coupling. We distinguish the ends of the
almost sure spectrum, the extreme eigenvalues in a large cube
and the boundaries of strong localisation.

Write $\nu$ for the common site law. To show the dependence on
the coupling we write
\[
 H_\lambda=A+\lambda V,\qquad
 N_\lambda(B)=\E\langle\delta_0,\ind_B(H_\lambda)\delta_0\rangle .
\]
Thus $N_\lambda$ denotes the density-of-states \emph{measure}.
The integrated density of states at $E$ is $N_\lambda((-\infty,E])$.
In Sections~\ref{ed:scope}--\ref{ed:tests} we write $\Lambda_L=[-L,L]^d\cap\Z^d$ and impose Dirichlet boundary
conditions by extending vectors by zero.

For example, let the site values be $-1$ and $1$, each with
probability $1/2$. For $\lambda>0$ the top of the spectrum is
almost surely $2d+\lambda$ (Proposition~\ref{ed:elementary}).
How much of the spectrum near this endpoint do we see in a finite
cube? We show that in dimension $d\ge3$, even in a cube of radius
$\lceil\lambda^{-5}\rceil$, the largest eigenvalue exceeds $2d$
by an amount of order $\lambda^2$ with probability tending to one.
We determine the coefficient for a general subgaussian law.
For bounded potentials with a bounded density we also give bounds
on the two extreme points of the set where strong localisation
fails.

\subsection{Quadratic displacement and the mass on either side}

For $d\ge3$ suppose the site law has a finite mean $a$, variance
$\sigma_V^2$ and a subgaussian bound
\begin{equation}\label{ed:sub}
 \E e^{t(V_0-a)}\le e^{R^2t^2/2}\qquad(t\in\R)
\end{equation}
for some $R>0$. Every Gaussian law and every bounded law, including
a two-valued law, satisfies this bound. Write $dq$ for normalised Haar measure on
$\TT^d=(\R/2\pi\Z)^d$. In the estimates at the edges $\beta$
denotes the coefficient of the quadratic shift. Put
\begin{equation}\label{ed:cut}
 \beta=\sigma_V^2\int_{\TT^d}
      \frac{\dd q}{2d-2\sum_{j=1}^d\cos q_j},
 \qquad b_\pm(v)=\lambda a\pm\bigl(2d+(\beta+v)\lambda^2\bigr).
\end{equation}
The integral is finite by comparison with $|q|^{-2}$ near zero.

\begin{theorem}\label{ed:box}
Fix $\epsilon>0$. In the Dirichlet cube of radius
$\lceil\lambda^{-5}\rceil$, let $\ell_-$ and $\ell_+$ be the
smallest and largest eigenvalues. For all sufficiently small
$\lambda>0$,
\begin{align}
 \Pp\left\{\max_{\pm}|\ell_\pm-b_\pm(0)|>
                         \epsilon\lambda^2\right\}
    &\le e^{-\lambda^{-1/7}/32},\label{ed:extremes}\\
 N_\lambda\bigl(\R\setminus[b_-(\epsilon),b_+(\epsilon)]\bigr)
    &\le e^{-\lambda^{-1/14}/8}.\label{ed:outer}
\end{align}
There are positive constants $c,C$ depending only on the law,
$d$ and $\epsilon$ such that
\begin{align}
 c\lambda^d&\le N_\lambda((-\infty,b_-(-\epsilon)])\le C\lambda^d,
                  \label{ed:inleft}\\
 c\lambda^d&\le N_\lambda((b_+(-\epsilon),\infty))\le C\lambda^d .
                  \label{ed:inright}
\end{align}
\end{theorem}

For example, subtracting the bound in \eqref{ed:outer} from the
lower bound in \eqref{ed:inright} shows that the interval between
$b_+(-\epsilon)$ and $b_+(\epsilon)$ carries mass of order
$\lambda^d$. This conclusion makes sense even when the measure
has no density. Whether $b_+(0)$ is a mobility edge is a separate
question.

\subsection{Localisation boundaries}

We now assume that $\nu$ has bounded support and a bounded Lebesgue
density. Call an energy $E$ strongly localised if it has an open
neighbourhood $U$ such that every compact interval $J\subset U$
and every nonnegative integer $p$ satisfy
\begin{equation}\label{ed:loc}
 \E\sup_{t\in\R}\sum_{x\in\Z^d}(1+\|x\|_\infty)^p
  |\langle\delta_x,e^{-\ii tH_\lambda}\ind_J(H_\lambda)\delta_0\rangle|^2
  <\infty .
\end{equation}
The supremum is measurable by truncation of the sum and restriction
to rational times. Let $\mathcal L_\lambda$ denote this open set
and let $\mathcal D_\lambda=\R\setminus\mathcal L_\lambda$.
Germinet and Klein~\cite{edGK} formulate the transport transition
in terms of local transport exponents and strong dynamical
localisation with smooth energy cutoffs. We use interval
projections in \eqref{ed:loc}. For the equivalence of the two
localisation criteria in our setting see Section~\ref{ed:formal} of the appendix.

\begin{theorem}\label{ed:boundary}
Suppose $d\ge3$. Fix $\epsilon>0$ and $0<\delta<1$.
For all sufficiently small $\lambda>0$, $\mathcal D_\lambda$ is
nonempty and compact. Its minimum $E_-$ and maximum $E_+$ satisfy
\begin{align}
 b_-(\epsilon)&\le E_-\le \lambda a-2d+\delta,\label{ed:bracketL}\\
 \lambda a+2d-\delta &\le E_+\le b_+(\epsilon).\label{ed:bracketR}
\end{align}
There is spectrum of width at least $c_\nu\lambda$ beyond each
outer bound, with $c_\nu>0$. The spectrum there is almost surely
pure point, with stretched exponentially decaying eigenvectors.
Moreover, for either $F=E_-$ or $F=E_+$ and every compact interval
$J$ containing $F$ in its interior, some positive integer $p$ satisfies
\begin{equation}\label{ed:div}
 \lim_{T\to\infty}\frac1T\int_0^T
 \E\sum_x(1+\|x\|_\infty)^p
 |\langle\delta_x,e^{-\ii tH_\lambda}\ind_J(H_\lambda)\delta_0\rangle|^2
 \,\dd t=+\infty .
\end{equation}
\end{theorem}

In particular $E_\pm-\lambda a\to\pm2d$ as $\lambda\downarrow0$.
The threshold for $\lambda$ depends on $\delta$, so we cannot
send $\delta$ to zero while keeping $\lambda$ fixed. The bounds
allow further boundary points between $E_-$ and $E_+$.

\subsection{Earlier work}

Elgart~\cite{edElgart} studied localisation in the Lifshitz tail
regime of the three-dimensional model using a renormalised energy.
For Gaussian disorder in three dimensions, Barez and
Long~\cite[Theorem~B]{edBarez} give a fractional-moment localisation
estimate outside the two quadratically shifted energies, with a
fixed positive margin in the coefficient. Our Gaussian result in
Theorem~\ref{ed:box} concerns the eigenvalues and the density of
states. The localisation assertion in Theorem~\ref{ed:boundary}
requires bounded support and a bounded density.

We prove Theorem~\ref{ed:box} in
Sections~\ref{ed:dos}--\ref{ed:mass}. The proof of
Theorem~\ref{ed:boundary} in Section~\ref{ed:fronts} uses three
estimates identified in Section~\ref{ed:formal} of the appendix.

\section{The spectrum and the density of states}\label{ed:dos}

\begin{proposition}\label{ed:elementary}
For every probability law on $\R$ and $d\ge1$, almost surely
simultaneously for all $\lambda\in\R$,
\begin{equation}\label{ed:support}
 \operatorname{spec}H_\lambda=\operatorname{supp}N_\lambda
 =\bigcup_{v\in\operatorname{supp}\nu}
       [\lambda v-2d,\lambda v+2d].
\end{equation}
The measure $N_\lambda$ has no atoms. For each fixed $E,\lambda$ the
probability of an eigenvalue at $E$ is zero. If $\nu\le B\,\dd x$,
then $N_\lambda\le(B/\lambda)\,\dd x$ for every $\lambda>0$.
Writing $F_{\lambda,L}(E)$ for the expected number of eigenvalues
at most $E$ of the Dirichlet restriction to $\Lambda_L$, divided
by $|\Lambda_L|$, one has
\begin{equation}\label{ed:count}
 \sup_E|F_{\lambda,L}(E)-N_\lambda((-\infty,E])|
 \le\frac{2d}{L+1}\qquad (L\in\mathbb N_0).
\end{equation}
\end{proposition}

\begin{proof}
For $\lambda\ne0$ take the multiplication domain of $V$.
Finite-support vectors form a core, and $A$ is a bounded
self-adjoint perturbation. For $\lambda=0$ the operator is $A$
on all of $\ell^2$. We recall the argument for the almost sure
spectrum~\cite{edKirsch}, keeping track of the exceptional set
as $\lambda$ varies.

Fix a countable dense subset of $\operatorname{supp}\nu$.
For each member of this subset, each positive rational tolerance
and each cube size, a prescribed cube has positive probability of
having all its site values within that tolerance of the chosen
member. Take infinitely many disjoint cubes and use independence.
Almost surely the desired cubes exist for all these choices at once,
and every site value belongs to the support.
On this same event, normalised plane waves cut off to those cubes
give approximate eigenvectors for every energy in the displayed
union, simultaneously for all $\lambda$. The hopping error tends
to zero since the ratio of boundary size to volume tends to zero.
An energy outside the union has distance greater than $2d$ from
the closed set $\lambda\operatorname{supp}\nu$. Inverting the diagonal part and using
$\|A\|\le2d$ proves the reverse inclusion. An open interval has
zero $N_\lambda$-mass exactly when its spectral projection vanishes
almost surely, by positivity and stationarity. This identifies the
deterministic support in \eqref{ed:support} for each $\lambda$.

For absence of atoms, use the dimension argument of Delyon and
Souillard~\cite{edDelyon}. Fix $E,\lambda$ and put
$P=\ind_{\{E\}}(H_\lambda)$. Inside a cube of side $m\ge2$,
a solution of $(H_\lambda-E)\psi=0$ is determined by its values
on the first two slices perpendicular to the first axis and the
exterior neighbours in the transverse directions. The equation
determines each successive slice from the preceding two and those
exterior data. The restriction of $\operatorname{ran}P$ to the cube
therefore has dimension at most $C_d m^{d-1}$. The compression
of $P$ is a positive contraction, so its expected trace $m^dN_\lambda(\{E\})$
is at most $C_d m^{d-1}$. Let $m\to\infty$. The projection vanishes
almost surely for this fixed $E$, with an exceptional set that may
depend on $E$.

To pass from Dirichlet eigenvalue counts to the density of states,
remove all bonds crossing the boundary of a cube. At a nonreal $z$
the resolvent changes by an
operator of rank $O(|\partial\Lambda_L|)$ and norm at most
$2/|\im z|$. Hence the expected normalised Dirichlet trace of the
resolvent converges to the Stieltjes transform of $N_\lambda$.
This implies weak convergence since the limiting measure has mass
one. Absence of atoms gives convergence of the distribution
functions at every energy. To see the rate, tile a larger cube of
side $k(2L+1)$ for odd $k$ by cubes of side $2L+1$. The rank of the
difference on removing all edges between tiles is at most twice
the number of removed edges. The min--max principle bounds the
difference of the normalised counts by $2d/(2L+1)$. Taking
expectations and sending $k\to\infty$ proves \eqref{ed:count}.

For the Wegner estimate~\cite{Wegner}, condition on all sites
except the origin. At $z=E+\ii h$, $h>0$, the diagonal resolvent
is $(\lambda V_0-w)^{-1}$, where $\im w\ge h$ by the Schur
complement. Integration of its imaginary part against a density
bounded by $B$ gives at most $\pi B/\lambda$. The Poisson kernels
divided by $\pi$ are an approximate identity. Testing against
nonnegative continuous functions of compact support proves the
measure inequality.
\end{proof}

Wegner~\cite{Wegner} also considered a lower bound.
Hislop and M\"uller~\cite[Theorem~1 and its proof]{edHislop}
partition the volume into cubes of fixed size to obtain a positive
lower bound which persists in infinite volume. In their theorem the site
density is essentially bounded below by a positive constant on an
interval $[w_-,w_+]$, and the integrated density of states is
absolutely continuous. With the coupling absorbed into the site
variable, the density of states is then bounded below almost
everywhere on compact subintervals of
$(-2d+w_-,2d+w_+)$. The bounds \eqref{ed:inleft}--\eqref{ed:inright}
give the mass beyond thresholds that move with $\lambda$ for laws
satisfying \eqref{ed:sub}, including purely atomic laws.

\section{Confinement and trial states}\label{ed:finite}

Set $W=V-a$, $D_0=2d-A$ and $P=I-D_0/(4d)$. The operator $P$ is
the transition matrix of a lazy simple random walk. Multiplication
by $(-1)^{\|x\|_1}$ reverses the sign of $A$ and preserves the
diagonal. In a Dirichlet cube with extreme eigenvalues
$\ell_-,\ell_+$ of $H_\lambda$, the lowest eigenvalues of
$D_0+\lambda W$ and $D_0-\lambda W$ are therefore
$\ell_--(\lambda a-2d)$ and $(\lambda a+2d)-\ell_+$,
respectively. These are signed distances from the shifted free
band edges, positive towards the interior of the band.
For a real vector $\psi$ of finite support put
\[
 [Y]_\psi=\sum_x\psi(x)^2Y(x),\qquad
 s(\psi)^2=\langle\psi,D_0\psi\rangle
   =\sum_{\{x,y\}:x\sim y}|\psi(x)-\psi(y)|^2 ,
\]
where each bond occurs once. We use unit vectors unless a trial
state is explicitly left unnormalised. Real vectors suffice by
symmetry of the matrices. In this section set
\[
 r=\lambda^{-1/14},\qquad L=\lceil e^r\rceil.
\]
We work on $\Lambda_L$ to make the counting error
\eqref{ed:count} negligible even on the scale of \eqref{ed:outer}.

\subsection{Local averages against a slowly varying weight}

It suffices to average in three directions, whatever the dimension
$d\ge3$. For dyadic $\ell\ge1$, let $Q_\ell$ average translates by
$\{0,\ldots,\ell-1\}^3$ in the first three coordinates.
For a translation $\theta_z f(x)=f(x+z)$,
\begin{equation}\label{ed:translation}
 \|\theta_z\psi-\psi\|_2\le |z|_1s(\psi),\qquad
 \|\theta_z(\psi^2)-\psi^2\|_1\le 2|z|_1s(\psi).
\end{equation}
The first estimate follows by telescoping along lattice bonds and
the second by Cauchy--Schwarz.

\begin{lemma}\label{ed:average}
Fix $K,C_0>0$ and $\eta>0$. Consider at most $O(r^{C_0})$
stationary real fields $Y$, each determined at $x$ by the site
variables within distance $C_0r^3$ of $x$ in the maximum norm.
Assume $\E e^{c|Y(0)|}\le C$ uniformly for some $c,C>0$.
Except on an event of probability at most $e^{-r^2}$, for all these
fields and all unit vectors supported in $\Lambda_L$ with
$s(\psi)\le K\lambda r$,
\begin{equation}\label{ed:averageest}
 |[Y]_\psi-\E Y(0)|\le\eta
\end{equation}
when $\lambda$ is sufficiently small.
\end{lemma}

\begin{proof}
Let $m=\lceil r^6\rceil$. We first bound all the fields on the
cube obtained by enlarging $\Lambda_L$ by $2m$ in each direction.
The logarithm of the number of pairs of a field and a site is
$O_d(r)+O(\log r)$. By the exponential moment bound and a union
bound, all the values have modulus at most $C_1r^2$ except on an
event of probability at most $e^{-2r^2}$.

For each cube of side $m$ starting in $\Lambda_L$, separate its
sites by their residues in every coordinate modulo
$\lceil 2C_0r^3\rceil+1$. Within each class the variables are
independent, and every class contains at least $c_1r^{3d}$ sites
for large $r$. By Taylor expansion and the moment hypothesis, the
moment generating function of each centred variable is at most
$\exp(C_2t^2)$ for $|t|\le c/2$. Applying Markov's inequality to
the exponential of the sum in a class, with $|t|$ small and fixed
and with both signs of $t$, gives probability at most
$2e^{-c_\eta r^{3d}}$ that the class average differs from its
mean by more than $\eta/2$. Summing over the fields, classes and
starting sites shows that all cube averages are within $\eta/2$
of their means except with probability at most $e^{-2r^2}$.
By \eqref{ed:translation}, replacing $Y$ by these averages in
$[Y]_\psi$ costs at most $2dm C_1r^2 s(\psi)=O(r^{-5})$.
This proves the claim.
\end{proof}

\subsection{The finite-range corrector}

For a fixed positive integer $N$, define
\[
 \chi_N=\frac1{4d}\sum_{j=0}^{N-1}P^jW,\qquad
 R_N=P^NW,\qquad D_0\chi_N=W-R_N.
\]
Thus we can estimate the contribution of $W$ in two parts. We
sum by parts for $D_0\chi_N$ and average $R_N$ over cubes of
increasing side. Put
$G_N(x)=\tfrac12\sum_{y\sim x}|\chi_N(y)-\chi_N(x)|^2$.
Writing $p_j=P^j(0,0)$, independence and stationarity give
\begin{align}
 \E(\chi_N W)(0)&=\beta_N:=\frac{\sigma_V^2}{4d}
                       \sum_{j<N}p_j \ \uparrow\ \beta,\label{ed:betaN}\\
 \E G_N(0)&=\E(\chi_ND\chi_N)(0)
       =\beta_N-\frac{\sigma_V^2}{4d}\sum_{j=N}^{2N-1}p_j
       \le\beta_N .\label{ed:gradient}
\end{align}
For the first limit, the Fourier multiplier of $P$ takes values
in $[0,1]$. Monotone convergence for its geometric series gives
\eqref{ed:cut}. In particular $p_{2N}\to0$.
The factor $1/2$ in $G_N$ compensates for counting each bond
from both endpoints.

\begin{lemma}\label{ed:remainder}
For every $\delta>0$ and fixed $K$, choose $N$ sufficiently large.
For all sufficiently small $\lambda$, except on an event of
probability at most $e^{-r^2/2}$, every unit vector supported in
$\Lambda_L$ with $s=s(\psi)\le K\lambda r$ satisfies
\[
 |[R_N]_\psi|\le\delta(\lambda+s),\qquad
 [G_N]_\psi\le\beta+\delta .
\]
\end{lemma}

\begin{proof}
Let $\ell_*$ be the least dyadic integer at least $r^{12}$.
For $Z=W$ or $R_N$, the coefficients of $Q_\ell Z(x)$ as a
linear combination of $W$ have squared sum at most $\ell^{-3}$.
For $R_N$ this follows by convolution with a probability kernel,
and the squared sum is also at most $p_{2N}$ by interchanging
the kernels. Independence and \eqref{ed:sub} thus give, for
$1\le\ell\le\ell_*$ dyadic,
\begin{equation}\label{ed:sup}
 \sup_{x\in\Lambda_{L+6\ell_*}}|Q_\ell Z(x)|
      \le C_3r\ell^{-3/2}
\end{equation}
simultaneously outside an event of probability at most $e^{-2r^2}$.
For each fixed site and scale the probability of exceeding the
bound is at most $2\exp(-C_3^2r^2/(2R^2))$, and the logarithm
of the number of pairs of sites and scales is $O(r+\log r)$. Hence
$|[Q_{\ell_*}Z]_\psi|=O(r^{-17})=o(\lambda)$.

Since $Q_{2\ell}Z$ averages eight translates of $Q_\ell Z$,
\eqref{ed:translation} and \eqref{ed:sup} bound each increment by
\begin{equation}\label{ed:coarse}
 |[Q_\ell Z-Q_{2\ell}Z]_\psi|\le C_4 r\ell^{-1/2}s .
\end{equation}
The sum over dyadic $\ell>r^3$ is $O(r^{-1/2}s)$.
For smaller $\ell$ the factor $r$ in \eqref{ed:coarse} would
give too large a bound. We apply Lemma~\ref{ed:average} to
$\ell^3|Q_\ell R_N|^2$ and its translates by vectors of maximum
norm at most $3\ell$. The uniform exponential moment follows by
integrating the subgaussian tail just proved for a single test.
The dependence radius is at most $N+4\ell$. Hence for
$\ell\le r^3$ each such translate obeys
\[
 [|\theta_z Q_\ell R_N|^2]_\psi
 \le \sigma_V^2\min(\ell^{-3},p_{2N})+\eta\ell^{-3}.
\]
Applying Cauchy--Schwarz to the difference of the two weights,
factored as $(\psi-\theta_{-z}\psi)(\psi+\theta_{-z}\psi)$,
gives the sharper increment bound
\[
 |[Q_\ell R_N-Q_{2\ell}R_N]_\psi|
 \le 6\ell s\bigl(\sigma_V^2\min(\ell^{-3},p_{2N})
                         +\eta\ell^{-3}\bigr)^{1/2}.
\]
The coefficient of $s$ is dominated for $\eta\le1$ by a constant
times $\ell^{-1/2}$, summable over dyadic scales. Choose $\eta$
small and then $N$ large so the sum of these coefficients is
less than $\delta/2$, by dominated convergence. Telescoping
from $\ell=1$ to $\ell_*$ now gives the first assertion.
For fixed $N$, $G_N$ also has an exponential moment, since it is
a finite sum of squares of subgaussian variables. Include it
in Lemma~\ref{ed:average} with tolerance at most $\delta$ and
use \eqref{ed:gradient}.
\end{proof}

\subsection{Bounds on the two quadratic forms}

\begin{proposition}\label{ed:large}
For either sign the lowest Dirichlet eigenvalue of $D_0\pm\lambda W$
on $\Lambda_L$ is at least $-(\beta+\epsilon)\lambda^2$,
simultaneously except with probability at most $e^{-r^2/4}$ for
small $\lambda$. Conversely, in a cube of radius
$\lceil K_0/\lambda\rceil$ centred at the origin each of the two
lowest eigenvalues, one for each sign, is at most
$-(\beta-\epsilon/2)\lambda^2$ except on an event of probability
at most $e^{-r^2/4}$. Here $K_0$ can depend on $\epsilon,d,\nu$.
\end{proposition}

\begin{proof}
First sum \eqref{ed:coarse} for $W$ over all dyadic scales.
For every unit vector in the large cube,
$|[W]_\psi|\le C_5 r s+o(\lambda)$.
Thus for $s\ge K\lambda r$, $K>C_5$, the kinetic energy absorbs
the term $C_5\lambda r s$. For $s\le K\lambda r$, summation by
parts over bonds gives
\[
 |[D_0\chi_N]_\psi|\le
 s\left(\sum_{\{x,y\}:x\sim y}|\chi_N(x)-\chi_N(y)|^2
               |\psi(x)+\psi(y)|^2\right)^{1/2}
 \le 2s\sqrt{[G_N]_\psi}.
\]
By Lemma~\ref{ed:remainder} both forms are bounded below by
\[
 s^2-\lambda(2\sqrt{\beta+\delta}+\delta)s-\delta\lambda^2
 \ \ge -\left((\sqrt{\beta+\delta}+\delta/2)^2+\delta\right)\lambda^2 .
\]
Take $\delta>0$ sufficiently small to prove the lower bound.

For the converse let $\phi$ be the normalised positive Dirichlet
ground state of $D_0$ in the smaller cube of radius
$m=\lceil K_0/\lambda\rceil$, extended by zero. The product of
the one-dimensional sine eigenvectors gives
$\|\phi\|_\infty^2\le C_d m^{-d}$ and $s(\phi)\le C_d/m$.
Use the trial state $\psi=(1-\tau\lambda\chi_N)\phi$ for
$D_0+\tau\lambda W$, $\tau=\pm1$.
For any fixed $\eta>0$,
\[
 \Pp\{|[W]_\phi|>\eta\lambda\}
 \le 2\exp\left(-\frac{\eta^2\lambda^2}{2R^2\sum_x\phi(x)^4}\right)
 \le 2\exp(-c\eta^2\lambda^2 m^d).
\]
Since $d\ge3$, this is at most $e^{-r^2}$ for small $\lambda$.
Lemma~\ref{ed:average} applies to $\chi_N W$ and $G_N$ for fixed
$N$. On the event in \eqref{ed:sup} we also have
$|\chi_N|+|W|\le C_N r$ throughout the smaller cube and its
neighbours. In particular $\|\psi\|^2=1+o(1)$.

Compute the gradient norm using both orientations of each bond
with weight $1/2$. In the product rule for $\chi_N\phi$ the
term with $\phi(x)(\chi_N(y)-\chi_N(x))$ has norm
$\sqrt{[G_N]_\phi}$. The term with
$\chi_N(y)(\phi(y)-\phi(x))$ has norm at most $C_N r s(\phi)$.
Consequently
\begin{align*}
 \lambda^{-1}s(\psi)&\le C_d/K_0+\sqrt{\beta_N+\eta}+o(1),\\
 \lambda^{-2}\tau\lambda[W]_\psi
   &\le \eta-2(\beta_N-\eta)+O_N(\lambda r^3).
\end{align*}
Here the quadratic expressions $s(\cdot)^2$ and $[W]_{\cdot}$
are used without normalisation. The last error bounds the
$\lambda^3[W\chi_N^2]_\phi$ term after division by $\lambda^2$.
On squaring the first bound and adding the second, the right hand
side tends to $\beta_N-2\beta_N=-\beta_N$ as $\lambda$ tends to zero,
$K_0$ tends to infinity and $\eta$ tends to zero, in that order.
Choose $N$ so that $\beta_N$ is close enough to
$\beta$, then $\eta$ small, $K_0$ large and finally $\lambda$ small.
The resulting Rayleigh quotient is at most
$-(\beta-\epsilon/2)\lambda^2$. The stated exceptional probabilities
follow by addition of the bounds above.
\end{proof}

The cube of radius $\lceil\lambda^{-5}\rceil$ lies between the
two cubes in Proposition~\ref{ed:large} for small $\lambda$.
Monotonicity of the lowest Dirichlet eigenvalue under inclusion
and $2e^{-r^2/4}\le e^{-r^2/32}$ prove \eqref{ed:extremes}.

\section{Counting states near the two reference energies}\label{ed:mass}

\begin{proof}[Proof of \eqref{ed:outer}--\eqref{ed:inright}]
In the cube of radius $L=\lceil e^r\rceil$, Proposition~\ref{ed:large}
with margin $\epsilon/2$ excludes eigenvalues in both exterior tails
except on an event of probability at most $e^{-r^2/4}$. Even then
the sum of the normalised counts is at most one, since the tails
are disjoint. Applying \eqref{ed:count} at each endpoint bounds the
total mass in the two tails by $e^{-r^2/4}+4d/(L+1)\le e^{-r/8}$.

For the lower bounds, pack the large cube with translates of
the trial cube of radius $m=\lceil K_0/\lambda\rceil$ separated
by at least one unused layer. There are at least
$c_d|\Lambda_L|m^{-d}$ such cubes. Fix either sign. In each cube
the trial vector satisfies the upper bound of
Proposition~\ref{ed:large} with probability at least $1/2$.
The unused layers ensure that these vectors are orthogonal and
that all cross terms for the Hamiltonian vanish. Thus, by the
min--max principle, the tail contains at least one eigenvalue for
each cube where the bound holds. The margin $\epsilon/2$ gives a
strict inequality at the threshold. Taking expectations, dividing
by the volume and applying \eqref{ed:count} gives the required
lower bound $c\lambda^d$.

For the upper bounds, use instead the radius
$L'=\lceil\exp((2\lambda)^{-1/14})\rceil$. With probability at least
$1-\exp(-(2\lambda)^{-1/7}/4)$ the proposition at coupling
$2\lambda$ and margin one gives
\[
 D_0+\tau\lambda W=\tfrac12D_0+\tfrac12(D_0+2\tau\lambda W)
        \ge\tfrac12D_0-2(\beta+1)\lambda^2,\qquad \tau=\pm1 .
\]
On each spectral subspace below $(\epsilon-\beta)\lambda^2$,
including equality, $D_0$ therefore has quadratic form at most
$C\lambda^2$ times the squared norm.
In a Dirichlet cube of side $n=2L'+1$ the eigenvalues of $D_0$ are
\[
 \sum_{j=1}^d 4\sin^2\left(\frac{\pi k_j}{2(n+1)}\right),
 \qquad 1\le k_j\le n .
\]
At most $C'(n\lambda)^d$ are below or equal to $C\lambda^2$,
by $\sin t\ge 2t/\pi$ on $[0,\pi/2]$. Min--max thus bounds
both normalised counts by $C'\lambda^d$. The exceptional
probability and $2d/(L'+1)$ are $o(\lambda^d)$, as required.
\end{proof}

\section{The outer boundaries at fixed disorder}\label{ed:fronts}

Throughout this section $d\ge3$, $\lambda>0$, and $\nu$ has bounded
support and bounded density. Write $H=H_\lambda$ and $P_J=\ind_J(H)$.
We use the current measure \eqref{eq:current} of
Section~\ref{sec:current}. We write $K_h(E,u)$ and
$\sigma_h^0(E,u)$ for \eqref{eq:kh} and \eqref{eq:sharp} to show
the unit direction explicitly. As before, the normalised Poisson
response is $K_h(E,u)/\pi$.

\subsection{Localisation and conductivity estimates}

To bound $E_-$ and $E_+$ from the outside we need localisation
on the full lattice. A bound on the extreme eigenvalues of one
finite cube does not suffice. For the bounds from the inside we
use the fact that the two responses have positive limits at
certain energies and vanish in the region of strong localisation.
For the vanishing of the diagonal density of the current--current
correlation measure in the localisation regime see Combes, Germinet
and Hislop~\cite[Theorem~1]{CGH}.

\begin{proposition}[Exterior and interior estimates]\label{ed:inputs}
Fix $\epsilon>0$ and $0<\delta<1$. Put
\[
 O=\R\setminus[b_-(\epsilon),b_+(\epsilon)],\qquad
 W=\{E:\delta\le 2d-|E-\lambda a|\le 2-\delta\}.
\]
For all sufficiently small $\lambda>0$ the following hold.
\begin{enumerate}
\item On $O$ almost surely the spectral subspace is pure point and
has a complete family of stretched exponentially decaying
eigenvectors. Set $\gamma=\log(3/2)/\log 32$.
For some integrable random variable $Y$, almost surely
\begin{equation}\label{ed:envelope}
 \sum_x 2^{(\lambda^3\|x\|_\infty/1024)^\gamma}
   |\langle\delta_x,f_x(H)\delta_0\rangle|^2\le Y
\end{equation}
simultaneously for all families of Borel functions $f_x$ of
modulus at most one vanishing off $O$.
\item At every $E\in W$ there exists $0<\sigma(E)<\infty$ such that
for all unit $u$,
\[
 \lim_{h\downarrow0}\sigma_h^0(E,u)
 =\lim_{h\downarrow0}K_h(E,u)/\pi=\sigma(E).
\]
\item At each $E\in\mathcal L_\lambda$ and for each $0<\alpha<1$
there exist $C<\infty$ and a neighbourhood $U$ of $E$ such that
\[
 K_h(F,u)+\sigma_h^0(F,u)\le C h^\alpha
 \quad(F\in U,\ |u|=1,\ h>0).
\]
\end{enumerate}
\end{proposition}

\begin{proof}[Proof from the Lean estimates]
For part~1 we use the multiscale method of Fr\"ohlich and
Spencer~\cite{edFS}. At the initial scale we use confinement with
margin $\epsilon/2$. For energies below $b_-(\epsilon)$ this gives
a gap of at least $\epsilon\lambda^2/2$ in every box satisfying
the confinement bound and in all its Dirichlet subboxes. The
induction in the Lean proof extends the resolvent estimate to
larger boxes and gives a common integrable bound for the Borel
multipliers in \eqref{ed:envelope}. At each step the length scale
increases by a factor $32$ and the exponent by a factor $3/2$,
giving the stated $\gamma$. For the upper tail we apply the same
estimate to $-V$, conjugate by lattice parity and change the sign
of the operator. This interchanges the exterior intervals and
leaves $\sigma_V^2$ unchanged. The spectral conclusion and
\eqref{ed:envelope} hold on their union.

Part~2 is Theorem~\ref{main:windows} with inward distances
$\delta$ and $2-\delta$. The condition $0<\delta<1$ puts them
in the required order, and \eqref{win:intervals} is exactly $W$.

For part~3 we apply the local response estimate to
\eqref{ed:loc}. Since we allow all integer powers, the weights
$(1+\|x\|_\infty^2)^k$ used in that estimate and those in
\eqref{ed:loc} give equivalent conditions. We take the smaller
of the coupling thresholds in parts~1 and~2. The precise results
used in the three parts are listed in Section~\ref{ed:formal} of the appendix.
\end{proof}

Part~2 uses the construction of OpenAI~\cite{OpenAI} and its
formalisation by Xu~\cite{Xu}. The distance $\delta$ in this
part is fixed before $\lambda$ is chosen. We therefore cannot use
the proposition to locate the onset of conduction to order
$\lambda^2$.

\subsection{A test using time averages}

For a compact interval $J$ define
\[
 A_p(J,T)=\frac1T\int_0^T\E\sum_x(1+\|x\|_\infty)^p
          |\langle\delta_x,e^{-\ii tH}P_J\delta_0\rangle|^2\,\dd t .
\]
We allow $A_p(J,T)=+\infty$. To prove localisation in the interior
of $J$ it suffices to bound each moment along a sequence of times
tending to infinity. The sequence may depend on $p$.

\begin{lemma}\label{ed:atoms}
Suppose $\liminf_{T\to\infty} A_p(J,T)<\infty$ for every
nonnegative integer $p$. Then for each $p$ there is an integrable
random variable $Y_p$ such that almost surely
\begin{equation}\label{ed:borel}
 \sum_x (1+\|x\|_\infty)^p
    |\langle\delta_x,f_x(H)\delta_0\rangle|^2\le Y_p
\end{equation}
simultaneously for all Borel functions $f_x$ of modulus at most
one vanishing off $J$.
\end{lemma}

\begin{proof}
We first recall why the point spectrum is almost surely simple.
Simon~\cite{edSimon} proved cyclicity in the localised regime,
and Jak\v si\'c and Last~\cite{edJL} proved simplicity of the
singular spectrum for Anderson-type Hamiltonians. For eigenvalues
the following argument suffices. Fix a site $y$ and condition on
the values at all other sites. At a multiple eigenvalue some
eigenvector vanishes at $y$, so the eigenvalue persists when we
set the potential at $y$ to zero. This leaves a countable list
of possible energies. At each such energy at most one value of
the potential at $y$ can admit an eigenvector nonzero there.
If two values do, take the inner product of each eigenvalue
equation with the other eigenvector and use self-adjointness.
The difference of the values multiplied by the product of the
two nonzero coordinates, one conjugated, must vanish.
The site law has no atoms. Fubini and the countable union over $y$
prove simplicity. For measurability, one can express the event of
a multiple eigenvalue visible at $y$ as the projection of the Borel
set of fields, real energies and pairs of orthonormal eigenvectors
with the first nonzero at $y$. Such projections are universally
measurable.

Write $P_E=P_{\{E\}}$ and put
\[
 q(x,y)=\sum_{E\in J}|\langle\delta_x,P_E\delta_y\rangle|^2,
 \qquad Q(x)=\E q(x,0).
\]
Only atoms contribute. By Wiener's theorem the time average of
the probability at each site converges to $q(x,0)$ before averaging
over the disorder. This follows directly by dominated convergence
in the spectral double integral, since the time kernel is bounded
by one and tends to the indicator of the diagonal. This also proves
measurability. By
bounded convergence on each finite set and the liminf hypothesis,
\[
 \sum_x(1+\|x\|_\infty)^p Q(x)<\infty
 \quad\text{for every }p .
\]
Along a sequence on which $A_1$ stays bounded, the expected
time-averaged mass outside radius $R$ is $O((1+R)^{-1})$.
Thus $\sum_x Q(x)=N_\lambda(J)$. The expected squared norm of
the continuous component of $P_J\delta_0$ is zero. By stationarity
and countability this proves pure point spectrum on $J$ almost
surely.

Set $C(x)=\sum_{E\in J}|\langle\delta_x,P_E\delta_0\rangle|$.
This is the total variation on $J$ of the corresponding spectral
measure, measurable by countable approximation by interval
partitions. Orthogonality gives $C(x)\le1$. For a rank-one
projection,
\[
 |\langle\delta_x,P_E\delta_0\rangle|=
 \sum_y|\langle\delta_x,P_E\delta_y\rangle|
       |\langle\delta_y,P_E\delta_0\rangle|.
\]
Sum in $E$, apply Cauchy--Schwarz first in $E$ and then in the
disorder, and use stationarity. This gives
\[
 \E C(x)\le\sum_y\sqrt{Q(x-y)}\sqrt{Q(y)} .
\]
Every polynomially weighted sum of $\sqrt Q$ is finite by
Cauchy--Schwarz with a sufficiently high moment of $Q$.
The same is true of its convolution with itself since
$1+\|x\|_\infty\le(1+\|x-y\|_\infty)(1+\|y\|_\infty)$.
Consequently $Y_p=\sum_x(1+\|x\|_\infty)^p C(x)^2$ is integrable.
It bounds the left side of \eqref{ed:borel} for every family as
claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ed:boundary}]
The estimate \eqref{ed:envelope} dominates all polynomial weights,
so $O\subset\mathcal L_\lambda$. The last two parts of
Proposition~\ref{ed:inputs} give $W\subset\mathcal D_\lambda$.
The latter set is closed by definition and lies within the compact
interval $[b_-(\epsilon),b_+(\epsilon)]$. Its extreme points
therefore exist and satisfy \eqref{ed:bracketL}--\eqref{ed:bracketR}.

Let $v_-$ and $v_+$ be the minimum and maximum of the site support.
For $\lambda(v_+-v_-)<4d$ the intervals in \eqref{ed:support}
overlap, so the spectrum is the whole interval between
$\lambda v_--2d$ and $\lambda v_++2d$. The widths beyond the two
outer bounds are
\[
 \lambda(a-v_-)-(\beta+\epsilon)\lambda^2,\qquad
 \lambda(v_+-a)-(\beta+\epsilon)\lambda^2 .
\]
Since $v_-<a<v_+$, both exceed $c_\nu\lambda$ for some
$c_\nu>0$ and all sufficiently small $\lambda$.
The spectral conclusion follows from Proposition~\ref{ed:inputs}.

If \eqref{ed:div} failed for every positive integer $p$, then
the hypotheses of Lemma~\ref{ed:atoms} would hold, since the
zeroth moment is bounded by one. In \eqref{ed:borel} take
$f_x(s)=e^{-\ii ts}\ind_{J'}(s)$ for arbitrary compact intervals
$J'\subset J$. The same random bound works at all times. Thus
every interior point of $J$ would lie in $\mathcal L_\lambda$,
contradicting the choice of $F$.
\end{proof}

\section{Monotone bounds from Dirichlet restrictions}\label{ed:tests}

We retain the density and support assumptions of
Theorem~\ref{ed:boundary}. Write $H_m$ for the Dirichlet restriction
to $\Lambda_m$ and, for $m\ge k$, put
\[
 B_{p,k,t,m}(J)=\E\sum_{x\in\Lambda_k}(1+\|x\|_\infty)^p
 |\langle\delta_x,e^{-\ii tH_m}\ind_J(H_m)\delta_0\rangle|^2 .
\]
A compact interval $J$ passes the test if
\begin{equation}\label{ed:test}
 \forall p\in\mathbb N_0\quad \exists C\in\mathbb N\quad
 \forall k\in\mathbb N_0\quad\forall t\in\mathbb Q\quad
 \exists m_0\quad\forall m\ge m_0\quad B_{p,k,t,m}(J)\le C .
\end{equation}
The size $m_0\ge k$ may depend on $k$ and $t$, whereas $C$ may not.

\begin{proposition}\label{ed:fronttest}
The union of interiors of passing intervals with rational endpoints
is $\mathcal L_\lambda$. Enumerate all such candidate intervals,
and delete from $[\lambda v_--2d,\lambda v_++2d]$ the interiors
of those among the first $n$ which pass. In the regime of
Theorem~\ref{ed:boundary}, the minima of the remaining sets
increase to $E_-$ and the maxima decrease to $E_+$.
\end{proposition}

\begin{proof}
For fixed $J$ its endpoints almost surely carry no spectral mass
by Proposition~\ref{ed:elementary}. Strong resolvent convergence
of Dirichlet restrictions, extended by zero on the exterior, gives
convergence of the spectral projections and their time evolutions
on $\delta_0$. One may use convergence on the finite-support core
and approximate the interval indicator by continuous functions
at the two endpoints. Thus the finite sum defining $B_{p,k,t,m}$
converges by dominated convergence to the corresponding partial
moment on the lattice. If the test holds, this partial moment is
bounded by $C$ first at rational times and then by continuity at
all times. Let $k\to\infty$ to bound $A_p(J,T)$ for every $T$.
Lemma~\ref{ed:atoms} gives localisation on the interior.
Conversely a rational interval contained in a neighbourhood as
in \eqref{ed:loc} passes, by taking $C$ strictly larger than the
expected supremum. Such intervals cover the open localisation set.

The remaining sets are nested compact sets containing
$\mathcal D_\lambda$, and their intersection equals
$\mathcal D_\lambda$. The limits of the minima and maxima belong
to every member of this sequence by closedness. This proves both
claims.
\end{proof}

Even for one interval the test involves countably many conditions.
It gives neither a finite stopping rule nor a rate of convergence.
The exponent $p$ in \eqref{ed:div} may exceed two. Thus the
divergence in that formula leaves open the behaviour of the
second moment for a state projected onto a small interval about
$E_-$ or $E_+$.
\clearpage
\section{Two limits as the disorder vanishes}\label{scale:setup}
We now let the coupling tend to zero. The relevant length
for the position at time $T$ is $\sqrt T/g$, where $g$ is the
coupling for a site law of variance one. For the entropy of
a Fermi gas we shall compare the side of a cube with the
length $g^{-2}$.

In Sections~\ref{scale:setup}--\ref{scale:fixed} we take $d\ge3$
and independent, identically distributed $V_x$ with mean zero
and variance one. We use $H_g=-A+gV$ so that the minimum of the
free dispersion is at the origin in momentum space. Conjugation
by $\delta_x\mapsto(-1)^{\|x\|_1}\delta_x$ changes the sign of
$A$ and preserves the absolute values of the matrix elements of
every bounded function of the Hamiltonian. This unitary commutes
with restriction to a cube, so the spectrum of the restricted
Fermi projection is unchanged as well. Write $\Pp$ for the
joint law and $\nu_g$ for the mean spectral measure of $\delta_0$.
Thus $\nu_g=N_g$ in the notation of Section~\ref{ed:scope}.

For comparison, Erd\H os, Salmhofer and Yau~\cite{ESY} proved
convergence of the mean Wigner distribution for times of order
$g^{-2-\epsilon}$ with $\epsilon>0$ small. Fu and
Wang~\cite[Corollary~1.7]{FuWang} obtained the position law for
Gaussian disorder on the longer time scales discussed in the
introduction. Goel~\cite[Theorem~1.1]{Goel} obtained it without
an upper bound on $T$ for a packet filtered to a fixed interval
near the bottom of the free band for uniform disorder.

Section~\ref{sec:packets} gives a sufficient condition for the
position law to converge to a mixture of Gaussians as $g\downarrow0$
and $g^2T\to\infty$. We adapt Goel's argument for passing from
resolvents to a prescribed time. The condition concerns integrals
over the whole free band and allows us to take the initial state
$\delta_0$ without an energy filter.

Next fill the one-particle states below a given energy and
consider the entanglement entropy of a cube of side $L$. In
the localised regime, Pastur and Slavin~\cite{PS} obtained
bounds of order $L^{d-1}$ for the mean entropy. Elgart, Pastur
and Shcherbina~\cite{EPS} identified the limit of the mean
entropy divided by $L^{d-1}$ under an exponential decay
assumption on the Fermi projection. Potter~\cite{Potter} gave
arguments for the same order of growth in a diffusive metal.
Pouranvari, Zhang and Yang~\cite{PZY} observed it numerically
in the three-dimensional Anderson model for $L$ large compared
with the mean free path. Burmistrov, Tikhonov, Gornyi and
Mirlin~\cite{BTGM}
found that the mean free path cuts off the logarithmic growth
of the entropy and of the particle number variance.

In Section~\ref{sec:entropy} we show that two bounds, one on the
spectral measure and one on the Fermi projection, suffice to give
the factor $\log\min(L,g^{-2})$ for all relative rates of
$L\to\infty$ and $g\downarrow0$. Both joint limits are conditional
on the estimates stated in the respective sections. For fixed
small $g$ the bounds needed for the entropy limit follow in two
energy intervals from Theorem~\ref{main:windows}.
We give the deduction in Section~\ref{scale:fixed}.

\subsection{The diffusion coefficient at a given energy}
Put $e(q)=-2\sum_{j=1}^d\cos q_j$ and $v(q)=\nabla e(q)$ on
$\TT^d$ with normalised Haar measure $\dd q$. The free law is
$\nu_0(\dd E)=\rho(E)\dd E$, the image of $\dd q$ by $e$.
Write $\langle\,\cdot\,\rangle_E$ for conditional expectation given
$e(q)=E$. With the variance of $V_x$ normalised to one, the
Boltzmann diffusion coefficient in one coordinate has the form
(see Fu and Wang~\cite[Eq.~(1.6)]{FuWang})
\[
 b(E)=\pi\rho(E),\qquad
 \kappa(E)=\frac{\langle v_1^2\rangle_E}{2b(E)}.
\]
Only values up to $\nu_0$-null sets matter. The law of
$-2\cos q_1$ has a strictly positive density on $(-2,2)$.
Convolution gives positivity and finiteness almost everywhere
in the interior of the band. Reflections and permutations of
the coordinates make the
conditional covariance of $v$ a scalar matrix. Since $v_1\ne0$
almost everywhere, $\kappa(E)>0$ for $\nu_0$-almost every $E$.
In particular $\int\kappa(E)\rho(E)\dd E<\infty$, since $|v_1|\le2$.
With this convention the heat kernel at energy $E$ and time one
has second moment $2\kappa(E)$ in each unit direction.

\section{From a resolvent test to the position law}\label{sec:packets}
Let $G_g(E+\ii h)=(H_g-E-\ii h)^{-1}$ and $U_t=e^{-\ii tH_g}$.
For a bounded Borel function $f$ of the energy and a bounded
continuous function $\phi$ on $\R^d$ define
\[
 \mathcal P_{g,T}(f,\phi)=\sum_x
    \phi(gx/\sqrt T)\,\big|\langle\delta_x,U_T f(H_g)\delta_0\rangle\big|^2 .
\]
This defines a measure of total mass $\|f(H_g)\delta_0\|^2$.
For $f=1$ it is the position probability measure for the particle
started at the origin.
In the next hypothesis we test the squared moduli of a single
resolvent column. Since the resolvent matrix is symmetric, we can
equally well use the row indexed by the origin.

\begin{hypothesis}[Integrated row estimate]\label{scale:row}
For every $\xi\in\R^d$ and $w\in C_c^\infty((-2d,2d))$,
as $g\downarrow0$ and $h/g^2\to0$ with $h>0$,
\begin{equation}\label{eq:rows}
 \frac h\pi\int_\R w(E)\sum_x e^{\ii g\sqrt h\,\xi\cdot x}
    |G_g(E+\ii h)_{x0}|^2\dd E
 \longrightarrow
 \int_{-2d}^{2d}\frac{w(E)\rho(E)}{1+\kappa(E)|\xi|^2/2}\dd E
 \quad\text{in }L^1(\Pp).
\end{equation}
\end{hypothesis}

\begin{theorem}\label{scale:packet}
Under Hypothesis~\ref{scale:row}, for $f\in C_c^\infty((-2d,2d))$
or $f=1$ and any bounded continuous $\phi$, as $g\downarrow0$ and
$g^2T\to\infty$,
\begin{equation}\label{eq:packet}
 \mathcal P_{g,T}(f,\phi)\longrightarrow
 \int_{-2d}^{2d}|f(E)|^2\rho(E)\int_{\R^d}
 \phi(y)\frac{e^{-|y|^2/(4\kappa(E))}}{(4\pi\kappa(E))^{d/2}}\dd y\,\dd E
 \quad\text{in }L^1(\Pp).
\end{equation}
No upper bound on $T$ is used in this implication. For every unit
direction $u$, writing $X_u\delta_x=(u\cdot x)\delta_x$, one also has
\begin{equation}\label{eq:mlower}
 \E\left[\left(\frac1\pi\int_{-2d}^{2d}|f(E)|^2\langle v_1^2\rangle_E\dd E
       -\frac{g^2}T\|X_uU_T f(H_g)\delta_0\|^2\right)_+\right]\to0 .
\end{equation}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{scale:packet}]
Following Goel~\cite[Lemma~4.2]{Goel}, we first use Plancherel's
theorem to obtain convergence of the Laplace transforms. For this
we extend \eqref{eq:rows} to $w=1$.
For $\xi=0$ the left side with $w=1$ equals one by spectral
integration. The measure in $E$ at $\xi=0$ therefore has mass one and
dominates the total variation of the measure for any $\xi$.
Choose smooth cutoffs $0\le w\le1$ supported in the open band with
$\int w\,\dd\nu_0$ tending to one. By \eqref{eq:rows} at $\xi=0$,
the expected mass omitted by each cutoff tends to
$1-\int w\,\dd\nu_0$. This also bounds the limiting error at any
$\xi$, which proves the extension.

For smooth $f$ we next move the spectral weight from the
integrand to the initial state. If $\mu$ is the spectral
measure of $\delta_0$, the spectral theorem gives
\begin{align*}
 &\frac h\pi\int\|(f(H_g)-f(E))G_g(E+\ii h)\delta_0\|^2\dd E\\
 &\hspace{12mm}\le \frac h\pi\iint
   \frac{\min(\|f'\|_\infty^2|s-E|^2,4\|f\|_\infty^2)}
        {|s-E|^2+h^2}\dd\mu(s)\dd E=O_f(h).
\end{align*}
By Cauchy--Schwarz, replacing $f(E)G_g(E+\ii h)\delta_0$ by
$G_g(E+\ii h)f(H_g)\delta_0$ in the quadratic integral changes
its value by at most $O_f(\sqrt h)$, uniformly in the phase.
For $f=1$ there is no error.

Fix $\xi$, put $k=g\xi/\sqrt T$ and let $Z_k\delta_x=e^{\ii k\cdot x}\delta_x$.
Set $B= f(H_g)$ and
\[
 X_T(s)=\langle U_{Ts} B\delta_0,Z_k U_{Ts} B\delta_0\rangle,
 \qquad
 X(s)=\int |f(E)|^2 e^{-s\kappa(E)|\xi|^2}\dd\nu_0(E).
\]
Here and below $g$ varies with $T$ along any sequence in the theorem.
Choose $h=a/(2T)$ and use $\sqrt{2/a}\,\xi$ in \eqref{eq:rows}.
Plancherel, with the factor $h/\pi$, gives
\[
 a\int_0^\infty e^{-as}X_T(s)\dd s
 \longrightarrow a\int_0^\infty e^{-as}X(s)\dd s
 \quad\text{in }L^1(\Pp),\qquad a>0.
\]
The span of the functions $e^{-ns}$ for integers $n\ge1$ is dense
in $L^1(0,\infty)$. For a continuous compactly supported test,
substitute $y=e^{-s}$ and approximate the test divided by $y$
uniformly by polynomials on $[0,1]$. Since $X_T,X$ are uniformly
bounded, the convergence holds against every integrable test.

\medskip\noindent\emph{Convergence at a prescribed time.}\enspace
We now pass from averages in $s$ to the value at $s=1$.
We use the trace per site as in Goel~\cite[Lemma~4.4]{Goel}.
Here we can control the error for every $f$ by the same estimate
for $f=1$. Define
\[
 c_T(r)^2=\E\|[Z_k,U_{Tr}]\delta_0\|^2
       =2\big(1-\re\E X_T^{(1)}(r)\big),
\]
where the superscript indicates $f=1$. Set $C=[Z_k,U_{Tr}]$.
Under translation of the lattice and the potential by the same
vector, $Z_k$ acquires only a scalar phase. This phase cancels in
$C^*C$, so $C^*C$ is covariant. Cyclicity of the trace per site
$\tau(Y)=\E\langle\delta_0,Y\delta_0\rangle$ gives
\[
 \E|X_T(s+r)-X_T(s)|\le \|f\|_\infty^2 c_T(r).
\]
In the difference of the two scalar products, the operator
between the vectors $U_{Ts}B\delta_0$ is $U_{Tr}^* C$.
The vector has norm at most $\|f\|_\infty$, while
$\E\|CU_{Ts}B\delta_0\|^2=\tau(C^*C BB^*)\le
\|f\|_\infty^2c_T(r)^2$. The trace property used here was proved in
Section~\ref{sec:current}.

For fixed $\delta>0$ the average of $X_T$ on $[1,1+\delta]$
converges in $L^1$ to the average of $X$ there. Its distance from
$X_T(1)$ in $L^1$ is bounded by
\[
 \|f\|_\infty^2
 \left(\frac{2}{\delta}\int_0^\delta
       (1-\re\E X_T^{(1)}(r))\dd r\right)^{1/2}.
\]
The limiting bound tends to zero as $\delta\downarrow0$ by continuity
of $X^{(1)}$ at zero. This proves convergence of each characteristic
function in $L^1$ at time one.

L\'evy's continuity theorem now gives weak convergence of the
mean position measures, since their masses converge by the case
$\xi=0$. In particular these measures are tight. On a large cube,
extend a continuous test to a periodic continuous function on a
larger cube without
increasing its supremum norm, and approximate it uniformly by
trigonometric polynomials. The tail error in $L^1$ is bounded by
a constant times the mean mass outside the first cube.
This proves \eqref{eq:packet}. Finally apply it to
$\min(R,|u\cdot y|^2)$ and let $R\to\infty$. The limiting Gaussian
second moment gives \eqref{eq:mlower} by monotone convergence.
\end{proof}
\clearpage
\section{The entanglement entropy of a cube}\label{sec:entropy}

We measure a cube by its side length $L$ in the entropy calculation.
Fix $F\in(-2d,2d)$, $d\ge3$, and set
\[
 P_g=\ind_{(-\infty,F)}(H_g),\qquad \Box_L=\{1,\ldots,L\}^d,
 \qquad A_L=L^{d-1},\qquad C_{g,L}=\chi_{\Box_L}P_g\chi_{\Box_L}.
\]
Here $\chi_B$ is the orthogonal projection onto $\ell^2(B)$,
so $C_{g,L}$ is the restriction of the correlation matrix to the
cube. We use $A_L$ for the area of one face. For spinless free
fermions in the ground state, the correlation matrix determines
the reduced state~\cite{Peschel}. Its von Neumann entropy is
\[
 S_{g,L}=\operatorname{Tr}h(C_{g,L}),\qquad
 h(t)=-t\log t-(1-t)\log(1-t),\quad h(0)=h(1)=0 .
\]
We use natural logarithms. For fixed $q_2,\ldots,q_d$, the equation
$e(q)=F$ has two distinct solutions in $q_1$ precisely when
$|F+2\sum_{j=2}^d\cos q_j|<2$. The fraction of transverse
momenta for which this holds is
\[
 \Phi(F)=\int_{\TT^{d-1}}
 \ind_{\{|F+2\sum_{j=2}^d\cos q_j|<2\}}\dd q_2\cdots\dd q_d ,
\]
with normalised Haar measure. We will see that only these momenta
contribute to the logarithmic term for the two faces perpendicular
to the first coordinate axis.

\begin{hypothesis}[Local spectral mass and projection tail]\label{ent:input}
For the fixed level $F$, suppose that there exist
$C,r_0,g_0>0$, with $g_0<1$, such that the following two bounds
hold for every $0<g<g_0$.
\begin{align}
 \nu_g([F-r,F+r])&\le Cr\qquad(0<r\le r_0),\label{ent:mass}\\
 \sum_{|x|_\infty\ge R}\E |(P_g)_{x0}|^2
   &\le C R^{-1} b_g(R) \qquad(R\ge1),\label{ent:tail}\\
 b_g(R)&=
 \begin{cases}
 1,&R\le g^{-2},\\
 (1+\log(Rg^2))/(Rg^2),&R>g^{-2}.
 \end{cases}\notag
\end{align}
Here $\nu_g$ is the expected spectral measure at the origin.
\end{hypothesis}

The first bound is local in energy. The second concerns the
part of a column of $P_g$ at distance at least $R$ from the
origin. For $R>g^{-2}$ it requires faster decay than the
$C/R$ bound for the free projection. We derive it from a resolvent
estimate at $F$ in Proposition~\ref{ent:height}.

\begin{theorem}\label{scale:entropy}
Assume Hypothesis~\ref{ent:input} for $H_g=-A+gV$ with independent,
identically distributed real $V_x$ of mean zero and variance one.
As $L\to\infty$ and $g\downarrow0$, with no restriction on the
relative rates,
\begin{equation}\label{ent:joint}
 \frac{S_{g,L}}{A_L\log\min(L,g^{-2})}
       \longrightarrow \frac d3\Phi(F)
       \quad\text{in }L^1(\Pp).
\end{equation}
The deterministic area coefficients $a_g(F)$ at fixed $g$ in
Corollary~\ref{ent:area} satisfy
$a_g(F)/\log(g^{-2})\to d\Phi(F)/3$.
\end{theorem}

\begin{corollary}[Fixed coupling]\label{ent:area}
For a single $0<g<1$, suppose \eqref{ent:mass} and \eqref{ent:tail}
hold with constants allowed to depend on $g$. Then there is a
finite deterministic number $a_g(F)$ such that
\[
        S_{g,L}/A_L\longrightarrow a_g(F)
        \quad\text{in }L^1(\Pp)\quad(L\to\infty).
\]
Under these two bounds the fixed-coupling argument requires no
moment condition on the iid site law.
\end{corollary}

\begin{corollary}[R\'enyi entropy and number variance]\label{ent:renyi}
The same conclusions hold for the R\'enyi entropies
$\operatorname{Tr}h_\alpha(C_{g,L})$, where
\[
 h_\alpha(t)=\frac{\log(t^\alpha+(1-t)^\alpha)}{1-\alpha},
 \qquad 0<\alpha\ne1,
\]
and for the particle number variance
$\operatorname{Tr}(C_{g,L}-C_{g,L}^2)$.
The coefficients replacing $d\Phi(F)/3$ are
$d(1+\alpha^{-1})\Phi(F)/6$ and $d\Phi(F)/\pi^2$, respectively.
\end{corollary}

For the free gas in the continuum, Gioev and Klich~\cite{GK}
conjectured the leading term of the entropy. Leschke, Sobolev and
Spitzer~\cite{LSS} proved the formula and its extension to
R\'enyi entropies. We compute the coefficient for the lattice
directly.

We prove the three statements together. The main step is to
replace $P_g$ by $P_0$ in a slab along each face. By choosing the
depth $r$ of the slab so that $\log r\sim\log\min(L,g^{-2})$, we
retain the entire leading term. A Fourier transform parallel to
the face then reduces the calculation to a finite Hankel matrix.

\subsection{A sufficient resolvent bound}

\begin{proposition}\label{ent:height}
Assume \eqref{ent:mass} and suppose that for each coordinate $j$
\begin{equation}\label{ent:K}
 K_{r,j}(F)=r^2\E\sum_x x_j^2
      |(H_g-F-\ii r)^{-1}_{x0}|^2\le Cg^{-2}
       \qquad(0<r\le g^2).
\end{equation}
Then \eqref{ent:tail} holds. This implication also holds with all
constants depending on a fixed $0<g<1$.
\end{proposition}
\begin{proof}
Let $X_j\delta_x=x_j\delta_x$ and put
$\gamma_k B=e^{\ii k X_j}B e^{-\ii k X_j}$. Complete the bounded
covariant operators in the norm defined by
$\|B\|_{\tau,2}^2=\E\|B\delta_0\|^2$.
On this Hilbert space the spectral projections of $H_g$ acting
on the left commute with those of $\gamma_k H_g$ acting on the
right. Denote their joint spectral measure at the identity
operator by $N_k$. On rectangles it is given by
\[
 N_k(D\times D')=
 \tau\big(\ind_D(H_g)\gamma_k(\ind_{D'}(H_g))\big),\qquad
 \tau(B)=\E\langle\delta_0,B\delta_0\rangle .
\]
Both marginals are $\nu_g$, so neither charges $F$ by
\eqref{ent:mass}. The two spectral indicators differ precisely
when the energies lie on opposite sides of $F$, up to this null
set. Hence, writing $w_g(x)=\E|(P_g)_{x0}|^2$,
\begin{align*}
 D_g(k)&=\|\gamma_k P_g-P_g\|_{\tau,2}^2
 =2\sum_x(1-\cos(kx_j))w_g(x)\\
 &=N_k\{(x,y):(x-F)(y-F)<0\}.
\end{align*}
On the part $S_r$ of this crossing set with $r\le|x-y|<2r$,
\[
 N_k(S_r)\le C\min\{r,k^2/r,k^2/g^2\}.
\]
For the first bound use $|x-F|\le2r$ and the marginal, increasing
$C$ for $r>r_0/2$. For the second, the integral of $(x-y)^2$
over $|x-F|\le2r$ equals
$\|\ind_{[F-2r,F+2r]}(H_g)(H_g-\gamma_k H_g)\|_{\tau,2}^2$.
Only the two hopping terms in direction $j$ remain in
$H_g-\gamma_k H_g$, giving the operator norm bound $2|k|$.
For unbounded site energies the identity still holds. On the common
domain the product with $\gamma_k H_g$ is the sum of the product
with $H_g$, bounded by spectral restriction, and a bounded
correction. Thus the product extends to a bounded operator.
Combining the norm bound with the marginal estimate gives
$N_k(S_r)\le Ck^2/r$.
For $r\le g^2$ put $p_r(x)=r/(x-F-\ii r)$.
On $S_r$ one has $|p_r(x)-p_r(y)|\ge1/5$, whence
\[
 N_k(S_r)\le25\|\gamma_k p_r(H_g)-p_r(H_g)\|_{\tau,2}^2
       \le25k^2 K_{r,j}(F).
\]
For $r>g^2$ we already have $k^2/r\le k^2/g^2$.

Sum on dyadic shells, splitting at $|k|$ when $|k|\ge g^2$,
and at $k^2/g^2$ and $g^2$ otherwise. This gives
\[
 D_g(k)\le C
 \begin{cases}
 |k|,& |k|\ge g^2,\\
 (k^2/g^2)(1+\log(g^2/|k|)),&0<|k|<g^2 .
 \end{cases}
\]
Average on $0<k<1/R$. The factor
$1-\sin(x_j/R)/(x_j/R)$ is bounded below by a positive constant
for $|x_j|\ge R$. Summing the resulting bounds over $j$ proves
\eqref{ent:tail}.
\end{proof}

\subsection{Comparison with the free Fermi projection}

\begin{lemma}\label{ent:free}
Under \eqref{ent:mass} and the stated mean and variance assumptions,
\begin{align}
 \|P_g-P_0\|_{\tau,2}^2&\le Cg^2(1+|\log g|)^4=:\Delta_g,
                                                   \label{ent:delta}\\
 \sum_{|x|_\infty\ge R}|(P_0)_{x0}|^2&\le C/R .   \label{ent:freetail}
\end{align}
\end{lemma}
\begin{proof}
The free density of states is bounded for $d\ge3$.
By stationary phase at $0,\pi$ the one-dimensional integral
$\int_\TT e^{2\ii t\cos q}\dd q$ is $O((1+|t|)^{-1/2})$.
Its $d$th power, the Fourier transform of $\nu_0$, is therefore
integrable, and Fourier inversion gives the bound.
The free Fermi indicator and its translate by $k$ in one coordinate
can differ only where $|e(q)-F|\le2|k|$. Parseval and the averaging
argument above give \eqref{ent:freetail}.

For $r>0$ work first on a finite periodic cube of $N$ sites.
Write
\[
 R_0=|H_0-F-\ii r|^{-1/2},\qquad
 U=R_0(H_0-F-\ii r)R_0,\qquad T=gR_0 V R_0 .
\]
The matrix $U$ is unitary and $T$ is self-adjoint. Independence,
centring and unit variance give
\begin{align*}
 \E N^{-1}\operatorname{Tr}T^2
 &=g^2(N^{-1}\operatorname{Tr}R_0^2)^2\\
 &\longrightarrow
 g^2\left(\int_{\TT^d}
       \frac{\dd q}{\sqrt{(e(q)-F)^2+r^2}}\right)^2 .
\end{align*}
This is $O(g^2(1+|\log r|)^2)$ for $r\le1$ and $O(g^2/r^2)$
for $r\ge1$. In $rR_0(U+T)^{-1}R_0$ replace $T$ by
$T_1=T\ind_{\{|T|\le1/2\}}$. Before the replacement we have
$r(H_g-F-\ii r)^{-1}$, of norm at most one. After the replacement
the norm is at most two, since $\|T_1\|\le1/2$ and $r\|R_0\|^2\le1$.
By the resolvent identity the difference has rank at most
$\operatorname{rank}(T-T_1)\le4\operatorname{Tr}T^2$. Thus its
squared Hilbert--Schmidt norm is at most $36\operatorname{Tr}T^2$.
A second application of the identity bounds the Hilbert--Schmidt
distance from the truncated operator to the free one by
$2\|T\|_{\HS}$.
In the next display only, write $G_g(r)$ for $G_g(F+\ii r)$
and $G_0(r)$ for $G_0(F+\ii r)$. Passing to the limit as the
side length of the torus tends to infinity gives
\[
 \|r(G_g(r)-G_0(r))\|_{\tau,2}\le Cg
 \begin{cases}
 1+|\log r|,&0<r\le1,\\
 1/r,&r\ge1 .
 \end{cases}
\]
To justify the limit, use translation invariance to write the
expected squared Hilbert--Schmidt norm divided by $N$ as the
expected squared norm of the column at the origin. Centre each
cube at the origin, use the same site variables and decouple the
exterior. On every finitely supported vector these operators agree
with the infinite-volume operator for all sufficiently large cubes.
Such vectors form a core, so we have strong resolvent convergence.
The norm bound $1/r$ allows us to take expectations.

Smooth the step at $F$ by
\[
 b_\epsilon(x)=\frac12-\frac1\pi
       \int_\epsilon^\infty \re(x-F-\ii r)^{-1}\dd r .
\]
For $x\ne F$ the error is at most $C\min(1,\epsilon/|x-F|)$.
Summing the squared error over dyadic shells about $F$ and
using \eqref{ent:mass} and its free analogue gives an error of
$O(\sqrt\epsilon)$ in $\|\cdot\|_{\tau,2}$ for each projection.
One may first truncate the integral at a finite upper limit and
then use bounded convergence in the spectral calculus. Integrating the resolvent bound with $\dd r/r$
and taking $\epsilon=g^2$ proves \eqref{ent:delta}.
\end{proof}

\subsection{Small singular values in separated blocks}

For the rest of the proof let $h_*$ stand for $h$, $h_\alpha$
or $t\mapsto t(1-t)$ and set
\[
 f(s)=h_*\left(\frac{1+\sqrt{1-4s^2}}2\right),
 \quad 0\le s\le\tfrac12,\qquad
 Q=\chi_{\Box_L} P_g\chi_{\Box_L^c}.
\]
The projection identity $QQ^*=C_{g,L}-C_{g,L}^2$ and symmetry of
$h_*$ give
\begin{equation}\label{ent:block}
 \operatorname{Tr}h_*(C_{g,L})=\operatorname{Tr}f(|Q|),
 \qquad \|Q\|\le\tfrac12 .
\end{equation}
All norms without subscripts are operator norms. For $p>0$ put
$[B]_p=\sum_j s_j(B)^p$ in terms of singular values. Thus
$[B]_2=\|B\|_{\HS}^2$.

Choose $0<p_0<p<1$ and, for $h_\alpha$, also require $p<2\alpha$.
Extend $f$ constantly above $1/2$. Then $f(s)=o(s^p)$ at zero and
$|f'(s)|\le C_ps^{p-1}$ almost everywhere. In fact the smaller
root of $t(1-t)=s^2$ is asymptotic to $s^2$ at zero, and near
$s=1/2$ symmetry makes $h_*'(t)=O(|t-1/2|)$.
For finite-rank operators we have
\begin{equation}\label{ent:increments}
 [B+D]_p\le[B]_p+[D]_p,\qquad
 |\operatorname{Tr} f(|B+D|)-\operatorname{Tr} f(|B|)|
       \le C_p[D]_p .
\end{equation}
For a rank-one increment the absolute difference $m(t)$ of the
counts of singular values above $t$ is at most one by the
min--max principle. Also $\int_0^\infty m(t)\dd t\le[D]_1$.
To see this, integrate the signed count difference against a
continuous approximation to its sign, bounded by one and vanishing
at zero. Its primitive vanishing at zero defines, by even extension,
a $C^1$ function $\varphi$ with $|\varphi'|\le1$. Apply
$\varphi$ to the self-adjoint dilation
$\left(\begin{smallmatrix}0&B\\B^*&0\end{smallmatrix}\right)$
and to that of $B+D$. The change of trace is at most $2[D]_1$
by differentiation on the segment and the trace norm inequality.
The derivative formula follows by approximating $\varphi'$
uniformly by polynomials on an interval containing the spectra
along the segment. Dividing by two and
passing to the limit gives the claim. Since $t^{p-1}$ decreases,
\[
 \int_0^\infty p t^{p-1}m(t)\dd t
       \le\int_0^{[D]_1}p t^{p-1}\dd t=[D]_p .
\]
Integrating the derivatives of $t^p$ and $f$ against the signed
difference gives \eqref{ent:increments} for rank one. Telescope
over a singular-value decomposition of $D$. The first inequality
holds for every exponent in $(0,1)$.

\begin{lemma}\label{ent:local}
Suppose \eqref{ent:mass} holds. If $X$ is contained in a lattice
cube of side $R\ge1$ and $Y$ has distance at least $R$ from $X$
in the maximum norm, then for every $0<p_0<1$,
\begin{equation}\label{ent:localblock}
 \E[\chi_X P_g\chi_Y]_{p_0}\le C_{p_0}R^{d-1}.
\end{equation}
This holds also for $P_0$.
\end{lemma}
\begin{proof}
Use a smooth step equal to one on $(-\infty,-1]$ and zero on
$[1,\infty)$. Translate the step to $F$ and rescale it by the
dyadic widths $\delta=2^j/R$ up to a fixed small width inside the
neighbourhood in \eqref{ent:mass}. Decompose the sharp step into
its difference from the narrowest step, successive differences
of the smooth steps, and the widest smooth step. Bounded $R$
can be treated by rank. Each difference $\varphi_\delta$ has
support in $|x-F|\le2\delta$. All but the innermost have smooth
rescaled profiles. For such smooth profiles the block from $Y$
to $X$ has norm at most $C_N(1+R\delta)^{-N}$ for every $N$.

For this norm estimate expand the evolution about the diagonal.
If the sets have distance at least $D\ge1$, at least $D$ hopping
factors are necessary and the diagonal factors are unitary.
Consequently the block norm is bounded by
\[
 \sum_{j\ge D}(2d|t|)^j/j!\le C_d |t|e^{-D+C_d|t|}.
\]
For $|t|\le c_d D$ use this in Fourier inversion, and for larger
times use unitarity and the rapid decay of the Fourier transform
of the rescaled profile. The widest step has a smooth derivative
of compact support and its width stays bounded above and away
from zero. Apply Fourier inversion to the
derivative with $(e^{\ii tH_g}-1)/(\ii t)$, first on vectors in
the domain. The identity has zero block and the factor $|t|$
above controls the integrand at zero. This gives rapid decay
in $R$ for the widest step.

For any of the differences $\varphi_\delta$ take a smooth cutoff
$\Psi=\psi((H_g-F)/\delta)$ with $0\le\psi\le1$,
$\psi=1$ on $[-2,2]$ and support in $[-3,3]$. Take the largest
width sufficiently small for this enlargement. Tile the lattice
by cubes $B_i$ of side $R$, with $X\subset B_0$. Positivity and
factorisation through $\Psi^{1/2}$ give
\[
 \E[\chi_{B_i}\Psi\chi_{B_j}]_1
 \le\big(\E\operatorname{Tr}\chi_{B_i}\Psi\chi_{B_i}\big)^{1/2}
    \big(\E\operatorname{Tr}\chi_{B_j}\Psi\chi_{B_j}\big)^{1/2}
 \le C R^d\delta .
\]
Multiplying by the off-diagonal operator norm bound and using
$R\delta\ge1$ gives, for every $N$,
\[
 \E[\chi_{B_i}\Psi\chi_{B_j}]_2
    \le C_N R^d\delta(1+|i-j|_\infty)^{-N}.
\]
For neighbouring boxes use $\|\Psi\|\le1$.

Choose an integer $k$ so large that $q=2/k<p_0$. In
$\chi_{B_0}\Psi^k$ insert the box decomposition after every
factor, including the last. For a sequence $i_0=0,i_1,\ldots,i_k$
the expected $q$th singular-value sum of the product is at most
\[
 C_N R^d\delta
   \prod_{\ell=1}^k(1+|i_\ell-i_{\ell-1}|_\infty)^{-N/k}.
\]
In fact $[T_1\cdots T_k]_q\le\prod_\ell [T_\ell]_2^{1/k}$.
The product of the first $m$ singular values of a product is
bounded by the product of those of the factors, by taking exterior
powers. Taking logarithms and maximising over $m$ after subtracting
$mt$ bounds the sum of $(\log s_j-t)_+$ by the same sum for
termwise products of the singular values. Integration against
$q^2e^{qt}\dd t$ and scalar H\"older give the claimed product
inequality, with zero singular values omitted. Apply H\"older
again in probability. With $N>kd$, summing the displayed bound
by \eqref{ent:increments} gives
$\E[\chi_X\Psi^k]_q\le C R^d\delta$. One may first insert finitely
many boxes and pass to the limit by strong convergence of their
projections and finite row rank.

Now $\varphi_\delta(H_g)=\Psi^k\varphi_\delta(H_g)$. Since
$\varphi_\delta$ is uniformly bounded, the same estimate
holds for the expected sum of the $q$th powers of the singular
values of $\chi_X\varphi_\delta(H_g)\chi_Y$. Multiplying by the
$(p_0-q)$th power of the operator norm bound gives
$C_N R^d\delta(1+R\delta)^{-N(p_0-q)}$ for the $p_0$th powers.
This bound includes the innermost piece since $R\delta=1$
there and the piece has bounded norm. Sum the geometric scales
using $N(p_0-q)>1$ and \eqref{ent:increments}. The widest step
is controlled by rank $R^d$ and rapid decay of its block norm.
This proves \eqref{ent:localblock}.
\end{proof}

\subsection{Reduction to flat faces}

Partition the lattice into aligned dyadic boxes of side $R=2^j$,
$j\ge0$. At each scale call two boxes neighbours if their indices
differ by at most one in each coordinate. In particular a box is a
neighbour of itself. For two distinct sites take the largest scale
$R$ at which their boxes are not neighbours. Such a scale exists
unless the sites are already neighbours at side one, in which
case we put $R=1$. The parent boxes at side $2R$ are neighbours,
so each box has only a bounded number of partners at its scale.
The distance between the sites lies between $R$ and $C_dR$.

Restrict row boxes to the cube and column boxes to its complement.
Let $Q_R$ be the sum of the corresponding blocks of $Q$. For
$R\le L$ there are $O(A_L/R^{d-1})$ pairs by counting the boxes
within $C_dR$ of a face. For $R>L$ there are $O(1)$ pairs and
the set of row indices
fits inside a cube of side $L$. Lemma~\ref{ent:local} and
\eqref{ent:increments} give the first estimate below. The second
follows by counting the at most $C A_L\min(R,L)$ possible rows and
using stationarity and \eqref{ent:tail} on each one.
\begin{equation}\label{ent:pair}
 \E[Q_R]_{p_0}\le C A_L,\qquad
 \E[Q_R]_2\le C A_L\min(1,L/R)b_g(R).
\end{equation}
For $P_0$ the same bounds hold with $b_g=1$. Subrectangles
of the pairs satisfy the corresponding estimates, allowing
a bounded number of disjoint pieces per pair. Put
$\theta=(2-p)/(2-p_0)\in(0,1)$. By H\"older on the singular
values and the probability space,
\begin{equation}\label{ent:interp}
 \E[B]_p\le(\E[B]_{p_0})^\theta(\E[B]_2)^{1-\theta}.
\end{equation}
We can sum these $p$th powers over scales by
\eqref{ent:increments}. For an infinite sum one can truncate
the column set and use convergence in each of the finitely many
rows, followed by Fatou's lemma.

Put
\[
 M=\min(L,g^{-2}),\qquad
 r=\left\lfloor M/(\log M)^{10}\right\rfloor,\qquad
 I=\{r+1,\ldots,L-r\}^{d-1}
\]
for $M$ large. At each of the $2d$ faces take a slab of depth $r$ on either
side, with transverse coordinates in $I$. For example, at the
lower face perpendicular to the first axis the two slabs are
$\{1,\ldots,r\}\times I$ and $\{1-r,\ldots,0\}\times I$.
Let $B$ be the direct sum of the blocks of $P_0$ joining each
outer slab to the corresponding inner slab. The row sets are
disjoint and so are the column sets. We claim
\begin{equation}\label{ent:face}
                       \E[Q-B]_p=o(A_L\log M).
\end{equation}
For $R\le c_d r$ with $c_d$ sufficiently small, a crossing pair
belongs to the retained slabs unless it lies within distance
$O(r)$ of a second face. Split boxes at slab boundaries, using
a bounded number of subrectangles per pair. The exceptional
boxes meet a strip of width $O(r)$ along
the edge of a face. There are at most $C(r/L) A_L/R^{d-1}$
exceptional pairs at scale $R$. By \eqref{ent:localblock} at
exponent $p$, their total contribution to $\E[Q-B]_p$ over these
scales is at most $C A_L(r/L)(1+\log r)$. On the retained
pieces apply \eqref{ent:pair} at $p_0$ to both projections. For
their difference use the second-moment bound $C A_L R\Delta_g$
from \eqref{ent:delta} and the count of rows. Interpolating by
\eqref{ent:interp} and summing the geometric
series gives a bound of $C A_L(r\Delta_g)^{1-\theta}$.
Both bounds are $o(A_L\log M)$. In fact $r/L\le(\log M)^{-10}$
and $M\Delta_g\le C(1+\log M)^4$, since
$M\le g^{-2}$ and $(1+\log x)^4/x$ decreases for large $x$.

For $c_d r<R\le M$ use \eqref{ent:pair} on both terms. There
are $O(1+\log\log M)$ scales. If $M<L$, the remaining dyadic
scales $M<R\le L$ for $Q$ have a summable factor $b_g(R)^{1-\theta}$
by \eqref{ent:interp}. For $B$ use the row count $C A_L r$ in
the second bound of \eqref{ent:pair}, giving the summable factor
$(r/R)^{1-\theta}$ instead. For $R>L$ both estimates gain
$(L/R)^{1-\theta}$. This proves \eqref{ent:face}.
By \eqref{ent:increments}, replacement of $Q$ by $B$ changes
the trace in \eqref{ent:block} by $o(A_L\log M)$ in $L^1$.
The same scale bounds for $B$, splitting at $r$, give
$[B]_p\le C A_L(1+\log r)$.

\subsection{The coefficient of one face}

Reflect the outer slab across its boundary plane to identify it
with the inner one. Before transverse restriction, the free block
is a self-adjoint operator $C_r$ on $\ell^2(\Z^{d-1};\C^r)$.
Its transverse Fourier symbol vanishes unless
$|F+2\sum_{j=2}^d\cos q_j|<2$, since a full or empty section
has no nonzero normal Fourier coefficients. In the active
section the occupied normal momenta are $[-\vartheta,\vartheta]$
up to endpoints for $0<\vartheta<\pi$. The symbol is
\[
 H_r(\vartheta)_{ij}=\frac{\sin((i+j-1)\vartheta)}{\pi(i+j-1)},
                         \qquad 1\le i,j\le r .
\]
It is the compression of the block of a one-dimensional Fermi
projection joining two half-lines, so its norm is at most $1/2$
by the same projection identity as in \eqref{ent:block}. For
the eigenvalue asymptotics of Hankel matrices with piecewise
continuous symbols see Fedele~\cite{Fedele}. Here we need estimates
also for the small singular values. With
$H_{ij}=1/(i+j-1)$ and $D_{jj}=e^{\ii(j-1/2)\vartheta}$,
\[
                 H_r(\vartheta)=\frac{DHD-D^*HD^*}{2\pi\ii}.
\]
Uniformly in $\vartheta$,
\begin{equation}\label{ent:fibrep}
                [H_r(\vartheta)]_p\le C_p(1+\log r).
\end{equation}
To prove this, partition $H$ into rectangles according to the
dyadic size $R$ of $\max(i,j)$. On $R\le i<2R$, $1\le j<2R$, use
\[
 \frac1{i+j-1}=\sum_{n\ge0}\frac{(R-j)^n}{(i+R-1)^{n+1}}.
\]
Each rank-one term has norm at most $C 2^{-n}$ by
$(R-1)/(2R-1)<1/2$ and the sizes of the two index sets.
The other rectangle with $i<R$ follows by transposition.
Intersecting with the finite index range only decreases the norms.
Apply \eqref{ent:increments} to the terms, rectangles and two
unitary products.

Let $\Pi$ project onto the transverse indices in $I$. We have
\begin{equation}\label{ent:leak}
 [\Pi C_r(1-\Pi)]_2
 \le C A_L\sum_z\min(1,|z|_\infty/L)
              \min(r,|z|_\infty)|(P_0)_{z0}|^2
 \le C A_L(r/L)(1+\log(L/r)).
\end{equation}
For a displacement $z$ there are at most $\min(r,|z|_\infty)$
normal starting positions and at most
$C A_L\min(1,|z|_\infty/L)$ transverse ones crossing the boundary
of $I$. Sum over dyadic shells by \eqref{ent:freetail}, splitting
at $r$ and $L$. For any polynomial $T$ vanishing at zero,
\[
 \big|\operatorname{Tr}T(\Pi C_r\Pi)
       -\operatorname{Tr}\Pi T(C_r)\Pi\big|
       \le C_T[\Pi C_r(1-\Pi)]_2 .
\]
Expand powers inserting $\Pi+(1-\Pi)$ between factors. Every
extra term crosses the transverse boundary in both directions
and contains two Hilbert--Schmidt factors.

For any $\epsilon>0$ the even function $f(|s|)$ on
$[-1/2,1/2]$ admits an even polynomial approximation $T$ with
$|f(|s|)-T(s)|\le\epsilon|s|^p$. Cut off near zero using
$f(|s|)=o(|s|^p)$, divide by $s^2$, approximate the resulting
continuous even function uniformly and multiply back by $s^2$.
The bound for $[B]_p$ and \eqref{ent:fibrep} control the two
trace errors by $C\epsilon A_L(1+\log r)$. Using \eqref{ent:leak}
and then sending $\epsilon$ to zero yields for one face
\begin{equation}\label{ent:traceface}
 \operatorname{Tr}f(|\Pi C_r\Pi|)
   =|I|\int_{\TT^{d-1}}\operatorname{Tr} f(|C_r(q)|)\dd q
       +o(A_L\log M).
\end{equation}

For fixed $0<\vartheta<\pi$ and fixed integer $n\ge1$ we next show
\begin{equation}\label{ent:words}
 \operatorname{Tr} H_r(\vartheta)^{2n}
       =\frac{2}{(2\pi)^{2n}}\operatorname{Tr}H^{2n}
           +O_{n,\vartheta}(1).
\end{equation}
Expand the power under the trace. In the two alternating
products the diagonal factors cancel by cyclicity, giving the
first term on the right. Every other product contains, after a
cyclic permutation, a factor $HD^{\pm2}H$. This factor has
bounded trace norm for fixed $\vartheta$.
To see this, note that the columns $h_j$ of $H$ satisfy
$\|h_j\|_2\le Cj^{-1/2}$ and
$\|h_{j+1}-h_j\|_2\le Cj^{-3/2}$ by summing their squared
entries. The successive differences of $h_jh_j^{\mathsf T}$ have
trace norm $O(j^{-2})$. Summation by parts against
$e^{\pm2\ii(j-1/2)\vartheta}$ gives the bound because the partial
sums are bounded at this fixed $\vartheta$. All remaining factors
are bounded in operator norm by the Schur test on $H$ with
weights $j^{-1/2}$, splitting the sum at $j=i$.

For completeness we derive the moment asymptotic for the
truncated Hilbert matrix $H$ (see Widom~\cite{Widom}).
Regard $H$ as the operator with constant kernel $1/(i+j-1)$
on $[i,i+1)\times[j,j+1)$ in $[1,r+1)^2$. Replacing this by
$(x+y)^{-1}$ gives an error of $O(1)$ in Hilbert--Schmidt norm since the
pointwise error is $O((i+j)^{-2})$. Both operators have bounded
norm and Hilbert--Schmidt norm $O(\sqrt{1+\log r})$.
Telescoping, pairing the difference with one other Hilbert--Schmidt
factor, changes the trace of the $2n$th power by
$O_n(\sqrt{1+\log r})$. Under the unitary substitution $x=e^w$
with weight $e^{w/2}$, the kernel $(x+y)^{-1}$ becomes
$k(w-v)$ on $[0,\log(r+1))$, where $k(w)=(2\cosh(w/2))^{-1}$.
Divide the cyclic trace integral by $\log(r+1)$. Fix the
differences of the remaining coordinates from the first one. The fraction of the interval available to the first
coordinate then tends to one and is bounded by one. The
product is integrable in the relative coordinates since $k$ is
bounded and integrable. The limit is $k^{*2n}(0)$.
Using the beta integral with $x=e^w$ gives
$\widehat k(\xi)=\pi/\cosh(\pi\xi)$ for the convention
$e^{-\ii\xi w}$. Hence
\[
 \lim_{r\to\infty}\frac{\operatorname{Tr}H^{2n}}{\log r}
       =\frac1{2\pi}\int_\R
              \left(\frac{\pi}{\cosh(\pi\xi)}\right)^{2n}\dd\xi .
\]
By \eqref{ent:words} and the preceding weighted polynomial
approximation, using \eqref{ent:fibrep} to bound the error,
\begin{align}
 \lim_{r\to\infty}\frac{\operatorname{Tr} f(|H_r(\vartheta)|)}{\log r}
 &=\frac1\pi\int_\R f\left(\frac1{2\cosh(\pi\xi)}\right)\dd\xi
   =\frac1{2\pi^2}\int_0^1\frac{h_*(t)}{t(1-t)}\dd t .
                                                        \label{ent:fibre}
\end{align}
For the second equality use $t=(1+e^{2\pi\xi})^{-1}$ and
symmetry. For $h_*=h$ we have $\int_0^1 h(t)/(t(1-t))\,\dd t=\pi^2/3$,
since the two logarithmic integrals each
equal $\sum_{n\ge1}n^{-2}=\pi^2/6$. For $h_\alpha$ use the
variable $y=\log(t/(1-t))$, giving the integral over $\R$ of
\[
 \frac{\log(1+e^{-\alpha|y|})-\alpha\log(1+e^{-|y|})}{1-\alpha}.
\]
The alternating series gives
$\int_0^\infty\log(1+e^{-y})\dd y=\pi^2/12$. The coefficient
per active fibre in \eqref{ent:fibre} is therefore $1/6$ for
entropy, $(1+\alpha^{-1})/12$ for R\'enyi entropy, and
$1/(2\pi^2)$ for the variance.

The bound \eqref{ent:fibrep} gives dominated convergence in
\eqref{ent:traceface} without uniform estimates at the endpoints
$\vartheta=0,\pi$. Since $|I|/A_L\to1$ and $\log r/\log M\to1$,
the $2d$ faces and \eqref{ent:face} give \eqref{ent:joint}
and its two variants.

\subsection{Deterministic area coefficients at fixed coupling}

We now keep $g$ fixed. Use the same pairs of slabs, first
holding their depth $r$ fixed as $L\to\infty$. Let $B_{g,r,L}$
be the direct sum of the blocks of $P_g$ joining the two slabs
at each face. We claim
\begin{equation}\label{ent:fixed}
 \lim_{r\to\infty}\limsup_{L\to\infty}
       A_L^{-1}\E[Q-B_{g,r,L}]_p=0 .
\end{equation}
For $R\le c_d r$ the blocks agree except near the edges of
the faces. The preceding count of exceptional pairs gives an
error of order $(r/L)(1+\log r)$ after division by $A_L$,
which tends to zero as $L\to\infty$ at fixed $r$.
For larger scales apply \eqref{ent:pair} and \eqref{ent:interp}
to both operators. The factor $b_g(R)^{1-\theta}$ is summable on
dyadic scales at fixed $g$. Its tail tends to zero as $r\to\infty$,
proving \eqref{ent:fixed}. By \eqref{ent:increments} this estimate
also bounds the normalised $L^1$ trace error.

For fixed $r$ consider one pair of slabs infinite in the transverse
directions. Put the block of $P_g$ and its adjoint in the two
off-diagonal positions of a self-adjoint matrix $D_r$ on two
copies of $\ell^2(\Z^{d-1};\C^r)$. Its compression to $I$ gives
the finite block in the same representation. We have
$\E[\Pi D_r(1-\Pi)]_2=o(A_L)$. For each fixed transverse displacement
the fraction of starting sites crossing the boundary of $I$
tends to zero. The sum of the squared moduli of the entries in each row is
bounded. The assertion follows by dominated convergence over the
displacements and the finitely many layers. Apply the polynomial trace comparison
following \eqref{ent:leak}, now using uniform approximation on
$[-1/2,1/2]$ in dimension $2r|I|$. Each nonzero singular value of
the block occurs twice in the absolute value of the self-adjoint
matrix. Hence the finite block trace differs from
$\tfrac12\operatorname{Tr}\Pi f(|D_r|)\Pi$ by $o(A_L)$ in $L^1$.
This last trace is a sum over $I$ of translates of a bounded
diagonal observable. Translations parallel to the face act
ergodically, since sufficiently distant translates of any two
cylinder events are independent. The mean ergodic theorem gives
convergence after division by $A_L$ in $L^1$ to a constant.
For faces whose normal position varies with $L$ the same assertion
follows by stationarity in law. Each fixed-depth approximation thus
has a deterministic limit. By \eqref{ent:fixed} those constants are
Cauchy as $r\to\infty$, proving Corollary~\ref{ent:area} and the
corresponding part of Corollary~\ref{ent:renyi}.

Finally, along any sequence $g\downarrow0$, choose $L\ge g^{-2}$
so large that the $L^1$ error in the fixed-coupling area limit is
at most one. Divide by $\log(g^{-2})$ and apply the joint limit.
This proves the remaining coefficient assertions of
Theorem~\ref{scale:entropy} and Corollary~\ref{ent:renyi}.
\section{Entropy at fixed disorder in two energy intervals}\label{scale:fixed}
For fixed $g$ the constants in \eqref{ent:mass} and \eqref{ent:tail}
may depend on $g$. We can therefore apply Corollary~\ref{ent:area}
at each energy covered by Theorem~\ref{main:windows}.

\begin{corollary}\label{ent:actual}
Suppose that the $V_x$ have mean zero, variance one and a bounded
density of compact support. Choose $0<\alpha<\beta<2$. For $d\ge3$
and every sufficiently small fixed $g>0$, at each fixed Fermi level
\[
 F\in[-2d+\alpha,-2d+\beta]\cup[2d-\beta,2d-\alpha]
\]
there is a deterministic $a_g(F)<\infty$ for which
$\E|S_{g,L}/L^{d-1}-a_g(F)|\to0$.
\end{corollary}
\begin{proof}
If $B$ bounds the site density, single-site averaging gives
$\nu_g([F-r,F+r])\le2Br/g$ by the Wegner estimate~\cite{Wegner}.
By \eqref{eq:kh} and the parity conjugation in
Section~\ref{scale:setup}, $K_{r,j}(F)$ in \eqref{ent:K} equals
$K_r(F)$ for $u$ the $j$th coordinate vector. By
\eqref{win:twolimits}, $K_{r,j}(F)/\pi$ tends to the finite
conductivity $\sigma(F)$ as $r\downarrow0$. Away from zero, write
$G=(H_g-F-\ii r)^{-1}$. Since $\|[X_j,H_g]\|\le2$, the identity
$[X_j,G]=-G[X_j,H_g]G$ gives $K_{r,j}(F)\le4/r^2$.
Together these bounds give \eqref{ent:K} with a constant depending
on $g$ and $F$.
Proposition~\ref{ent:height} supplies \eqref{ent:tail} for this
coupling. Corollary~\ref{ent:area} now applies.
\end{proof}
The dependence on $g$ already enters in the Wegner estimate through
the factor $1/g$. This proof therefore gives no uniform bound of
the kind required in Theorem~\ref{scale:entropy}.
\clearpage
\section{Concluding remarks}

We return to $H=A+\lambda V$ and the notation of
Sections~\ref{sec:current} and~\ref{sec:windows}.

\paragraph{Uniform disorder.}
For a centred uniform law, fix the two intervals $W$ in
\eqref{win:intervals}. Choose $0<\alpha'<\alpha<\beta<\beta'<2$
and then take $\lambda>0$ small enough for Theorem~\ref{main:windows}
to apply to the larger intervals given by $\alpha',\beta'$.
The middle of the band and strips near both ends lie outside $W$.
To separate their contribution, let $\nu_{\rm rem}$ be the image under $(x,y)\mapsto x-y$ of
$\mathcal M_u$ restricted to $x\notin W$. Write
$C_{\rm rem}(s)=\int P_s(\omega)\dd\nu_{\rm rem}(\omega)$.
As $s\downarrow0$ we have
\begin{equation}\label{rem:split}
 C(s)=\int_W \sigma(E)\dd E+C_{\rm rem}(s)+o(1).
\end{equation}
Approximate $\ind_W(x)$ from both sides by squared
smooth cutoffs in slightly enlarged windows. The weighted gap
integrals converge as in the proof of Corollary~\ref{cor:windowlower}.
The difference of the limiting integrals tends to zero by boundedness
of $\sigma$ there. Thus a finite limit of $C_{\rm rem}$ is necessary
and sufficient for a finite slope. Boundedness of $C_{\rm rem}$ near zero is equivalent
to $M(t)=O(t)$ by \eqref{eq:timegap} and the kernel bound in
Proposition~\ref{prop:timegap}. We have no such upper bound for
the uniform law, even at weak disorder.

\paragraph{Gaussian disorder.}
For independent standard normal variables and sufficiently weak
fixed coupling in $d\ge3$, the formal estimates in
Appendix~\ref{app:lean} give a constant $C$ such that for all large $t$,
\[
 t\exp\!\big(-C(\log t)^{5/6}\big)\le M(t)\le
 t\exp\!\big(C(\log t)^{5/6}\big).
\]
Thus $\lim_{t\to\infty}\log M(t)/\log t=1$, but these bounds
do not determine whether $M(t)/t$ converges. The lower tail
assumption \eqref{diff:tail} fails for a Gaussian. It also fails
for the endpoint $p=1/6$ in \eqref{intro:law}, for which the
argument needs a summable error at the borderline exponent.

\paragraph{Two-valued disorder.}
For example, if the site potential is equally likely to be $1$ or
$-1$, Theorem~\ref{main:nonballistic} gives $M(t)=o(t^2)$ at every
nonzero coupling. This estimate would also hold if $M(t)$ stayed
bounded. The lower bound in Corollary~\ref{cor:windowlower} uses
a density in the estimate of the number of eigenvalues near $E$
in Lemma~\ref{win:positive}. That argument does not apply to a
two-valued law.

\paragraph{The transition.}
For a bounded density of compact support the two conducting
intervals in Theorem~\ref{main:windows} lie in
$\mathcal D_\lambda$, the complement of the region of strong
localisation. Theorem~\ref{ed:boundary} bounds the minimum and
maximum of this set. We do not know whether $\mathcal D_\lambda$
is an interval, whether every energy in its interior conducts,
or whether the conductivity tends continuously to zero at either
end. The quadratic shift in Theorem~\ref{ed:box} concerns finite
cubes and the density of states. It does not give the exact
locations of mobility edges.
\clearpage
\appendix
\section{Formal statements and verification}\label{app:lean}
\begingroup\small\raggedright\setlength{\parindent}{1.5em}
The accompanying project contains the proofs of
Theorems~\ref{main:diffusion}, \ref{main:windows} and
\ref{main:nonballistic}, including the finite-volume estimates
used for the lower bounds. We also identify the formal results used
in the proofs of Theorems~\ref{ed:box} and~\ref{ed:boundary}.
Below we give the names of the
corresponding declarations. Unless otherwise indicated the files
are in \texttt{Fixed}, and we omit the common namespace prefix
\texttt{FixedDisorder}.

\subsection{The initial site and the time variable}
For Theorem~\ref{main:diffusion} see
\texttt{Delta.Glow.Fine.Stretch.pure} in
\texttt{ExtNextFineStretch.lean}. This theorem gives the existence of
the normalising constant $c_p$. In the definition
\texttt{Plume.Origin} in \texttt{ExtPlumeOrigin.lean} the letter
$D$ denotes the slope in one direction, so the radial slope called
$D$ in this paper is $d$ times that number.
The limit is taken at fixed coupling over all times, with no energy filter.

For the time averages in Proposition~\ref{prop:average} see
\texttt{Cesaro.directional} and \texttt{Cesaro.radial} in
\texttt{ExtNextCesaroPhysical.lean}. For the time and gap tests
see \texttt{ExtNextReciprocalStationaryTime.lean} and the
transfer to the physical current in \texttt{ExtNextReciprocalPhysical.lean}.
The two-sided Gaussian bounds are
\texttt{Delta.Glow.Paired.gaussian\_ordinary} in
\texttt{ExtNextReciprocalOrdinary.lean}.

\subsection{The zero diagonal and the energy windows}
Theorem~\ref{main:nonballistic} uses \texttt{Bulk.subballistic}
in \texttt{ExtRecordZero.lean} and
\texttt{Damping.PhysicalCurrent.no\_drude} in
\texttt{ExtVagueDiagonal.lean}. See \texttt{Bulk.rank\_one}
in \texttt{ExtRecordRank.lean}
for Lemma~\ref{nb:one}. The almost sure convergence in
Corollary~\ref{nb:quenched} is \texttt{Bulk.quenched} in
\texttt{ExtMaxQuenched.lean}. The extensions to spatial moments
and random vectors are in \texttt{ExtBlockQuenched.lean} and
\texttt{ExtBlockRandom.lean}.

Theorem~\ref{main:windows} and Corollary~\ref{cor:windowlower}
use \texttt{transport\_on\_offsets} in
\texttt{ExtWiderBuffer.lean}. The result is a
\texttt{TransportRegion}, defined in \texttt{ExtSwiftRegion.lean}.
One takes slightly larger open intervals before restricting to $W$.
For the estimates grouped in Proposition~\ref{prop:windowinputs}
see \texttt{ExtWiderRegion.lean}, \texttt{ExtWiderTransport.lean},
\texttt{ExtWiderFinite.lean} and \texttt{ExtWiderKubo.lean}.
The passage to physical columns uses \texttt{Transport/Restore.lean},
\texttt{ChordRate.lean}, \texttt{PairRate.lean} and
\texttt{PhysicalPairs.lean}.

\subsection{Comparison of laws}
Proposition~\ref{diff:compact} uses \texttt{Plume.uniform\_core}
in \texttt{ExtPlumeUniform.lean} and \texttt{Reach.floor\_broad}
in \texttt{ExtReachFloor.lean}.
The positive lower bound is \texttt{Plume.finite\_moment\_growth}
in \texttt{ExtPlumeGrowth.lean}. For the comparison of widths see
\texttt{Delta.Ray.response\_chord} in
\texttt{ExtDeltaRayChord.lean} and
\texttt{Delta.Ray.uniform\_width} in
\texttt{ExtDeltaRayUniform.lean}. The finite-product proof of
Lemma~\ref{diff:chord} given here is a written alternative to the
energy-cutoff argument in Lean. In the namespace
\texttt{Delta.Glow.Fine}, the estimates \texttt{layers\_avg},
\texttt{grid\_bound} and \texttt{limit} are found in
\texttt{ExtNextFineLayer.lean}, \texttt{ExtNextFineGrid.lean}
and \texttt{ExtNextFinePower.lean}. The formal proof of convergence uses the hypotheses in
\texttt{Delta.Glow.Profile} in \texttt{ExtDeltaGlowProfile.lean}, including
monotonicity in $|v|$. Proposition~\ref{diff:finite} in the
present text does not assume this monotonicity. The densities
in \eqref{intro:law} satisfy both sets of hypotheses.

For the polynomial and Student laws of Corollary~\ref{diff:student} see
\texttt{anderson\_fixed\_density} in \texttt{ExtSmoothPaper.lean}.
The theorem gives the existence of a threshold. Its numerical
estimate in the text follows from Lemma~\ref{diff:lower}.

\clearpage
\subsection{Spectral edges and localisation}\label{ed:formal}
The formal proofs of the estimates use different intermediate
scales from the dyadic argument in Section~\ref{ed:finite} on
cubes of radius $\lceil e^{\lambda^{-1/14}}\rceil$.

\paragraph{Spectrum and counts.}
\texttt{paper\_sites} and \texttt{paper\_field} give the spectrum,
absence of fixed eigenvalues, continuity, finite-volume approximation
and spectral averaging of Proposition~\ref{ed:elementary}.
For Theorem~\ref{ed:box}, \texttt{paper\_laws} includes the
coefficient, the finite-box probability and the outer tail bound.
The three corresponding statements are
\texttt{Edge.Local.coefficient\_integral},
\texttt{Edge.Local.finite\_box\_sharp} and
\texttt{Edge.Local.sharp\_outer\_tail}.
For the order of the mass in each inward tail we use
\texttt{Edge.Local.dos\_two\_sided} in \texttt{EdgeDOSLower.lean}.

\paragraph{Spectral and response estimates.}
The declaration \texttt{paper\_edges} in \texttt{PaperEdges.lean}
combines the corrected exterior bounds and location inequalities.
For part~1 of Proposition~\ref{ed:inputs} see
\texttt{Edge.Local.sharp\_borel} and
\texttt{Edge.Local.sharp\_localization}.
Part~2 uses \texttt{transport\_on\_compact\_offsets} in
\texttt{ExtWiderCompact.lean} and \texttt{PointwiseBand.sharp\_at}.
Part~3 is \texttt{Rim.localized\_power} in
\texttt{ExtNextRimResponse.lean}. In the formal location inequalities
the inner distance is $e/2$ with $0<e<1/100$.
One can always choose $e/2<\delta$.

\paragraph{Dynamical tests.}
The equality of the open regions defined by smooth filters, interval
projections and bounded Borel multipliers follows from
\texttt{Rim.sharp\_eq\_smooth} and
\texttt{Rim.borel\_iff\_sharp}.
For \eqref{ed:div} see \texttt{Rim.physical\_fronts} in
\texttt{ExtNextRimDivergence.lean}.
The countable tests and convergence of the two endpoints are
\texttt{Rim.finite\_test\_iff},
\texttt{Rim.finite\_region\_eq} and
\texttt{Rim.dirichlet\_fronts}.

\subsection{Position law and entropy}
The proofs in Sections~\ref{scale:setup}--\ref{scale:fixed} are
written arguments. Corollary~\ref{ent:actual} uses the formal
conductivity theorem at fixed $g$. Its threshold depends on the
site law and the two inward distances. This result gives neither
Hypothesis~\ref{scale:row} nor the uniform bounds of
Hypothesis~\ref{ent:input}. Theorems~\ref{scale:packet}
and~\ref{scale:entropy} assume these hypotheses, respectively.

\subsection{Sources and checks}
We use Mathlib~\cite{Mathlib} and adapt Yao Xu's formalisation
of the uniform model~\cite{Xu}. OpenAI's Lean library~\cite{OpenAI}
supplies the certificate definitions and the argument for polar
integration. The spectral calculus and projection-valued measures
come through Xu's project from LeanPool~\cite{LeanPool}, with
contributions from Kitware and the Spectra Formalization Project.
The Herglotz--Nevanlinna representation comes from
Tau Ceti~\cite{TauCeti}. The archive records revisions and licences in
\texttt{Spectrum/Attribution}. The verification instructions are
in \texttt{README.md}. The entry points for the selected kernel
checks are listed in \texttt{ReplayArticle.lean} and
\texttt{ReplayEdges.lean}.\par\endgroup
\disclosure
\clearpage
\phantomsection

\end{document}